\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,needspace,graphicx,array}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{xcolor}
\usepackage{tikz-cd}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={On Hartshorne's complete intersection conjecture},pdfauthor={Timofey Fedorov},pdfsubject={Complete intersections}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal O}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\RR}{\mathbb R}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}
\numberwithin{equation}{section}

\hypersetup{bookmarksdepth=1}
\newtheorem{inductionlemma}[theorem]{Lemma}
\title[On Hartshorne's complete intersection conjecture]{On Hartshorne's complete intersection conjecture}
\author{Timofey Fedorov}
\address{National Research University Higher School of Economics, Moscow, \mbox{Russia}.}
\email{tsfedorov@edu.hse.ru}
\date{}

\begin{document}
\raggedbottom

\begin{abstract}
Let $X\subset \PP^N_{\mathbb C}$ be a smooth irreducible nondegenerate subvariety of complex
projective space with $\dim X\ge10^5$ and $\dim X\ge\codim X+2$. By
the Barth--Larsen theorem, $\omega_X\simeq\OO_X(e_X)$ for a
unique integer $e_X$. We prove that $X$ is a scheme-theoretic
complete intersection if either $e_X\le1$ and $\dim X\ge4.1\codim X$,
or $e_X\ge2$ and $\dim X\ge(3e_X-1)\codim X-3$.
\end{abstract}
\maketitle
\vspace{-0.9\baselineskip}
\tableofcontents

\section*{Introduction}

In 1974, Hartshorne \cite{Hartshorne} conjectured that a smooth
irreducible subvariety $X\subset\PP^N$ over an algebraically closed
field is a complete intersection whenever
$\dim X>2\codim X$.

For a smooth irreducible subvariety $X\subset\PP^N_{\CC}$ with
$\dim X\ge\codim X+2$, the Barth--Larsen theorem \cite{Larsen}
(see also \cite[Theorem~2.2(d)]{Hartshorne}) implies that
$\Pic(X)$ is freely generated by the hyperplane bundle $\OO_X(1)$.

\begin{maintheorem}\label{thm:main}
Let $X\subset\PP^N_{\CC}$ be a smooth irreducible nondegenerate
variety with $\dim X\ge10^5$ and $\dim X\ge\codim X+2$.
Let $e_X$ be the unique integer such that $\omega_X\simeq\OO_X(e_X)$.
Assume that
\[
 \dim X\ge
 \begin{cases}
  4.1\codim X & \text{if } e_X\le1,\\
  (3e_X-1)\codim X-3 & \text{if } e_X\ge2.
 \end{cases}
\]
Then $X$ is a scheme-theoretic complete intersection in $\PP^N_{\CC}$.
\end{maintheorem}

In particular, Theorem~\ref{thm:main} establishes Hartshorne's
conjecture for smooth irreducible nondegenerate subvarieties
$X\subset\PP^N_{\CC}$ that are Fano or Calabi--Yau and satisfy
$\dim X\ge\max\{10^5,4.1\codim X\}$.

Using more extensive calculations, we have
shown that the lower bound $10^5$ in Theorem~\ref{thm:main}
can be reduced to $2935$. We omit the argument because it would
substantially lengthen the paper.

Let $X\subset\PP^N_{\CC}$ be a smooth irreducible subvariety of
codimension two and dimension at least four, and write
$\omega_X\simeq\OO_X(e_X)$.
For such an $X$, the numerical hypotheses of
Theorem~\ref{thm:main} are equivalent to
$\dim X\ge10^5$ and $6e_X\le\dim X+5$.
Ballico and Chiantini \cite[Theorem~6]{BC} proved that $X$ is a
complete intersection if $e_X\le0$
(see also \cite[Theorem~1.1]{Park} for another proof).
Holme and Schneider \cite{HolmeSchneider} extended this result to
$e_X\le\dim X+3$ (see also \cite[Theorem~5.6(1)]{ElliaSurvey}).

The Barth--Ionescu conjecture \cite[Conjecture~3.5]{IonescuRusso}
asserts that a smooth irreducible nondegenerate subvariety
$X\subset\PP^N_{\CC}$ with $\deg X\le\dim X-1$ is a complete
intersection unless it is projectively equivalent to the
Pl\"ucker embedding $\operatorname{Gr}(2,5)\subset\PP^9$.
As Park observed \cite[Corollary~2.9]{Park}, this is a special
case of Hartshorne's conjecture, since the degree condition
implies $\dim X>2\codim X$ except for this Grassmannian.
In fact, the Fano case of Hartshorne's conjecture suffices
\cite[Remark~3.4(4)]{IonescuRusso}.
In \cite[Theorem~A]{FedorovDegree}, we proved the Barth--Ionescu
conjecture over algebraically closed fields of arbitrary
characteristic. Li \cite[Theorem~1.1]{LiBarthIonescu} gave
another proof over $\CC$.

In the first version of this paper, we proved the following criterion.
Let $X\subset\PP^N_{\CC}$ be a smooth irreducible nondegenerate
variety with $\dim X\ge\max\{10\,000,3\codim X-2\}$.
Write $\omega_X\cong\OO_X(e_X)$ for a unique integer $e_X$.
If
\[
 e_X\le\log(\dim X)/6\qquad\text{and}\qquad
 \dim X\ge(\codim X-1)(\codim X+e_X),
\]
then $X$ is a scheme-theoretic complete intersection in $\PP^N_{\CC}$.

We now outline the proof of Theorem~\ref{thm:main}.
Let $H=c_1(\OO_X(1))$ be the hyperplane class on $X$ and let
$\cN_X$ be the normal bundle of $X$ in $\PP^N_{\CC}$.
Our first objective is to find integers
$2\le d_1\le\cdots\le d_{\codim X}$ such that
\[
 c(\cN_X)=\prod_{i=1}^{\codim X}(1+d_iH)
 \qquad\text{in }H^*(X,\ZZ)
\]
(see Proposition~\ref{prop:roots} in Section~\ref{part:numerical}).
In Sections~\ref{sec:induction}--\ref{part:conormal} we construct
homogeneous polynomials $F_i$ of degrees $d_i$, $1\le i\le\codim X$,
whose common zero scheme in $\PP^N_{\CC}$ is $X$.

One consequence of \cite[Theorem~3.3]{Hartshorne} is that, for each
integer $d\ge1$, every smooth irreducible complex projective
variety of degree $d$ is a complete intersection if its dimension
is sufficiently large in terms of $d$.
Following an idea of Schwarzenberger, Hartshorne proposed to use
Riemann--Roch and the Chebotarev density theorem to factor the
total Chern class of the normal bundle into classes of the form
$1+aH$ with $a\in\ZZ$.
In a note added in proof \cite[footnote~2]{Hartshorne}, he
reported that his argument then applied only in codimension at
most four. He also noted that Barth and Van de Ven had proved
the fixed-degree result by a different method, first in
codimension two and then in arbitrary codimension.

To determine the degrees $d_i$ of the homogeneous polynomials
$F_i$ that will cut out $X$, we study the complex numbers
$\beta_1,\ldots,\beta_{\codim X}$, counted with multiplicity, in
the factorization
\[
 c(\cN_X(-1))=\prod_{i=1}^{\codim X}(1+\beta_iH)
 \qquad\text{in }H^*(X,\CC).
\]
Our aim is to prove that the $\beta_i$ are positive integers.
We can then arrange them in nondecreasing order and take
$d_i=1+\beta_i$.

We first prove that $\re\beta_i>0$ and $|\im\beta_i|\le50$
for every $i$. We shall use these inequalities in the arithmetic
part of the proof to estimate products of values of binomial
polynomials.

We use Zak's theorem on projections to show that $\beta_i\ne0$
for every $i$. We estimate the arguments and imaginary parts
of the $\beta_i$ by studying sign changes in real sequences
formed from powers of suitable perturbations of the $\beta_i$
(Lemmas~\ref{lem:root-sign} and~\ref{lem:root-size}).

For certain rectangular partitions $\lambda$, we prove that the
Schur polynomial $s_\lambda$ takes positive values at
$(\beta_1+t,\ldots,\beta_{\codim X}+t)$ for every $t>0$.
For a rectangle with $b$ rows of length $a$, we choose a general
linear section $X'$ of $X$ of dimension $a+b-1$ and apply the
hard Lefschetz theorem to the projective bundle
$\PP_{X'}(\cN_X(-1)|_{X'})$. We then use the Pl\"ucker relations
to obtain the alternating relations \eqref{eq:root-alternation}
that restrict the number of sign changes.

We next consider an integer-valued polynomial $g$ of degree at most
$\dim X$ and form the sum
\[
 T(g)=\sum_{\substack{1\le i\le\codim X\\ \beta_i\notin\ZZ}}g(\beta_i).
\]
For each prime $\ell$, we estimate the $\ell$-adic valuation
$v_\ell(T(g))$ using topological $K$-theory
(see \eqref{eq:root-integer}). Our aim is to isolate the
contribution of each distinct value of $\beta_i$ outside $\ZZ$
to $T(g)$ by Lagrange interpolation.

The number of these distinct values determines the range of
degrees of $g$ for which we can use \eqref{eq:root-integer}
in the interpolation argument. We first show that there are at
most $29$ such values. We study two determinants with entries
of the form $T(g)$, where $g$ is a product of binomial polynomials.
We use the inequalities for the $\beta_i$ in \eqref{eq:root-sum}
and \eqref{eq:root-size} to estimate the absolute values of the
determinants and \eqref{eq:root-integer} to control their
denominators.

We then combine interpolation with local valuation estimates
and estimates for binomial polynomials to reduce the problem to
the case in which the only $\beta_i$ outside $\ZZ$ are two real
quadratic conjugates, each of multiplicity one.

We exclude this case by comparing two estimates for a
weighted sum of values of the associated quadratic Dirichlet
character. One uses restrictions on the inert and ramified primes
in the quadratic field generated by the two conjugates. The other
uses Fourier inversion and the formula for Gauss sums.

Let $z_0,\ldots,z_N$ be homogeneous coordinates on $\PP^N_{\CC}$.
In Section~\ref{sec:induction} we set up the inductive construction
of homogeneous polynomials $F_i\in\CC[z_0,\ldots,z_N]$ with
$\deg F_i=d_i$ and $F_i|_X=0$ for $1\le i\le\codim X$.

We start with $j=0$ and $Y=\PP^N_{\CC}$. Suppose that for some
$0\le j<\codim X$ we have chosen $F_1,\ldots,F_j$ so that
$Y=V(F_1,\ldots,F_j)$ is an integral complete intersection of
codimension $j$ in $\PP^N_{\CC}$ containing $X$ in its smooth locus.
Put $k=d_{j+1}$. If $k\le e_X$, we set $h=j+1$ and construct
only $F_{j+1}$ at this step, even if several of the $d_i$ are
equal to $k$. If $k>e_X$, we set $h=\max\{i:d_i=k\}$ and
construct $F_{j+1},\ldots,F_h$ simultaneously.

In both cases we first check that $V(F_1,\ldots,F_h)$ is smooth
of codimension $h$ in $\PP^N_{\CC}$ along $X$. We then use
Lemma~\ref{lem:integrality} to show that $V(F_1,\ldots,F_h)$
is an integral complete intersection.

For a homogeneous polynomial $F$ of degree $k$ vanishing on $X$,
let $s_F$ be the class of $F|_Y$ in
$(\mathcal I_{X/Y}/\mathcal I_{X/Y}^2)(k)=\cN_{X/Y}^\vee(k)$.
We apply the Jacobian criterion along $X$ to the $h-j$ equations
$F_i|_Y=0$ for $j<i\le h$.
We must show that for every
closed point $x\in X$ the vectors
$s_{F_{j+1}}(x),\ldots,s_{F_h}(x)$ are linearly independent in
$\cN_{X/Y}^\vee(k)|_x$.

Equivalently, for every nontrivial $\CC$-linear combination $F$
of $F_{j+1},\ldots,F_h$, the zero scheme of $s_F$ must be empty.
We consider lines $L\subset Y$ with
$F|_L\ne0$ and $\operatorname{length}(L\cap X)\ge k$.
We use Lemma~\ref{lem:line} to show that $s_F(x)\ne0$ in
$\cN_{X/Y}^\vee(k)|_x$ for every closed point $x\in L\cap X$.

Suppose that $k\le e_X$. In Section~\ref{part:contact} we fix a
general closed point $q\in Y_{\rm reg}\setminus X$. To construct
$F_{j+1}$, we seek a section $\theta\in H^0(Y,\OO_Y(k))$ such
that $\theta|_X=0$ and $\theta(q)\ne0$.

For each integer $s\ge1$, the equations \eqref{eq:contact-equations}
define a closed incidence scheme $\mathcal C_s\subset X\times Y$
containing the diagonal copy of $X$. Off the diagonal, $\mathcal C_s$
parametrizes pairs $(x,y)$ for which the line $\langle x,y\rangle$
lies in $Y$ and has contact of order at least $s$ with $X$ at $x$.
For a closed point $y\in Y$, let $C_s(y)\subset X$ be the fiber of
the second projection $\mathcal C_s\to Y$ over $y$.
For the construction of $C_k(q)$, see also
\cite[Lemmas~3.2--3.3]{LiBarthIonescu}.

Let $\Lambda_q\subset\PP^N_{\CC}$ be a general linear subspace
of codimension $j$ through $q$ and put $D=C_k(q)\cap\Lambda_q$.
We prove that $D$ is smooth and integral and use Zak's theorem
on projections to show that $q\notin\langle D\rangle$.
We choose a linear form on $\Lambda_q$ vanishing on $D$ and
nonzero at $q$. We use its differential along $D$ to construct
a homomorphism $\psi\colon\cN_{X/Y}(-k)|_D\to\OO_D$.

On $\mathcal C_k$ the $k$th Taylor coefficients of local equations
of $X$ in $Y$ define a section $\sigma_k$ with zero scheme
$\mathcal C_{k+1}$ (Lemma~\ref{lem:contact-incidence}).

Let $I=\mathcal C_k\cap(D\times Y)$ be the scheme-theoretic
intersection in $X\times Y$, with projections $\pi_D\colon I\to D$
and $\pi\colon I\to Y$. The restriction $\sigma_k|_I$ is a section
of $\pi_D^*(\cN_{X/Y}(-k)|_D)\otimes\pi^*\OO_Y(k)$. We put
\[
 \tau=(\pi_D^*\psi\otimes 1)(\sigma_k|_I)\in H^0(I,\pi^*\OO_Y(k)).
\]
We use dimension estimates and the Fulton--Hansen connectedness
theorem to show that $\pi^{-1}(y)=D\cap C_k(y)$ is nonempty and
connected for every closed point $y\in Y$. We then descend
$\tau|_{I_{\rm red}}$ to a section $\theta$ of $\OO_Y(k)$ using
Stein factorization, the normality of $Y$ and the projection formula.

To show that $\theta(q)\ne0$, we use Lemma~\ref{lem:contact-separation}
to evaluate $\tau$ on $\pi^{-1}(q)$.
To prove that $\theta|_X=0$, we show that
$D\cap C_{k+1}(y)\ne\varnothing$ for every closed point $y\in X$.
Finally, we lift $\theta$ to a homogeneous polynomial $F_{j+1}$
of degree $k$.

It remains to show that the zero scheme of $s_{F_{j+1}}$ is empty.
For each closed point $x\in C_k(q)$, we apply Lemma~\ref{lem:line}
to the line $\langle x,q\rangle$ to show that $s_{F_{j+1}}(x)\ne0$
in $\cN_{X/Y}^\vee(k)|_x$.
We then use Lemma~\ref{lem:contact-nonempty} to show that any irreducible
component of $V(s_{F_{j+1}})$ would meet $C_k(q)$.

Suppose now that $k>e_X$. At this step $d_i<k$ for $1\le i\le j$.
Let $u=h-j$ be the multiplicity of $k$ among the $d_i$.
In Section~\ref{part:conormal} we begin the construction of
$F_{j+1},\ldots,F_h$ (Proposition~\ref{prop:high}) by finding $u$
linearly independent elements of the kernel of the restriction
map $H^0(Y,\OO_Y(k))\to H^0(X,\OO_X(k))$.
To show that this kernel has dimension at least $u$, we prove
\[
 h^0(Y,\OO_Y(k))-h^0(X,\OO_X(k))=u.
\]

Let $X_0\subset\PP^N_{\CC}$ be a smooth complete intersection
of multidegree $(d_1,\ldots,d_{\codim X})$.
We use the factorization of $c(\cN_X)$ in
Proposition~\ref{prop:roots} and the Hirzebruch--Riemann--Roch
theorem to show that $X$ and $X_0$ have the same Hilbert polynomial.
For $k>e_X$ we use adjunction and Kodaira vanishing to show that
$h^0(X,\OO_X(k))=h^0(X_0,\OO_{X_0}(k))$.
We then compare the coefficients of degree $k$ in the Hilbert
series of $Y$ and $X_0$ to obtain \eqref{eq:number}.

We lift $u$ linearly independent elements of the kernel of the
restriction map to homogeneous polynomials $F_{j+1},\ldots,F_h$
of degree $k$.
To prove that $s_{F_{j+1}}(x),\ldots,s_{F_h}(x)$ are linearly
independent at every closed point $x\in X$, we apply
Proposition~\ref{prop:independence} to each nontrivial
$\CC$-linear combination of $F_{j+1},\ldots,F_h$.
In that proposition we prove that $V(s_F)=\varnothing$ for every
homogeneous polynomial $F$ of degree $k$ with $F|_X=0$ and $F|_Y\ne0$.

The proof of Proposition~\ref{prop:independence} proceeds by
contradiction. Under the assumption that the zero scheme $Z=V(s_F)$
is nonempty, we use the top Chern class of
$\cN_{X/Y}^\vee(k)$ to show that $\codim_X Z<\codim X-j$.
To estimate $\codim_X Z$ from below, we fix a closed point
$P\in Y\setminus V(F)$ and study lines through $P$ (compare \cite{Ran}).

For each integer $1\le s\le k$, let $\Sigma_s$ be the locus of
lines $L\subset Y$ through $P$ with $\operatorname{length}(L\cap X)\ge s$.
In Lemma~\ref{sc:secants} we prove that $\Sigma_k$ is closed
and nonempty and that
\[
 \dim\Sigma_k\ge\delta,\qquad
 \delta=\dim X-\sum_{i=1}^j(d_i-1)-(\codim X-j-1)(k-1).
\]
We consider pairs $(L,\Xi)$ where $L\subset Y$ is a line through
$P$ and $\Xi$ is an effective divisor of degree $s$ on $L$ contained
in $L\cap X$. To estimate $\dim\Sigma_s$ when $\Sigma_s\ne\varnothing$,
we count local equations for the scheme parametrizing these pairs.

We prove that $\Sigma_s\ne\varnothing$ by induction on $s$.
For $1\le s<k$ we consider triples $(x,L,\Xi)$ with $x\in\Xi$.
We use the top Chern class of the pullback of $\cN_{X/Y}(-s)$
under $(x,L,\Xi)\mapsto x$ to find a triple for which
$\Xi+x\subseteq L\cap X$.

Let $S_P\subset X$ be the inverse image of $\Sigma_k$ under the
finite projection of $X$ from $P$. We use Lemma~\ref{lem:line}
to show that $S_P\cap Z=\varnothing$.
Choose an irreducible component $Z_0$ of $Z$ with
$\dim Z_0=\dim Z$.
Let $\alpha\in H^{2\codim_X Z}(X,\ZZ)$ be the cohomology class
of $Z_0$ in $X$.
In Lemma~\ref{lem:codimension}
we apply the Barth--Larsen theorem to express $\alpha$ as an
integral multiple of $H^{\codim_X Z}$. To prove that
$\delta<\codim_X Z$, we restrict $\alpha$ to $S_P$ and use
the estimate for $\dim\Sigma_k$.

We next consider the blowup $f\colon\widetilde X\to X$ of $X$
along $Z$, with exceptional divisor $E_Z$. We put
$e_Z=c_1(\OO_{\widetilde X}(E_Z))$ and study the intersection numbers
\[
 b_i=\frac{1}{\deg X}\int_{\widetilde X}
       (-e_Z)^i(f^*H)^{\dim X-i}
 \qquad(0\le i\le\dim X).
\]
In Lemma~\ref{lem:recurrence} we prove that $b_0=1$ and use the
Segre class of $Z$ in $X$ to show that $b_{t_0}<0$ for
$t_0=\codim_X Z$.
We compute the Chern classes of the quotient bundle in
\eqref{blow:quotient} to derive the recurrence
\eqref{blow:recurrence} for the $b_i$. We use this recurrence to
extend the $b_i$ to an infinite sequence of integers with rational
generating function $\mathcal B(y)=\sum_{i\ge0}b_i y^i$.

To obtain a contradiction with $b_{t_0}<0$, we show that
$\mathcal B$ is identically $1$. The argument has three steps.
\begin{enumerate}
\item The averages $U_\ell$ in Lemma~\ref{lem:geometric-shifts}
lie in $[0,1]$ for $0\le\ell\le\dim X+j$.
We intersect nef divisor classes on projective bundles over
$\widetilde X$ and $E_Z$. We express the intersection inequalities
\eqref{eq:positive} in terms of the expectations
$U_\ell=\mathbb E[R_{\ell-T'}]$, where the $R_\ell$ are defined
in \eqref{blow:R} and $T'$ is a sum of independent geometric
random variables.
\item The series $\mathcal B$ is a polynomial
(Proposition~\ref{poles:result}).
To exclude poles of $(1-\mathcal B(1/z))/z$ in
$\CC\setminus\{0\}$, we use a polynomial in the forward shift operator
to isolate the contribution of the largest such pole to
$(U_\ell)$. When this pole is $1$, we use Jacobi polynomials
to obtain a contradiction with \eqref{blow:grid}.
\item The polynomial $\mathcal B$ is constant
(\S\ref{sec:grid}). We express Taylor coefficients of $\mathcal B$
and $1-\mathcal B$ at $1$ in terms of weighted moments.
We use the integrality of these coefficients and estimates for
the tails of the moments to show that one of the two polynomials
vanishes identically.
\end{enumerate}

In his proof of the Barth--Ionescu conjecture, Li
\cite[Lemma~4.2]{LiBarthIonescu} uses topological $K$-theory
to establish the Schwarzenberger conditions
\[
 \sum_{i=1}^{\codim X}\binom{\beta_i}{h}\in\ZZ
 \qquad(h\in\ZZ,\ 0\le 2h\le\dim X-\codim X).
\]
Li combines these conditions with estimates for binomial
polynomials to obtain a criterion for the integrality of the
$\beta_i$ \cite[Lemma~4.6]{LiBarthIonescu}.
For each prime $\ell$, he also uses Riemann--Roch to prove that
$\sum_i\binom{\beta_i}{h}$ is $\ell$-integral for a range of $h$
depending on $v_\ell(\deg X)$ \cite[Lemmas~5.1--5.2]{LiBarthIonescu}.
In the proof of Lemma~\ref{lem:root-arithmetic} we follow Li's
argument for the Schwarzenberger conditions.
To control the denominators of $T(g)$ in the proof of
Lemma~\ref{lem:root-count}, we need estimates for $v_\ell(T(g))$
even when $\ell$ divides $\deg X$. We use the Gysin homomorphism
in topological $K$-theory and the Riemann--Roch theorem of
Atiyah and Hirzebruch to obtain the valuation inequalities
\eqref{eq:root-integer} for every integer-valued polynomial $g$
of degree at most $\dim X$.

For a fixed closed point $q\in Y\setminus X$, Li
\cite[Lemma~3.2]{LiBarthIonescu} uses sections of twisted normal
bundles to study lines in $Y$ through $q$ having a prescribed
order of contact with $X$.
In the case $k\le e_X$ we apply \cite[Lemma~3.3]{LiBarthIonescu}
to show that $C_k(q)$ meets every closed subvariety $W\subset X$
with
\[
 \dim W\ge\sum_{i=1}^j(d_i-1)+(\codim X-j)(k-1)
\]
(see Lemma~\ref{lem:contact-nonempty}).

\subsection*{Notation and conventions}

Unless otherwise specified, the ground field is $\CC$.
For a scheme $V$ of finite type over $\CC$, we denote by
$V_{\rm red}$ the associated reduced scheme, by $V_{\rm reg}$
its smooth locus, and by $\operatorname{Sing}(V)$ its singular locus.

We use Grothendieck's convention for projectivizations.
For a vector bundle $F$ on a scheme $V$, we denote by
$\PP_V(F)$, or simply $\PP(F)$, the projective bundle parametrizing
hyperplanes in the fibers of $F$.
We denote its tautological quotient line bundle by
$\OO_{\PP(F)}(1)$.
For a finite-dimensional complex vector space $W$ and a nonzero
vector $w\in W$, we write $[w]\in\PP(W^\vee)$ for the closed point
corresponding to the line $\CC w$.

For a nonempty closed subscheme $T\subset\PP^N$, we denote by
$\langle T\rangle$ the smallest projective linear subspace of
$\PP^N$ containing $T$ as a subscheme.
For distinct closed points $x,y\in\PP^N$, we write
$\langle x,y\rangle$ for the line through $x$ and $y$.

For a closed point $P\in\PP(W^\vee)$, choose a nonzero vector
$w\in W$ with $P=[w]$. Denote by
\[
 \Pi_P=\PP\bigl((W/\CC w)^\vee\bigr)
\]
the projective space of lines through $P$ in $\PP(W^\vee)$.
The quotient map $W\to W/\CC w$ induces the projection
\[
 \rho_P\colon\PP(W^\vee)\setminus\{P\}\longrightarrow\Pi_P.
\]
For $v\in W\setminus\CC w$, the point $\rho_P([v])=[v\bmod\CC w]$
represents the line $\langle P,[v]\rangle$.

For a closed subscheme $V\subset\PP^N$, we write
$\OO_V(t)=\OO_{\PP^N}(t)|_V$.
For a vector bundle $F$ on $V$, we write
$F(t)=F\otimes\OO_V(t)$.
For a closed embedding $V\subset W$, we denote its ideal sheaf
by $\mathcal I_{V/W}$ and, if the embedding is regular, its normal
bundle by $\cN_{V/W}$.

For sections $s_1,\ldots,s_m$ of vector bundles on a scheme $T$,
we write $V(s_1,\ldots,s_m)$ for their common zero scheme in $T$.

We denote the tangent sheaf of $V$ by $T_V$ and the Zariski
tangent space at a closed point $x\in V$ by $T_xV$.
For a projective variety $V\subset\PP^N$ and a smooth closed point
$x\in V$, we denote by $T_{V,x}\subset\PP^N$ the embedded
projective tangent space of $V$ at $x$.

For a smooth variety $X\subset\PP^N$, put
\[
 d=\deg X,\qquad H=c_1(\OO_X(1)),\qquad
 \cN_X=\cN_{X/\PP^N}.
\]
We use the same letter $H$ for its restrictions and pullbacks.

We use singular homology and cohomology. Unless otherwise specified,
we take Chern classes in singular cohomology with integral coefficients.
For an equidimensional projective scheme $V$, we denote by $[V]$
its fundamental cycle, with each irreducible component taken
with its generic multiplicity. We write $\int_V$ for evaluation
on the homology class of $[V]$.

We use complex topological $K$-theory.
For a complex vector bundle $F$, we denote its class in
$K$-theory by $[F]$.

A polynomial $f\in\QQ[x]$ is called integer-valued if
$f(\ZZ)\subset\ZZ$.
For a positive integer $j$, we write
\[
 \binom{x}{j}=\frac{x(x-1)\cdots(x-j+1)}{j!},
 \qquad \binom{x}{0}=1.
\]

For a polynomial or formal power series $A(t)$ and an integer
$\nu\ge0$, we write $[t^\nu]A(t)$ for the coefficient of $t^\nu$
in $A(t)$.

For a prime $\ell$, let $v_\ell$ be the $\ell$-adic valuation
on $\QQ$ normalized by $v_\ell(\ell)=1$. We use the same notation
for its extensions to number fields and put $v_\ell(0)=+\infty$.

We write $x_+=\max\{x,0\}$ for $x\in\RR$.
We denote the natural logarithm by $\log$ and the principal
argument of a nonzero complex number by $\arg$.

\section{Factorization of the total Chern class of the normal bundle}\label{part:numerical}

\subsection{Estimates for the roots}\label{sec:roots}

\begin{proposition}\label{prop:roots}
Let $X\subset\PP^{n+c}_{\CC}$ be a smooth irreducible nondegenerate
variety of dimension $n\ge\max\{10^5,4c\}$ and codimension $c\ge2$.
Write $\omega_X\simeq\OO_X(e_X)$ and suppose that $(3e_X-1)c\le n+3$.
Then there are integers $2\le d_1\le\cdots\le d_c$ such that
\[
 c(\cN_X)=\prod_{i=1}^c(1+d_iH),\qquad
 d=\prod_{i=1}^c d_i,\qquad
 \sum_{i=1}^c(d_i-1)=n+1+e_X.
\]
The first identity holds in singular cohomology with integral coefficients.
\end{proposition}

Throughout Section~\ref{part:numerical} we assume the hypotheses
of Proposition~\ref{prop:roots}. Put
\[
 E=\cN_X(-1),\qquad m_0=\lfloor(n-c)/2\rfloor.
\]
The Barth--Larsen theorem \cite{Larsen}
(see also \cite[Theorem~2.2(b)]{Hartshorne}) gives
\begin{equation}\label{eq:cohomology}
 H^{2i}(X,\ZZ)=\ZZ H^i\qquad(0\le i\le m_0).
\end{equation}
Since $c\le m_0$, we may write $c_i(E)=u_iH^i$ with $u_i\in\ZZ$
for $1\le i\le c$.

Let $\beta_1,\ldots,\beta_c$ be the roots, counted with
multiplicity, of the monic polynomial
\[
 x^c-u_1x^{c-1}+\cdots+(-1)^cu_c\in\ZZ[x].
\]
These roots are algebraic integers.
In $H^*(X,\CC)$ we have
\begin{equation}\label{eq:root-classes}
 c(E)=\prod_{i=1}^c(1+\beta_iH),\qquad
 c(\cN_X)=c(E(1))=\prod_{i=1}^c\bigl(1+(1+\beta_i)H\bigr).
\end{equation}

Put $S_\beta=\sum_{i=1}^c\beta_i$.
The adjunction formula gives $c_1(\cN_X)=(n+c+1+e_X)H$,
and the self-intersection formula gives $c_c(\cN_X)=dH^c$.
Hence
\begin{equation}\label{eq:root-identities}
 S_\beta=n+1+e_X,\qquad d=\prod_{i=1}^c(1+\beta_i).
\end{equation}

The hypothesis $(3e_X-1)c\le n+3$ and \eqref{eq:root-identities} give
$S_\beta\le n+4/3+(n+3)/(3c)$. Since $n\ge10^5$, we obtain
\begin{equation}\label{eq:root-sum}
 S_\beta\le1.17n\quad(c\ge2),\qquad S_\beta\le9n/8\quad(c\ge3).
\end{equation}

To prove Proposition~\ref{prop:roots}, it suffices to show that
the $\beta_i$ are positive integers.

\subsubsection{Sign changes and the arguments of the roots}

\begin{lemma}\label{lem:root-sign}
The numbers $\beta_1,\ldots,\beta_c$ are nonzero.
For every $\varepsilon>0$ there exist pairwise distinct nonzero
complex numbers $z_1,\ldots,z_c$ with $|z_i-\beta_i|<\varepsilon$
for all $i$ and with the following property. For each choice of
indices $0\le j_0<\cdots<j_c\le n$ there are positive real numbers
$a_0,\ldots,a_c$ such that
\begin{equation}\label{eq:root-alternation}
 \sum_{h=0}^c(-1)^h a_h z_i^{j_h}=0\qquad(1\le i\le c).
\end{equation}
Consequently, for every $\gamma_1,\ldots,\gamma_c\in\CC$,
the vector
\[
 \left(\re\sum_{i=1}^c\gamma_i z_i^j\right)_{j=0}^n
\]
has at most $c-1$ sign changes when zero coordinates are omitted.
In particular, $|\arg\beta_i|\le\pi(c-1)/n$ for every $i$.
\end{lemma}

\begin{proof}
Put $V=\CC^{n+c+1}$ and identify $\PP^{n+c}$ with $\PP(V^\vee)$.
The Euler and normal sequences give a surjection
$V\otimes\OO_X\twoheadrightarrow E$.
For $w\in V$ denote by $s_w$ the section of $E$ induced by $w$.
If $w\ne0$, then $s_w$ vanishes at a closed point $x\in X$ if and only if
$[w]\in T_{X,x}$.
If the zero scheme of $s_w$ were empty, we would have $[w]\notin X$,
and the projection $\rho_{[w]}|_X\colon X\to\Pi_{[w]}$
would be unramified. By Zak's theorem
\cite[\S3, Theorem~3(b) and Remark~1]{Zak}, we would have
$3n\le2(n+c-2)$, contrary to $n\ge4c$.

The incidence variety of pairs $(x,w)$ with $s_w(x)=0$ is the
total space of the kernel of $V\otimes\OO_X\twoheadrightarrow E$.
It is smooth of dimension $n+\dim V-c$ and maps onto $V$.
Thus for general $w$ the zero scheme of $s_w$ is nonempty and
smooth of codimension $c$. Its class is $c_c(E)$, so
\[
 d\prod_{i=1}^c\beta_i=\int_X c_c(E)H^{n-c}>0.
\]

\smallskip\noindent\emph{Positivity of Schur polynomials for rectangular partitions.}
Write $h_j$ for the complete homogeneous symmetric
polynomial of degree $j$, with $h_0=1$ and $h_j=0$ for $j<0$,
and $s_\lambda$ for the Schur polynomial indexed by a partition $\lambda$.
For $t>0$ put $\alpha=(\beta_1+t,\ldots,\beta_c+t)$.
We first prove that $s_{(a^b)}(\alpha)>0$ for every rectangular
partition with $a,b\ge1$, $b\le c$ and $m=a+b-1\le n$.

Let $X_m$ be a smooth general linear section of $X$ of dimension $m$.
Put
\[
 P=\PP_{X_m}(E|_{X_m}),\qquad \xi=c_1(\OO_P(1)),\qquad
 d_P=\dim P=m+c-1,\qquad q=b-1.
\]
The surjection $V\otimes\OO_X\twoheadrightarrow E$ gives a closed
embedding $P\hookrightarrow X_m\times\PP(V)$.
Consequently, $\eta=\xi+tH$ is a K\"ahler class.

For $0\le j\le d_P$, let $\mathcal H_j\subset H^{2j}(P,\RR)$
be the subspace spanned by monomials in $H$ and $\xi$.
Since the Chern classes of $E|_{X_m}$ are multiples
of powers of $H$, the projective bundle formula shows that $\mathcal H_j$
has basis
\[
 \{H^u\xi^v\mid u+v=j,\ 0\le u\le m,\ 0\le v<c\}.
\]
The integration pairing between $\mathcal H_j$ and $\mathcal H_{d_P-j}$ is
perfect. Indeed, if $AH^u\xi^v$ is the term of largest $\xi$-degree
of a nonzero element $\delta\in \mathcal H_j$, then
\[
 \int_P\delta H^{m-u}\xi^{c-1-v}
 =A\int_P H^m\xi^{c-1}=Ad\ne0.
\]
Since $2q\le d_P$, the hard Lefschetz theorem gives an injection
$\eta^{d_P-2q}\colon \mathcal H_q\to \mathcal H_{d_P-q}$. The two spaces have the same
dimension, so this map is an isomorphism. Thus the bilinear form
$(\delta,\delta')\mapsto\int_P\delta\delta'\eta^{d_P-2q}$ on $\mathcal H_q$
is nondegenerate.

Since $\eta=\xi+tH$, the classes $H^{q-j}\eta^j$ for $0\le j\le q$
form a basis of $\mathcal H_q$. To apply the Jacobi--Trudi
identity directly, we use this basis in opposite orders for the
two arguments of the bilinear form. Let $M$ be its matrix with
respect to $(H^i\eta^{q-i})_{i=0}^q$ in the first argument and
$(H^{q-j}\eta^j)_{j=0}^q$ in the second. As $m-q=a$, we have
\[
 M_{ij}=\int_P H^{q+i-j}\eta^{d_P-q-i+j}
       =d\,h_{a-i+j}(\alpha)
 \qquad(0\le i,j\le q).
\]
For every positive integer $t$, the second equality follows from
the projective bundle formula applied to $E(t)|_{X_m}$.
Since both sides are polynomials in $t$, it holds for every real $t$.

For $t>0$ the bilinear form is nondegenerate. As $q=b-1$,
the Jacobi--Trudi identity gives
\[
 0\ne\det M=d^b\det\bigl(h_{a-i+j}(\alpha)\bigr)_{0\le i,j<b}
       =d^b s_{(a^b)}(\alpha).
\]
Since $\eta=\xi+tH$, the entries of $M$ belong to $\RR[t]$.
Thus $s_{(a^b)}(\alpha)$ is a real polynomial in $t$ with no
positive root.
Since $s_{(a^b)}$ is homogeneous of degree $ab$, the coefficient
of $t^{ab}$ in $s_{(a^b)}(\alpha)$ is $s_{(a^b)}(1,\ldots,1)$,
which is positive because $b\le c$.
Hence $s_{(a^b)}(\alpha)>0$ for every $t>0$.

\smallskip\noindent\emph{Positivity of the $b\times b$ minors in the first $b$ rows.}
Consider the matrix
\[
 \big(h_{j-i}(\alpha)\big)_{0\le i<c,\,0\le j\le n}.
\]
For a set $I$ of $b$ column indices, $1\le b\le c$, let $\Delta(I)$
be the minor on the first $b$ rows and the columns indexed by $I$
in increasing order. For $I=\{a,a+1,\ldots,a+b-1\}$, the
Jacobi--Trudi identity gives $\Delta(I)=s_{(a^b)}(\alpha)>0$
if $a>0$, and $\Delta(I)=1$ if $a=0$.

We prove that $\Delta(I)>0$ for every $I$ by induction on $b$ and,
for fixed $b$, on $\max I-\min I$. If the indices are not consecutive,
insert a missing index between $\min I$ and $\max I$ to obtain
$J=\{j_1<\cdots<j_{b+1}\}$. Let $j_l$ be the inserted index.
Write $\Delta_u=\Delta(J\setminus\{j_u\})$ for $1\le u\le b+1$
and $\Delta_{u,v}=\Delta(J\setminus\{j_u,j_v\})$ for
$1\le u<v\le b+1$.
The Pl\"ucker relation for the first $b-1$ and $b$ rows gives
\[
 \Delta_l\Delta_{1,b+1}
 =\Delta_1\Delta_{l,b+1}+\Delta_{b+1}\Delta_{1,l}.
\]
The induction hypothesis for $b-1$ gives $\Delta_{u,v}>0$.
Deleting either endpoint of $J$ decreases the difference between
the largest and smallest indices. The induction hypothesis for
fixed $b$ therefore gives $\Delta_1>0$ and $\Delta_{b+1}>0$.
Hence $\Delta(I)=\Delta_l>0$.

For $I=\{j_1<\cdots<j_c\}$, let $\lambda(I)$ be the partition
with parts $\lambda(I)_{c+1-k}=j_k-k+1$ for $1\le k\le c$.
The Jacobi--Trudi identity gives $\Delta(I)=s_{\lambda(I)}(\alpha)>0$.

\smallskip\noindent\emph{The cofactor relation and sign changes.}
Fix $\varepsilon>0$ and choose $0<t<\varepsilon/2$.
We perturb the nonreal $\beta_i+t$ in conjugate pairs and the real
ones along the real axis to obtain pairwise
distinct nonzero numbers $z_i$ with $|z_i-(\beta_i+t)|<\varepsilon/2$.
The finitely many Schur polynomials $s_{\lambda(I)}$ remain real
and positive for sufficiently small such perturbations.
We then have $|z_i-\beta_i|<\varepsilon$ for all $i$, and the
alternant formula gives
\[
 \frac{\det(z_i^{j_k})_{1\le i,k\le c}}
      {\det(z_i^{k-1})_{1\le i,k\le c}}
 =s_{\lambda(I)}(z_1,\ldots,z_c)>0.
\]

For $0\le j_0<\cdots<j_c\le n$, put
$I_h=\{j_0,\ldots,j_c\}\setminus\{j_h\}$ for $0\le h\le c$.
Dividing the cofactor relation among columns $j_0,\ldots,j_c$
of $(z_i^j)_{1\le i\le c,\,0\le j\le n}$ by
$\det(z_i^{k-1})_{1\le i,k\le c}$ gives
\eqref{eq:root-alternation} with
\[
 a_h=s_{\lambda(I_h)}(z_1,\ldots,z_c)>0.
\]
For $\gamma_1,\ldots,\gamma_c\in\CC$ put
$y_j=\re\sum_{i=1}^c\gamma_i z_i^j$ for $0\le j\le n$.
Multiply the $i$-th equation in \eqref{eq:root-alternation} by
$\gamma_i$ and sum over $1\le i\le c$. Since the $a_h$ are real,
taking real parts gives
\begin{equation*}\label{eq:real-alternation}\tag{\ref*{eq:root-alternation}a}
 \sum_{h=0}^c(-1)^h a_h y_{j_h}=0.
\end{equation*}
If $y_{j_0},\ldots,y_{j_c}$ were nonzero and alternated in sign,
all the terms in \eqref{eq:real-alternation} would have the same
sign, since $a_h>0$ for every $h$.

Fix $i$ and let $\theta$ be uniformly distributed on $[0,2\pi]$.
The coordinates of
$(\re(e^{\sqrt{-1}\theta}z_i^j))_{j=0}^n$ are almost surely nonzero.
Two consecutive coordinates have opposite signs with probability
$|\arg z_i|/\pi$. Hence the expected number of sign changes is
$n|\arg z_i|/\pi\le c-1$. Letting $\varepsilon$ tend to zero gives
$|\arg\beta_i|\le\pi(c-1)/n$.
\end{proof}

\subsubsection{Inequalities for the roots and the degree}

\begin{lemma}\label{lem:root-size}
For $1\le i\le c$ we have
\begin{equation}\label{eq:root-size}
 \re\beta_i>0,\quad |\im\beta_i|\le50,\quad
 \sum_{j=1}^c|\beta_j|<2n,\quad \log d<0.55n.
\end{equation}
\end{lemma}

\begin{proof}
Since $n\ge4c$, Lemma~\ref{lem:root-sign} gives
$|\arg\beta_i|<\pi/4$. Thus $\re\beta_i>0$ and
$\sum_i|\beta_i|\le\sqrt2 S_\beta<2n$ by \eqref{eq:root-sum}.
By \eqref{eq:root-identities} and the arithmetic--geometric mean inequality,
\[
 d=\prod_i|1+\beta_i|\le\prod_i(1+|\beta_i|)
 \le(1+2n/c)^c.
\]
Since $x\log(1+2/x)$ is increasing for $x>0$ and $c/n\le1/4$,
we obtain $\log d\le(n/4)\log9<0.55n$.

To prove that $|\im\beta_i|\le50$ for every $i$, choose
$z_1,\ldots,z_c$ as in
Lemma~\ref{lem:root-sign}, sufficiently close to the $\beta_i$
that $\re z_i>0$ for every $i$ and $\sum_i|z_i|<2n$.
It suffices to consider a nonreal $z$ among them with $R=|z|\ge50$.
Put $\zeta=z/R$ and $U_R=2n/R$. Denote the numbers among
$z_1/R,\ldots,z_c/R$ of absolute value at most $1/3$ by
$w_1,\ldots,w_b$. Then $\sum_{i=1}^b|w_i|\le U_R$ and $c-b\le3U_R$.

If $b>0$, the Vandermonde matrix
$(w_i^j)_{0\le j<b,\,1\le i\le b}$ is invertible, so there exist
$\gamma_1,\ldots,\gamma_b\in\CC$ such that the sequence
$g_j=\sum_{i=1}^b\gamma_i w_i^j$, $j\ge0$, satisfies
$g_j=\zeta^j$ for $0\le j<b$. If $b=0$, put $g_j=0$ for every $j\ge0$.

Put $J=\lfloor n/2\rfloor$. We claim that $|g_j|<1/2$ for $j\ge J$.
We may assume $b>0$. Write
\[
 \sum_{j\ge0}g_jv^j=\sum_{i=1}^b\frac{\gamma_i}{1-w_i v}
 =\frac{P(v)}{A(v)},\qquad A(v)=\prod_{i=1}^b(1-w_i v).
\]
Since $\deg P<b$ and $g_j=\zeta^j$ for $j<b$, the polynomial $P$
is obtained from the power series $A(v)/(1-\zeta v)$ by retaining
the terms of degree less than $b$. As $|\zeta|=1$, each coefficient
of $P$ has absolute value at most $\prod_i(1+|w_i|)$.
Thus $|P(v)|\le2^b\prod_i(1+|w_i|)$ on $|v|=2$, and Cauchy's
estimate gives
\[
 |g_j|\le2^{b-j}\prod_{i=1}^b\frac{1+|w_i|}{1-2|w_i|}
 \le2^{b-j+6U_R}.
\]
Indeed, the function $\log_2((1+x)/(1-2x))$ is convex on $[0,1/3]$
and takes the values $0$ and $2$ at the endpoints, so it is at
most $6x$ there. Since $b+6U_R\le n/4+12n/50=0.49n$, we have
$|g_j|\le2^{1-n/100}<1/2$ for $j\ge J$.

Put $\phi=|\arg z|$. We show that $(n-J)\phi<(c-b)\pi$.
Suppose to the contrary that $(n-J)\phi\ge(c-b)\pi$.
For $0\le h\le c-b$, choose an integer $j_h$ nearest to
$J+h\pi/\phi$. Since $0<\phi<\pi/2$, we have
$J=j_0<\cdots<j_{c-b}\le n$. For $0\le j\le n$, put
\[
 x_j=R^j\re\bigl(\zeta^{-J}(\zeta^j-g_j)\bigr).
\]
We have $x_j=0$ for $0\le j<b$ since $g_j=\zeta^j$ in this range.
For $0\le h\le c-b$, the choice of $j_h$ gives
$|(j_h-J)\phi-h\pi|\le\phi/2$. Since $|g_{j_h}|<1/2<\cos(\phi/2)$,
we obtain
\[
 (-1)^h x_{j_h}
 \ge R^{j_h}\bigl(\cos(\phi/2)-|g_{j_h}|\bigr)>0.
\]

Since $R\zeta$ and $Rw_1,\ldots,Rw_b$ occur among $z_1,\ldots,z_c$,
the vector $(x_j)_{j=0}^n$ is the real part of a complex linear
combination of the rows of $(z_i^j)_{1\le i\le c,\,0\le j\le n}$.
Take the first $b$ indices $0,\ldots,b-1$ followed by
$j_0,\ldots,j_{c-b}$. They are in increasing order since
$b\le c\le n/4\le J=j_0$. Choose $a_0,\ldots,a_c>0$
for these indices as in \eqref{eq:root-alternation}.
Applying \eqref{eq:real-alternation} to $(x_j)_{j=0}^n$ gives
\[
 0=\sum_{j=0}^{b-1}(-1)^j a_j x_j
   +\sum_{h=0}^{c-b}(-1)^{b+h}a_{b+h}x_{j_h}.
\]
Since $x_j=0$ for $0\le j<b$ and $(-1)^h x_{j_h}>0$ for
$0\le h\le c-b$, the right-hand side has sign $(-1)^b$,
a contradiction.

Since $n-J\ge n/2$, we obtain
\[
 |\im z|\le R\phi<\frac{\pi R(c-b)}{n-J}
 \le\frac{3\pi R U_R}{n-J}\le12\pi<50.
\]
Thus $|\im z_i|<50$ for every $i$. Letting the $z_i$ tend to the
$\beta_i$ gives $|\im\beta_i|\le50$.
\end{proof}

\subsubsection{Valuation inequalities for sums over the roots outside $\ZZ$}

Put
\[
 B=\{\beta_1,\ldots,\beta_c\}\setminus\ZZ,\qquad r_B=|B|,\qquad
 m_\beta=\#\{1\le i\le c:\beta_i=\beta\}\quad(\beta\in B).
\]
For $g\in\QQ[x]$, set
\[
 T(g)=\sum_{\beta\in B}m_\beta g(\beta)
     =\sum_{\substack{1\le i\le c\\ \beta_i\notin\ZZ}}g(\beta_i).
\]
Since $x^c-u_1x^{c-1}+\cdots+(-1)^cu_c\in\ZZ[x]$, Galois
conjugation permutes the elements of $B$ and preserves their
multiplicities. Hence $T(g)\in\QQ$.

\begin{lemma}\label{lem:root-arithmetic}
Let $0\le m\le n$ be an integer and let $g\in\QQ[x]$ be an
integer-valued polynomial of degree at most $m$. For every
prime $\ell$ we have
\begin{equation}\label{eq:root-integer}
 \begin{aligned}
 v_\ell(T(g))&\ge0 &&\text{if $m\le m_0$ or $\ell\nmid d$},\\
 v_\ell(T(g))&\ge-v_\ell(d)-\frac{(m-m_0)_+}{\ell-1}
 &&\text{in all cases}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 F(y)=\sum_{i=1}^c(1+y)^{\beta_i}
     =\sum_{j\ge0}a_jy^j,\qquad
 a_j=\sum_{i=1}^c\binom{\beta_i}{j}.
\]
Since $\binom{x}{j}$ is integer-valued, we have
\[
 a_j-T\left(\binom{x}{j}\right)
 =\sum_{\substack{1\le i\le c\\ \beta_i\in\ZZ}}\binom{\beta_i}{j}
 \in\ZZ\qquad(j\ge0).
\]
In particular, $a_j\in\QQ$.
The binomial polynomials $\binom{x}{j}$, $0\le j\le m$, form a
$\ZZ$-basis of the integer-valued polynomials of degree at most $m$.
Thus it suffices to prove \eqref{eq:root-integer} for $a_j$ in
place of $T(g)$ and $j$ in place of $m$.

For projective space we use
\[
 K^0_{\mathrm{top}}(\PP^N)=\ZZ[y_N]/(y_N^{N+1}),\qquad
 y_N=[\OO_{\PP^N}(-1)]-1.
\]
The Chern character is injective on
$K^0_{\mathrm{top}}(\PP^N)\otimes\QQ$.
The factorization of $c(E)$ in \eqref{eq:root-classes} gives
\[
 \ch(E^\vee)=\sum_{i=1}^c\exp(-\beta_iH)=F(\exp(-H)-1).
\]

To prove that $a_0,\ldots,a_{m_0}$ are integers, we follow
Li \cite[proof of Lemma~4.2]{LiBarthIonescu}.
Let $i\colon X\hookrightarrow\PP^{n+c}$ be the inclusion.
Fix a linear inclusion $j\colon\PP^{m_0}\hookrightarrow\PP^{n+c}$.
By the Barth--Larsen theorem \cite[Theorem~4]{Catanese},
$\pi_q(\PP^{n+c},X)=0$ for $1\le q\le n-c$.
Hence there exists a continuous map $u\colon\PP^{m_0}\to X$
such that $i\circ u$ is homotopic to $j$. In particular,
$u^*\OO_X(-1)\simeq\OO_{\PP^{m_0}}(-1)$ as topological line bundles.
Pulling back the formula for $\ch(E^\vee)$ along $u$ and using
the injectivity of the Chern character on
$K^0_{\mathrm{top}}(\PP^{m_0})\otimes\QQ$, we obtain
\[
 [u^*E^\vee]=F(y_{m_0})
 \qquad\text{in }K^0_{\mathrm{top}}(\PP^{m_0})\otimes\QQ.
\]
Since the class on the left is integral, so are $a_0,\ldots,a_{m_0}$.

To study $a_{m_0+1},\ldots,a_n$, put
\[
 Q(y)=\prod_{k=1}^c\frac{(1+y)^{1+\beta_k}-1}{y}\in\QQ[[y]].
\]
Let
\[
 i_*^K\colon K^0_{\mathrm{top}}(X)\longrightarrow
 K^0_{\mathrm{top}}(\PP^{n+c})
\]
be the Gysin homomorphism in topological $K$-theory and let $i_*^H$
denote the Gysin homomorphism in cohomology.
By the Riemann--Roch theorem of Atiyah and Hirzebruch
\cite[Theorem~(3.3)(i)]{AtiyahHirzebruch},
\[
 \ch(i_*^K\epsilon)=i_*^H\bigl(\ch(\epsilon)\operatorname{td}(\cN_X)^{-1}\bigr)
 \qquad\text{for }\epsilon\in K^0_{\mathrm{top}}(X).
\]

Put $h=c_1(\OO_{\PP^{n+c}}(1))$. The projection formula gives
$i_*^H(H^a)=dh^{a+c}$ for $0\le a\le n$. By the factorization
of $c(\cN_X)$ in \eqref{eq:root-classes}, we have
\[
 \operatorname{td}(\cN_X)^{-1}
 =\prod_{k=1}^c\frac{1-\exp(-(1+\beta_k)H)}{(1+\beta_k)H}.
\]
Since $\ch(y_{n+c})=\exp(-h)-1$ and
$d=\prod_k(1+\beta_k)$ by \eqref{eq:root-identities}, we obtain
\[
 \ch(i_*^K(1))=\prod_{k=1}^c\bigl(1-\exp(-(1+\beta_k)h)\bigr)
              =\ch\bigl((-y_{n+c})^cQ(y_{n+c})\bigr).
\]
For $\epsilon=[E^\vee]$, the projection formula gives
$\ch(i_*^K[E^\vee])=\ch(i_*^K(1))F(\exp(-h)-1)$.
Since the Chern character is injective on
$K^0_{\mathrm{top}}(\PP^{n+c})\otimes\QQ$, we have
\[
 i_*^K(1)=(-y_{n+c})^cQ(y_{n+c}),\qquad i_*^K[E^\vee]=(-y_{n+c})^cQ(y_{n+c})F(y_{n+c}).
\]
Both classes are integral, so the coefficients of $Q$ and $QF$
through degree $n$ are integers. If $\ell\nmid d$, then $Q(0)=d$
is an $\ell$-adic unit. Dividing $QF$ by $Q$ modulo $y^{n+1}$ gives
$v_\ell(a_j)\ge0$ for $0\le j\le n$.

Finally, put $F_{>m_0}=F-\sum_{j=0}^{m_0}a_jy^j$. The coefficients of $QF_{>m_0}$
through degree $n$ are integers, and those through degree $m_0$ vanish.
Extend $v_\ell$ to the splitting field of the polynomial with roots
$\beta_1,\ldots,\beta_c$. We have
\begin{equation}\label{eq:root-product}
 \frac{Q(y)}d=\prod_{k=1}^c
 \left(\sum_{j\ge0}\frac{\binom{\beta_k}{j}}{j+1}y^j\right).
\end{equation}
Since the $\beta_k$ are algebraic integers, we have
\[
 v_\ell\left(\frac{\binom{\beta_k}{j}}{j+1}\right)
 \ge-v_\ell((j+1)!)\ge-\frac{j}{\ell-1},
\]
where the last inequality follows from Legendre's formula
\cite[Theorem~416]{HardyWright}.
Each factor $U(y)$ on the right-hand side of
\eqref{eq:root-product} therefore satisfies
\begin{equation}\label{eq:root-valuation}
 v_\ell\bigl([y^j]U(y)\bigr)\ge-\frac{j}{\ell-1}\qquad(j\ge0).
\end{equation}

For formal power series $U$ and $V$ over the splitting field,
the identity
\[
 [y^j](UV)=U(0)[y^j]V+
 \sum_{h=1}^j([y^h]U)([y^{j-h}]V)
\]
shows that inequality~\eqref{eq:root-valuation} is preserved
under multiplication. Hence $Q/d$ satisfies \eqref{eq:root-valuation}.
Now take $U=Q/d$ and $V=(Q/d)^{-1}$. Since $U(0)=V(0)=1$ and
$[y^j](UV)=0$ for $j\ge1$, induction on $j$ gives
\eqref{eq:root-valuation} for $(Q/d)^{-1}$.

For $m_0<j\le n$, the coefficient of $y^j$ in
$F_{>m_0}=d^{-1}(QF_{>m_0})(Q/d)^{-1}$ is $a_j$.
Only the coefficients of $QF_{>m_0}$ in degrees $m_0+1$ through
$j$ contribute, and these are integers. Applying
\eqref{eq:root-valuation} to $(Q/d)^{-1}$ in degrees $0$ through
$j-m_0-1$, we obtain
\[
 v_\ell(a_j)\ge-v_\ell(d)-\frac{j-m_0-1}{\ell-1},
\]
which proves the lemma.
\end{proof}

\subsection{The roots are integers}\label{sec:integrality}

Under the hypotheses of Proposition~\ref{prop:roots}, we shall
show that $B=\varnothing$. If $B\ne\varnothing$, then $r_B\ge2$,
since $B$ is invariant under Galois conjugation and contains
no rational numbers.

To isolate the contribution of a single root to $T(g)$ by Lagrange
interpolation, we use the sums $T(x^ug)$ for $0\le u<r_B$.
If $g$ is integer-valued, then so is each $x^ug$. Hence
\eqref{eq:root-integer} applies to all these sums provided that
$\deg g\le n-r_B+1$. We first show that $r_B\le29$, so that
$n-r_B+1\ge n-28$.

\subsubsection{The number of distinct roots outside $\ZZ$}

We shall use two estimates for binomial polynomials. Put
\[
 \mathcal G(v)=v\log v+(1-v)\log(1-v)\qquad(0<v<1)
\]
and set $\mathcal G(0)=\mathcal G(1)=0$.

Let $m$ be a positive integer and let $z=a+\sqrt{-1}y$, where $a,y\in\RR$
and $a\ge0$. Put $h=\lfloor a\rfloor+1$. If $a<m$, then
\begin{equation}\label{eq:root-near}
 \left|\binom zm\right|
 \le\frac{e^{\pi|y|}}{\binom mh}
 \le(m+1)\exp\bigl(\pi|y|+m\mathcal G(h/m)\bigr).
\end{equation}
For $t=\lfloor m/3\rfloor$ we have
\begin{equation}\label{eq:root-binomial}
 \log\left|\binom{\beta+t}{m}\right|
 \le -0.63m+(\re\beta)\log4+160+\log(m+1)
 \qquad(\beta\in B).
\end{equation}

\begin{proof}[Proof of \eqref{eq:root-near} and \eqref{eq:root-binomial}]
For each integer $u$ with $0\le u<m$ put
\[
 j_u=\begin{cases}
 h-u&\text{if }u<h,\\
 u-h+1&\text{if }u\ge h.
 \end{cases}
\]
Since $h-1\le a<h$, we have $|a-u|\le j_u$.
Each positive integer occurs at most twice among the $j_u$.
Consequently,
\begin{equation}\label{eq:root-factorials}
 \left|\binom zm\right|
 \le\frac1{m!}\prod_{u=0}^{m-1}\sqrt{j_u^2+y^2}
 \le\frac{\prod_{u=0}^{m-1}j_u}{m!}
     \prod_{j\ge1}\left(1+\frac{y^2}{j^2}\right).
\end{equation}
Here
\[
 \frac{\prod_{u=0}^{m-1}j_u}{m!}
 =\begin{cases}
 \binom mh^{-1}&\text{if }h\le m,\\
 \binom hm&\text{if }h>m,
 \end{cases}
 \qquad
 \sum_{j\ge1}\log(1+y^2/j^2)
 \le\int_0^\infty\log(1+y^2/x^2)\,dx=\pi|y|.
\]

For $h<m$ put $v=h/m$. The term with index $h$ is the largest
in the binomial expansion of $(v+(1-v))^m$, so
\[
 \binom mh e^{m\mathcal G(v)}=\binom mh v^h(1-v)^{m-h}\ge\frac1{m+1}.
\]
This proves \eqref{eq:root-near} for $h<m$. If $h=m$, the second
inequality in \eqref{eq:root-near} follows from $\mathcal G(1)=0$.

To prove \eqref{eq:root-binomial}, fix $\beta\in B$ and take
$z=\beta+t$. By \eqref{eq:root-size}, $a=\re\beta+t>t$ and
$|y|\le50$. Hence
\[
 m/3<h\le\re\beta+m/3+1.
\]
If $h\le m$, we use
\[
 \mathcal G(v)\le v\log4-\log3\qquad(1/3\le v\le1).
\]
Indeed, $\mathcal G$ is convex, and the inequality holds at both endpoints
since $\mathcal G(1/3)=(\log4)/3-\log3$ and $\mathcal G(1)=0$.
Thus \eqref{eq:root-near} gives
\[
 \left|\binom{\beta+t}{m}\right|
 \le(m+1)e^{50\pi}\frac{4^h}{3^m}.
\]
If $h>m$, then $\frac{1}{m!}\prod_{u=0}^{m-1}j_u=\binom hm$.
Using \eqref{eq:root-factorials} with $|y|\le50$, we obtain
$\left|\binom{\beta+t}{m}\right|\le e^{50\pi}\binom hm$.
Moreover, $3^m\binom hm\le(1+3)^h$.
Now \eqref{eq:root-binomial} follows from
$h\le\re\beta+m/3+1$, $(\log4)/3-\log3<-0.63$ and
$50\pi+\log4<160$.
\end{proof}

\begin{lemma}\label{lem:root-count}
Fewer than $30$ distinct values of $\beta_i$ lie outside $\ZZ$.
\end{lemma}

\begin{proof}
Suppose that $r_B\ge30$. Fix a strict total order $\prec$ on $B$.
For each integer $M\ge0$, put $t_M=\lfloor M/3\rfloor$ and
\[
 V_M=\left(\binom{\beta+t_M}{M+i}\right)_{0\le i<r_B,\ \beta\in B},
 \qquad
 D_M=\det\left(T\left(\binom{x+t_M}{M+i}\binom{x}{j}\right)
                 \right)_{0\le i,j<r_B}\in\QQ.
\]
By the definition of $T$, we have
\[
 D_M=\det\left(V_M\operatorname{diag}(m_\beta)_{\beta\in B}V_0^{\mathsf T}\right)
 =\det V_M\cdot\det V_0\cdot\prod_{\beta\in B}m_\beta.
\]
To compute $\det V_M$, write
\[
 \binom{\beta+t_M}{M+i}
 =\binom{\beta+t_M}{M}\frac{M!}{(M+i)!}
   \prod_{u=0}^{i-1}(\beta+t_M-M-u).
\]
Factor $\binom{\beta+t_M}{M}$ out of column $\beta$ and
$M!/(M+i)!$ out of row $i$. Row $i$ now consists of the values
of a monic polynomial of degree $i$ at the points of $B$.
Subtracting a linear combination of rows $0,\ldots,i-1$ from
row $i$ for $i=1,\ldots,r_B-1$ gives the Vandermonde matrix
$(\beta^i)_{0\le i<r_B,\ \beta\in B}$.
Computing $\det V_M$ and $\det V_0$ in this way, we obtain
\begin{equation}\label{eq:root-Vandermonde}
 D_M=
 \prod_{\beta\in B}\left(m_\beta\binom{\beta+t_M}{M}\right)
 \prod_{\substack{\beta,\gamma\in B\\\beta\prec\gamma}}(\gamma-\beta)^2
 \prod_{i=0}^{r_B-1}\frac{M!}{i!(M+i)!}.
\end{equation}
The elements of $B$ are distinct and none belongs to $\ZZ$,
so $D_M\ne0$.

By the triangle inequality and \eqref{eq:root-size},
\[
 \frac1{\binom{r_B}{2}}
 \sum_{\substack{\beta,\gamma\in B\\\beta\prec\gamma}}|\beta-\gamma|
 \le\frac2{r_B}\sum_{\beta\in B}|\beta|<\frac{4n}{r_B}.
\]
Since $\sum_{\beta\in B}m_\beta\le c\le n$, the arithmetic--geometric
mean inequality gives
\[
 \prod_{\substack{\beta,\gamma\in B\\\beta\prec\gamma}}|\beta-\gamma|^2
 \le (4n/r_B)^{r_B(r_B-1)},\qquad
 \prod_{\beta\in B}m_\beta\le(n/r_B)^{r_B}.
\]

For the factorials in \eqref{eq:root-Vandermonde}, we use
$(M+i)!/M!\ge i!$ and
\[
\begin{aligned}
 2\sum_{i=0}^{r_B-1}\log(i!)
 &=r_B(r_B-1)\log r_B+2\sum_{j=1}^{r_B-1}(r_B-j)\log(j/r_B)\\
 &\ge r_B(r_B-1)\log r_B+2\int_0^{r_B}(r_B-x)\log(x/r_B)\,dx\\
 &=r_B(r_B-1)\log r_B-\tfrac32r_B^2,
\end{aligned}
\]
where the inequality holds since $(r_B-x)\log(x/r_B)$ is
increasing on $(0,r_B]$.
Since $r_B\le n/4$, we have
\[
 \log\frac{n}{r_B}+(r_B-1)\log\frac{4n}{r_B^2}
 =\log\frac{r_B}{4}+r_B\log\frac{4n}{r_B^2}
 \le\log n+r_B\log\frac{4n}{r_B^2}.
\]
Taking logarithms of absolute values in \eqref{eq:root-Vandermonde}
and dividing by $r_B$, we obtain
\begin{equation}\label{eq:root-determinant}
 \frac{\log|D_M|}{r_B}
 \le\log n+r_B\log\frac{4n}{r_B^2}+\frac32r_B
 +\frac1{r_B}\sum_{\beta\in B}\log\left|\binom{\beta+t_M}{M}\right|.
\end{equation}

\smallskip\noindent\emph{The case $r_B\ge n/8$.}
Take $M=0$ and write $D_0=p/q$ with $p,q\in\ZZ$ coprime
and $q>0$. Put $\Delta=(2r_B-1-m_0)_+$. Since
$m_0+1\ge3n/8\ge3r_B/2$, we have $\Delta\le r_B/2$.

For a permutation $\sigma$ of $\{0,\ldots,r_B-1\}$, let $b$ be
the number of indices $i$ with $i+\sigma(i)>m_0$.
The sum of the indices $i$ with $i+\sigma(i)>m_0$ and the sum
of their images under $\sigma$ are each at most $b(2r_B-1-b)/2$.
Hence
\[
 \sum_{i=0}^{r_B-1}(i+\sigma(i)-m_0)_+
 \le b(2r_B-1-b-m_0)\le b(\Delta-b)\le\Delta^2/4.
\]
In particular, $b\le\Delta$. The term corresponding to $\sigma$
in the expansion of $D_0$ is
\[
 \operatorname{sgn}(\sigma)\prod_{i=0}^{r_B-1}
 T\!\left(\binom{x}{i}\binom{x}{\sigma(i)}\right).
\]
The polynomial $\binom{x}{i}\binom{x}{\sigma(i)}$ is integer-valued
of degree $i+\sigma(i)\le 2r_B-2\le n$. By \eqref{eq:root-integer},
for every prime $\ell$ we have
\[
 v_\ell\!\left(T\!\left(\binom{x}{i}\binom{x}{\sigma(i)}\right)\right)
 \ge
 \begin{cases}
  0 & \text{if } i+\sigma(i)\le m_0,\\[3pt]
  -v_\ell(d)-\dfrac{i+\sigma(i)-m_0}{\ell-1}
    & \text{if } i+\sigma(i)>m_0.
 \end{cases}
\]
Thus the valuation of the term corresponding to $\sigma$ is at least
\[
 -b v_\ell(d)-\frac{1}{\ell-1}
 \sum_{i=0}^{r_B-1}(i+\sigma(i)-m_0)_+
 \ge -\Delta v_\ell(d)-\frac{\Delta^2}{4(\ell-1)}.
\]
Hence
\begin{equation}\label{eq:root-D0-valuation}
 v_\ell(D_0)\ge-\Delta v_\ell(d)-\frac{\Delta^2}{4(\ell-1)}.
\end{equation}

Since the $\beta_i$ are algebraic integers,
$i!j!\,T(\binom{x}{i}\binom{x}{j})$ is a rational algebraic
integer. Thus no prime $\ell>r_B$ divides $q$.
For every prime $\ell\le r_B\le n/4$ we have
\[
 v_\ell(n!)\ge\lfloor n/\ell\rfloor\ge\frac{3n}{4\ell},
 \qquad
 \frac1{\ell-1}\le\frac2\ell\le\frac{8}{3n}v_\ell(n!).
\]
Multiply \eqref{eq:root-D0-valuation} by $-\log\ell$ and sum over
$\ell\mid q$. Using $1/(\ell-1)\le 8v_\ell(n!)/(3n)$ and
$\log d<0.55n$ from \eqref{eq:root-size}, we obtain
\[
 \log q\le\Delta\log d+\frac{2\Delta^2}{3n}\log(n!)
 \le 2.2r_B^2+\frac{r_B^2}{6}\log n,
\]
where we used $\Delta\le r_B/2$ and $n\le8r_B$.
Since $4n/r_B^2\le256/n$, \eqref{eq:root-determinant} with $M=0$
now gives
\[
 \frac{\log|qD_0|}{r_B^2}
 \le 3.7+\log256-\frac56\log n+\frac{8\log n}{n}.
\]
The right-hand side decreases for $n\ge10^5$ and is less than
$-0.34$ at $n=10^5$. This contradicts $qD_0=p\in\ZZ\setminus\{0\}$.

\smallskip\noindent\emph{The case $30\le r_B<n/8$.}
Take $M=m_0-2r_B+2$. Since $m_0+1\ge3n/8$, we have $M\ge n/8$.
The polynomials $\binom{x+t_M}{M+i}\binom{x}{j}$ are integer-valued
and have degree at most $M+2r_B-2=m_0$.
Thus \eqref{eq:root-integer} gives $D_M\in\ZZ$.

Applying $\log x\le x-1$ to $x=2\sqrt n/r_B$, we obtain
\[
 r_B\log\frac{4n}{r_B^2}+\frac32r_B
 \le4\sqrt n-\frac{r_B}{2}.
\]
By \eqref{eq:root-size} and \eqref{eq:root-sum}, we have
$\sum_{\beta\in B}\re\beta\le S_\beta\le1.17n$.
Combining \eqref{eq:root-determinant} and \eqref{eq:root-binomial}
with $n/8\le M\le n$ and $r_B\ge30$, we obtain
\[
 \frac{\log|D_M|}{nr_B}
 \le\frac{2\log(n+1)+160+4\sqrt n}{n}
       -\frac{0.63}{8}+\frac{1.17\log4}{30}.
\]
Since $\log(n+1)/n$ decreases for $n>0$, the right-hand side is
at most its value at $n=10^5$, which is less than $-0.01$.
This contradicts $D_M\in\ZZ\setminus\{0\}$.
\end{proof}

\subsubsection{Reduction to a pair of real quadratic conjugates}

The polynomial $f(x)=\prod_{\gamma\in B}(x-\gamma)$ belongs to
$\ZZ[x]$ since the elements of $B$ are algebraic integers and
the Galois group permutes them. For $\beta\in B$, put
$A_\beta=m_\beta f'(\beta)$.

Put $k_0=n-r_B+1$ and $K=m_0-r_B+1$. By Lemma~\ref{lem:root-count},
we have $r_B\le29$. Since $m_0+1\ge3n/8$ and $n\ge10^5$, we obtain
\[
 k_0\ge n-28,\qquad K\ge3n/8-29>0.374n.
\]
In particular, $k_0<3K$.

For every prime $\ell$, put
\[
 K_\ell=
 \begin{cases}
  k_0&\text{if }\ell\nmid d,\\
  K&\text{if }\ell\mid d.
 \end{cases}
\]

\begin{lemma}\label{lem:root-local}
Let $\ell$ be a prime and fix an extension of $v_\ell$ to the
splitting field of $f$. For every $\beta\in B$ and all
$t,h\in\ZZ$ with $0\le h\le K_\ell$, we have
\begin{equation}\label{eq:root-local}
 v_\ell\left(A_\beta\binom{\beta+t}{h}\right)\ge0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $\beta\in B$ and write
\[
 \frac{f(x)}{x-\beta}
 =\prod_{\gamma\in B\setminus\{\beta\}}(x-\gamma)
 =\sum_{u=0}^{r_B-1}\alpha_{\beta,u}x^u,
\]
where the $\alpha_{\beta,u}$ are algebraic integers.
The polynomial $f(x)/(x-\beta)$ vanishes on $B\setminus\{\beta\}$
and takes the value $f'(\beta)$ at $\beta$. Hence for every
$g\in\QQ[x]$ we have
\begin{equation}\label{eq:root-interpolation}
 \sum_{u=0}^{r_B-1}\alpha_{\beta,u}T(x^ug)
 =m_\beta f'(\beta)g(\beta)=A_\beta g(\beta).
\end{equation}

Take $g(x)=\binom{x+t}{h}$ with $t,h\in\ZZ$ and $0\le h\le K_\ell$.
For $0\le u<r_B$, the integer-valued polynomial $x^ug(x)$ has degree
at most $K_\ell+r_B-1$, which equals $n$ if $\ell\nmid d$ and $m_0$
if $\ell\mid d$. Hence \eqref{eq:root-integer} gives
$v_\ell(T(x^ug))\ge0$. Since $v_\ell(\alpha_{\beta,u})\ge0$
for every $u$, \eqref{eq:root-interpolation} gives \eqref{eq:root-local}.
\end{proof}

\begin{lemma}\label{lem:root-denominator}
Suppose that $B\ne\varnothing$. For $t\in\ZZ$, write
\[
 \prod_{\beta\in B}\binom{\beta+t}{k_0}
 =\frac{p_t}{q_t}\in\QQ^\times,
\]
where $p_t,q_t\in\ZZ$ are coprime and $q_t>0$.
Then $\log q_t<0.09nr_B$.
\end{lemma}

\begin{proof}
For each prime $\ell$, fix an extension of $v_\ell$ to the splitting
field of $f$.
For every $\QQ$-automorphism $\sigma$ of this field, we have
\[
 m_{\sigma(\beta)}=m_\beta,\qquad
 \sigma(A_\beta)=m_\beta f'(\sigma(\beta))=A_{\sigma(\beta)}
 \qquad(\beta\in B).
\]
Hence $A=\prod_{\beta\in B}A_\beta$ is rational.
Since $f\in\ZZ[x]$ has simple roots, each $A_\beta=m_\beta f'(\beta)$
is a nonzero algebraic integer. Thus $A\in\ZZ\setminus\{0\}$.
For $\ell\nmid d$, \eqref{eq:root-local}
with $h=k_0$ gives
\begin{equation}\label{eq:root-qt-coprime}
 v_\ell(q_t)\le v_\ell(A).
\end{equation}

Fix a prime $\ell\mid d$. In this case \eqref{eq:root-local}
applies only to binomial polynomials of degree at most $K$.
We therefore group the factors in
\begin{equation}\label{eq:root-falling-product}
 k_0!\binom{\beta+t}{k_0}=\prod_{i=0}^{k_0-1}(\beta+t-i)
 \qquad(\beta\in B)
\end{equation}
into consecutive blocks of at most $K$ factors each.

Let $a\ge0$ be the largest integer such that $\ell^a\le K$.
Put $b=\lfloor K/\ell^a\rfloor\ell^a$ and write $k_0=jb+s$,
where $0\le s<b$. Since $b>K/2$ and $k_0<3K$, we have $j\le5$.
Put $M_\ell=k_0!/((b!)^j s!)$. In \eqref{eq:root-falling-product}
we group the first $jb$ factors into $j$ consecutive blocks of
length $b$, leaving $s$ factors. Thus
\[
 M_\ell\binom{\beta+t}{k_0}
 =\binom{\beta+t-jb}{s}
   \prod_{i=0}^{j-1}\binom{\beta+t-ib}{b}.
\]
Since $s<b\le K_\ell$, we can apply \eqref{eq:root-local} with
$h=s$ and $h=b$ to obtain
\[
 v_\ell\!\left(M_\ell\binom{\beta+t}{k_0}\right)
 \ge -(j+1)v_\ell(A_\beta)\qquad(\beta\in B).
\]
Summing over $\beta\in B$ gives
\[
 r_B v_\ell(M_\ell)+v_\ell(p_t/q_t)\ge -(j+1)v_\ell(A).
\]
Since $p_t$ and $q_t$ are coprime, we have
$v_\ell(q_t)=\max\{0,-v_\ell(p_t/q_t)\}$. Thus
\begin{equation}\label{eq:root-qt-divisor}
 v_\ell(q_t)\le(j+1)v_\ell(A)+r_B v_\ell(M_\ell)
 \le6v_\ell(A)+r_B v_\ell(M_\ell).
\end{equation}

We apply Legendre's formula \cite[Theorem~416]{HardyWright}
to the factorials in $M_\ell$. The contributions of $\ell^u$ for
$1\le u\le a$ cancel since $\ell^a\mid b$ and $k_0=jb+s$.
Put $h=\lfloor k_0/\ell^{a+1}\rfloor$. Since $s<b<\ell^{a+1}$,
we have
\[
 v_\ell(M_\ell)=\sum_{u>a}\left\lfloor\frac{k_0}{\ell^u}\right\rfloor
 =h+v_\ell(h!).
\]
Since $k_0<3K<3\ell^{a+1}$, we have $h\le2$ and hence $v_\ell(M_\ell)\le3$.
If $\sqrt n<\ell\le K$, then $\ell^{a+1}\ge\ell^2>n\ge k_0$,
so $h=0$ and $v_\ell(M_\ell)=0$.

Let $\ell>K$ be a prime dividing $d$. By \eqref{eq:root-identities},
we have $v_\ell(1+\beta_i)>0$ for some $i$. If $\beta_i\notin\ZZ$,
then $\ell$ divides the nonzero integer
$(-1)^{r_B}f(-1)=\prod_{\beta\in B}(1+\beta)$,
since every factor has nonnegative valuation.
If $\beta_i\in\ZZ$, then $\ell\mid 1+\beta_i$ and $\beta_i\ge K$.
By \eqref{eq:root-size} and \eqref{eq:root-sum}, all the real parts
$\re\beta_i$ are positive and their sum is $S_\beta\le1.17n<4K$.
Thus at most three indices satisfy $\beta_i\in\ZZ$ and $\beta_i\ge K$.
Since $|1+\beta_i|\le1+S_\beta+50<2n$ for every $i$, we obtain
\[
 \sum_{\substack{\ell\text{ prime}\\\ell\mid d,\ \ell>K}}\log\ell
 \le(r_B+3)\log(2n).
\]

For each $\beta\in B$, we have
\[
 |A_\beta|=m_\beta
 \prod_{\gamma\in B\setminus\{\beta\}}|\beta-\gamma|
 \le(2n)^{r_B}
\]
since $m_\beta\le c$ and $\sum_i|\beta_i|<2n$ by \eqref{eq:root-size}.
By \cite[Theorem~415]{HardyWright}, applied to $\lfloor\sqrt n\rfloor$,
we have
\[
 \sum_{\substack{\ell\text{ prime}\\\ell\le\sqrt n}}\log\ell
 <\sqrt n\log4.
\]
For $\ell\mid d$, we have $v_\ell(M_\ell)=0$ if $\sqrt n<\ell\le K$
and $v_\ell(M_\ell)\le3$ otherwise.
Using \eqref{eq:root-qt-coprime} for $\ell\nmid d$ and
\eqref{eq:root-qt-divisor} for $\ell\mid d$, we obtain
\[
 \begin{aligned}
 \frac{\log q_t}{r_B}
 &=\frac1{r_B}\sum_{\ell\text{ prime}}v_\ell(q_t)\log\ell\\
 &\le\frac6{r_B}\log|A|
      +3\sum_{\substack{\ell\text{ prime}\\\ell\le\sqrt n}}\log\ell
      +3\sum_{\substack{\ell\text{ prime}\\\ell\mid d,\ \ell>K}}\log\ell\\
 &\le3\sqrt n\log4+(9r_B+9)\log(2n)<0.09n.
 \end{aligned}
\]
Indeed, for $n\ge10^5$ and $r_B\le29$ we have
\[
 \frac{3\log4}{\sqrt n}+\frac{(9r_B+9)\log(2n)}n
 \le\frac{3\log4}{\sqrt{10^5}}+\frac{270\log(2\cdot10^5)}{10^5}
 <0.05.
\]
\end{proof}

\begin{lemma}\label{lem:root-pair}
If $B\ne\varnothing$, then $B=\{\beta,\gamma\}$, where $\beta$ and
$\gamma$ are real quadratic conjugates with $\beta-\gamma>0.8n$.
Both have multiplicity one among the $\beta_i$.
\end{lemma}

\begin{proof}
Use the notation of Lemma~\ref{lem:root-denominator}.
Since $p_t$ is a nonzero integer, the lemma gives, for every $t\in\ZZ$,
\begin{equation}\label{eq:root-average}
 \frac1{r_B}\sum_{z\in B}\log\left|\binom{z+t}{k_0}\right|
 =\frac{\log|p_t|-\log q_t}{r_B}>-0.09n.
\end{equation}
Suppose that $r_B\ge3$ and take $t=\lfloor k_0/3\rfloor$.
Since $c\ge r_B\ge3$, \eqref{eq:root-size} and \eqref{eq:root-sum} give
$\sum_{z\in B}\re z\le S_\beta\le9n/8$.
By \eqref{eq:root-binomial}, the average in \eqref{eq:root-average}
is at most
\[
 -0.63k_0+\tfrac38 n\log4+160+\log n<-0.09n,
\]
a contradiction. Here $k_0\ge n-28\ge0.99n$ and $160+\log n<0.01n$.
Thus $r_B=2$. Since $f\in\ZZ[x]$ has no rational root, its two roots
$\beta,\gamma$ are quadratic conjugates.

Suppose that $|\re\beta-\re\gamma|\le0.8n$. Since $\beta+\gamma\in\ZZ$,
we can choose $t\in\ZZ$ so that $\beta+\gamma+2t\in\{k_0-1,k_0\}$.
For either $z\in B$, put $a=\re z+t$ and $h=\lfloor a\rfloor+1$.
Then
\[
 (k_0-1)/2-0.4n\le a\le k_0/2+0.4n.
\]
Since $k_0=n-1$, we have $0<a<k_0$ and $0.09\le h/k_0\le0.91$.
The function $\mathcal G$ is convex and symmetric about $1/2$, so
$\mathcal G(h/k_0)\le \mathcal G(0.09)<-0.2$. By \eqref{eq:root-size} and
\eqref{eq:root-near}, each summand in \eqref{eq:root-average} is at most
$\log n+50\pi-0.2k_0<-0.09n$, again a contradiction.

Thus $|\re\beta-\re\gamma|>0.8n$. Nonreal quadratic conjugates have
equal real parts, so both roots are real. Order them so that
$\beta>\gamma$. Their multiplicities are equal and must be one,
since $\beta+\gamma>0.8n$ and $S_\beta\le1.17n$ by \eqref{eq:root-sum}.
\end{proof}

\subsubsection{Quadratic conjugates and a character sum}

For $\rho>0$ and $m\in\ZZ$, put $w_\rho(m)=(1-|m|/\rho)_+$.

\begin{lemma}\label{lem:root-fejer}
Let $\chi$ be a nontrivial primitive Dirichlet character of conductor
$D_\chi$. For every $\rho>0$ we have
\[
 \left|\sum_{m\in\ZZ}w_\rho(m)\chi(m)\right|\le\sqrt{D_\chi},\qquad
 \rho\le\sum_{m\in\ZZ}w_\rho(m)\le\rho+1.
\]
\end{lemma}

\begin{proof}
For $x\in\RR$ put $e(x)=\exp(2\pi\sqrt{-1}x)$ and
$F_\rho(x)=\sum_{m\in\ZZ}w_\rho(m)e(mx)$.
Write $\rho=u+\delta$, where $u=\lfloor\rho\rfloor$ and
$0\le\delta<1$. Then
\[
 \rho F_\rho(x)=(1-\delta)\left|\sum_{a=1}^u e(ax)\right|^2
   +\delta\left|\sum_{a=1}^{u+1}e(ax)\right|^2.
\]
Indeed, the coefficient of $e(mx)$ on the right is
$(1-\delta)(u-|m|)_++\delta(u+1-|m|)_+=(\rho-|m|)_+$.
Thus $F_\rho(x)\ge0$ and $F_\rho(0)=\rho+\delta(1-\delta)/\rho$.
Since $0\le\delta\le\rho$, we have $\rho\le F_\rho(0)\le\rho+1$.

Since $w_\rho(D_\chi m)=w_{\rho/D_\chi}(m)$, the orthogonality of the
characters of $\ZZ/D_\chi\ZZ$ gives
\[
 \sum_{b=1}^{D_\chi-1}F_\rho(b/D_\chi)
 =D_\chi F_{\rho/D_\chi}(0)-F_\rho(0)
 \le D_\chi(\rho/D_\chi+1)-\rho=D_\chi.
\]

For $b\in\ZZ$ put $\widehat\chi(b)=\sum_{a=1}^{D_\chi}\chi(a)e(-ab/D_\chi)$.
By the classical formula for Gauss sums of primitive characters
\cite[(27.10.9)--(27.10.11)]{ApostolDLMF},
$|\widehat\chi(b)|=\sqrt{D_\chi}\,|\chi(b)|$.
In particular, $\widehat\chi(0)=0$. Fourier inversion now gives
\[
 \left|\sum_{m\in\ZZ}w_\rho(m)\chi(m)\right|
 =\frac1{D_\chi}\left|\sum_{b=1}^{D_\chi-1}\widehat\chi(b)F_\rho(b/D_\chi)\right|
 \le\frac1{\sqrt{D_\chi}}\sum_{b=1}^{D_\chi-1}F_\rho(b/D_\chi)
 \le\sqrt{D_\chi}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:roots}]
Suppose that $B\ne\varnothing$. By Lemma~\ref{lem:root-pair},
$B=\{\beta,\gamma\}$, where $\beta$ and $\gamma$ are real quadratic
conjugates with $\beta-\gamma>0.8n$. Thus $k_0=n-1$.
Both roots are simple, so $A_\beta=\beta-\gamma$.

Let $F=\QQ(\beta)$ and let $\OO_F$ be its ring of integers.
The primitive quadratic Dirichlet character $\chi$ associated with
$F$ has conductor $D_\chi$ equal to the discriminant of $F$.
Choose an integral basis $1,\omega$ of $\OO_F$ such that
$\omega-\omega'=\sqrt{D_\chi}$, where $\omega'$ is the conjugate of
$\omega$. Write $\beta=b+t_\beta\omega$ with $b,t_\beta\in\ZZ$.
Then $\gamma=b+t_\beta\omega'$ and $t_\beta=[\OO_F:\ZZ[\beta]]$.
Since every $\re\beta_i$ is positive by \eqref{eq:root-size}, Lemma~\ref{lem:root-pair}
and \eqref{eq:root-sum} give
\begin{equation}\label{eq:root-gap}
 0.8n<\beta-\gamma=t_\beta\sqrt{D_\chi}\le S_\beta\le1.17n.
\end{equation}
Since $F$ is real quadratic, $\chi(-1)=1$.

\smallskip\noindent\emph{Inert and ramified primes.}
Fix a prime $\ell$ with $\chi(\ell)\ne1$ and put $a=v_\ell(t_\beta)$.
There is a unique extension of $v_\ell$ to $F$. Its value group is
$\ZZ$ if $\ell$ is inert and $\tfrac12\ZZ$ if $\ell$ is ramified.
Since there is only one prime above $\ell$ and $1,\omega$ form
an integral basis, for $i\in\ZZ$ and every integer $u\ge0$ we have
\begin{equation}\label{eq:root-congruence}
 v_\ell(\beta-i)\ge u
 \ \Longleftrightarrow\ \beta-i\in\ell^u\OO_F
 \ \Longleftrightarrow\ u\le a\ \text{ and }\ i\equiv b\pmod{\ell^u}.
\end{equation}
If $v_\ell(b-i)<a$, then $v_\ell(\beta-i)=v_\ell(b-i)$.
Otherwise \eqref{eq:root-congruence} gives
$a\le v_\ell(\beta-i)<a+1$. Thus the only possible nonintegral
value of $v_\ell(\beta-i)$ is $a+1/2$.
If $i,i'\in\ZZ$ satisfy $v_\ell(\beta-i)=v_\ell(\beta-i')=a+1/2$,
then $v_\ell(i-i')\ge a+1/2$. Since $i-i'\in\ZZ$, we have
$i\equiv i'\pmod{\ell^{a+1}}$.

Let $h$ be a positive multiple of $\ell^{a+1}$.
For $1\le u\le a$, exactly $h/\ell^u$ integers $0\le i<h$
satisfy $v_\ell(\beta-i)\ge u$ by \eqref{eq:root-congruence}.
Since all integers $i$ with $v_\ell(\beta-i)=a+1/2$ are congruent
modulo $\ell^{a+1}$, at most $h/\ell^{a+1}$ of them lie in $[0,h)$.
Using $v_\ell(h!)\ge\sum_{u=1}^{a+1}h/\ell^u$, we obtain
\[
 v_\ell\binom{\beta}{h}
 \le\sum_{u=1}^a\frac{h}{\ell^u}
      +\frac{h}{2\ell^{a+1}}-v_\ell(h!)
 \le-\frac{h}{2\ell^{a+1}}.
\]
Take $h=(2a+v_\ell(D_\chi)+1)\ell^{a+1}$.
By \eqref{eq:root-gap}, $v_\ell(A_\beta)=a+v_\ell(D_\chi)/2$,
so
$v_\ell\bigl(A_\beta\binom{\beta}{h}\bigr)\le-1/2$.
If $h\le K_\ell$, this would contradict \eqref{eq:root-local}
with $t=0$. Thus
\begin{equation}\label{eq:root-cutoff}
 K_\ell<(2a+v_\ell(D_\chi)+1)\ell^{a+1}\le(2a+4)\ell^{a+1},
\end{equation}
since a quadratic field discriminant is squarefree or four times
a squarefree integer.

If $\ell$ is inert and $\ell\nmid t_\beta$, then $a=v_\ell(D_\chi)=0$,
so \eqref{eq:root-cutoff} gives $\ell>K_\ell$. Taking $i=-1$ and $u=1$ in
\eqref{eq:root-congruence} shows that $1+\beta$ is an
$\ell$-adic unit, and so is its conjugate $1+\gamma$.
If $\ell\mid d$, then by \eqref{eq:root-identities} we have
$\ell\mid1+\beta_i$ for some $\beta_i\in\ZZ$. By \eqref{eq:root-gap}
and $\gamma>0$,
\[
 \ell\le1+\beta_i\le1+S_\beta-\beta-\gamma<1+0.37n<K\le K_\ell,
\]
a contradiction. Hence $\ell>K_\ell=k_0=n-1$.

Let $J$ be the set of primes $\ell\mid t_\beta$ with $\chi(\ell)\ne1$,
and let $R$ be the set of ramified primes outside $J$.
For $\ell\in J$ we have $a=v_\ell(t_\beta)\ge1$, so
\eqref{eq:root-cutoff} and $K_\ell\ge K>0.374n$ give
\[
 0.374n<K_\ell<(2a+4)\ell^{a+1}\le6\ell^{2a}.
\]
Thus $\ell^a>\sqrt n/5$. For $\ell\in R$ we have $a=0$,
so \eqref{eq:root-cutoff} and $K_\ell\ge K>n/3$ give
$4\ell>K_\ell>n/3$. By \eqref{eq:root-gap},
$(\sqrt n/5)^3>1.17n\ge t_\beta$ and
$(n/12)^3>(1.17n)^2\ge D_\chi$.
Thus each set has at most two elements.

\smallskip\noindent\emph{Weighted sums of the quadratic character.}
Suppose first that $J\ne\varnothing$. Put $Q=\prod_{\ell\in J}\ell$.
For each positive divisor $q$ of $Q$ we have $w_n(qm)=w_{n/q}(m)$.
Applying Lemma~\ref{lem:root-fejer} with $\rho=n/q$ and using
inclusion--exclusion and the multiplicativity of $\chi$, we obtain
\[
 \left|\sum_{\substack{m\in\ZZ\\(m,Q)=1}}w_n(m)\chi(m)\right|
 \le2^{|J|}\sqrt{D_\chi},\qquad
 \sum_{\substack{m\in\ZZ\\(m,Q)=1}}w_n(m)
 \ge n\prod_{\ell\in J}(1-1/\ell)-2^{|J|}.
\]
For $|m|<n$ and $(m,Q)=1$, we have $\chi(m)=1$ except on multiples
of primes in $R$, where $\chi(m)=0$. Indeed, every inert prime
outside $J$ is at least $n$. For each $\ell\in R$, the multiples
of $\ell$ have total weight
$\sum_{m\in\ZZ}w_{n/\ell}(m)\le n/\ell+1$
by Lemma~\ref{lem:root-fejer}. Since $J\ne\varnothing$,
we have $t_\beta>\sqrt n/5$. Using \eqref{eq:root-gap} and
$|J|,|R|\le2$, we obtain
\[
 n/3-30\le n\prod_{\ell\in J}(1-1/\ell)-4
 -\sum_{\ell\in R}(n/\ell+1)\le4\sqrt{D_\chi}<24\sqrt n,
\]
which is impossible for $n\ge10^5$.

Suppose now that $J=\varnothing$ and take $\rho=2n$.
Apart from zero and multiples of ramified primes, the only integers
$m$ with $|m|<2n$ and $\chi(m)\ne1$ are $m=\pm\ell$ for inert
primes $n\le\ell<2n$. For each such prime $\ell$, we have
$\chi(\ell)=\chi(-\ell)=-1$, so
\[
 \sum_{m=\pm\ell}w_{2n}(m)
 -\sum_{m=\pm\ell}w_{2n}(m)\chi(m)
 =2w_{2n}(\ell)-\bigl(-2w_{2n}(\ell)\bigr)
 =4w_{2n}(\ell)\le2.
\]
Every prime in $[n,2n)$ is congruent
to $1$ or $-1$ modulo $6$, so there are at most $n/3+2$ such primes.

We have $w_{2n}(0)=1$ and $w_{2n}(0)\chi(0)=0$.
For each $\ell\in R$,
the character $\chi$ vanishes on the nonzero multiples of $\ell$.
Since $\ell>n/12$, Lemma~\ref{lem:root-fejer} gives
\[
 \sum_{m\in\ZZ\setminus\{0\}}w_{2n}(\ell m)
 =\sum_{m\in\ZZ}w_{2n/\ell}(m)-1\le 2n/\ell<24.
\]
Applying Lemma~\ref{lem:root-fejer} with $\rho=2n$ and using
$|R|\le2$, we obtain
\[
 \begin{aligned}
 \sqrt{D_\chi}&\ge\sum_{m\in\ZZ}w_{2n}(m)\chi(m)\\
 &\ge2n-1-24|R|-2(n/3+2)\\
 &\ge4n/3-53>1.17n,
 \end{aligned}
\]
contrary to $t_\beta\sqrt{D_\chi}\le1.17n$ in \eqref{eq:root-gap}.

Thus $B=\varnothing$. By \eqref{eq:root-size} all the $\beta_i$
are positive integers. Reorder them so that
$\beta_1\le\cdots\le\beta_c$ and put $d_i=1+\beta_i$.
By \eqref{eq:cohomology}, the factorization of $c(\cN_X)$ in
\eqref{eq:root-classes} holds in $H^*(X,\ZZ)$. The degree and
sum identities follow from \eqref{eq:root-identities}.
\end{proof}

\section{Induction on the degrees}\label{sec:induction}

Let $X\subset\PP^{n+c}$ be an $n$-dimensional variety of codimension
$c\ge2$ satisfying the hypotheses of Theorem~\ref{thm:main}.
In both cases of the theorem we have
\begin{equation}\label{eq:bounds}
 n\ge4.1c,\qquad (3e_X-1)c\le n+3.
\end{equation}
Indeed, if $e_X\le1$, then $(3e_X-1)c\le2c\le n$.
If $e_X\ge2$, then $5c\le(3e_X-1)c\le n+3$, so
$4.1c\le0.82(n+3)\le n$ since $n\ge10^5$.
Let $2\le d_1\le\cdots\le d_c$ be the integers given by
Proposition~\ref{prop:roots} and put $\beta_i=d_i-1$.

We start with $j=0$ and $Y=\PP^{n+c}$. Suppose that for some
$0\le j<c$ we have chosen homogeneous polynomials
$F_1,\ldots,F_j\in\CC[z_0,\ldots,z_{n+c}]$ with
$\deg F_i=d_i$ and $F_i|_X=0$ for $1\le i\le j$.
The induction hypothesis is that their common zero scheme
$Y=V(F_1,\ldots,F_j)$ is an integral complete intersection
of codimension $j$ in $\PP^{n+c}$, smooth along $X$.
Put
\[
 k=d_{j+1},\qquad r=c-j,\qquad
 A_j=\sum_{i=1}^j\beta_i.
\]
The normal sequence of $X\subset Y\subset\PP^{n+c}$ and
Proposition~\ref{prop:roots} give
\begin{equation}\label{eq:normal}
 \begin{gathered}
 0\longrightarrow\cN_{X/Y}\longrightarrow\cN_X
 \longrightarrow\bigoplus_{i\le j}\OO_X(d_i)\longrightarrow0,\\
 \rk\cN_{X/Y}=r,\qquad c(\cN_{X/Y})=\prod_{i>j}(1+d_iH).
 \end{gathered}
\end{equation}

For a form $F$ of degree $k$ vanishing on $X$, let $s_F$ be
its image under the composite
\[
 H^0(\PP^{n+c},\mathcal I_{X/\PP^{n+c}}(k))
 \longrightarrow H^0(Y,\mathcal I_{X/Y}(k))
 \longrightarrow H^0(X,\cN_{X/Y}^\vee(k)).
\]
The first map is restriction to $Y$. The second is induced by
$\mathcal I_{X/Y}\twoheadrightarrow
\mathcal I_{X/Y}/\mathcal I_{X/Y}^2=\cN_{X/Y}^\vee$.
The twisted conormal sequence identifies $s_F$ with the
differential of $F|_Y$ along $X$.

Suppose that $j<h\le c$ and $d_{j+1}=\cdots=d_h=k$.
Let $F_{j+1},\ldots,F_h$ be forms of degree $k$ vanishing on $X$.
By the Jacobian criterion, the scheme
$T=Y\cap V(F_{j+1},\ldots,F_h)$ is smooth of codimension $h$
in $\PP^{n+c}$ along $X$ if and only if for every closed point
$x\in X$ the vectors $s_{F_{j+1}}(x),\ldots,s_{F_h}(x)$ are
linearly independent in $\cN_{X/Y}^\vee(k)|_x$.

\begin{inductionlemma}\label{lem:integrality}
Let $X\subset\PP^{n+c}$ be an irreducible projective variety
of dimension $n\ge c$. Let $T$ be the common zero scheme of
$h\le c$ hypersurfaces in $\PP^{n+c}$ containing $X$.
If $T$ is smooth of codimension $h$ along $X$, then $T$ is
an integral complete intersection.
\end{inductionlemma}

\begin{proof}
Every irreducible component of $T$ has dimension at least
$n+c-h\ge n\ge c$ and hence meets $X$. Since $X$ is irreducible,
it lies in some irreducible component $T_0$ of $T$. At each point of $X$,
the local ring of $T$ is regular and hence a domain. Thus
no component other than $T_0$ meets $X$, so $T$ is irreducible.

Since $T$ is smooth of codimension $h$ along $X$, it is
generically reduced and has codimension $h$. Its $h$ defining
equations therefore cut out a complete intersection. In particular,
$T$ has no embedded associated points, so it is integral.
\end{proof}

We shall use the following observation to study the zeros of $s_F$
both for $k\le e_X$ and for $k>e_X$.

\begin{inductionlemma}\label{lem:line}
Let $X\subset Y\subset\PP^{n+c}$, where $X$ is smooth and $Y$
is an integral complete intersection smooth along $X$.
Let $F$ be a form of degree $k$ vanishing on $X$, and let $s_F$
be the class of $F|_Y$ in $(\mathcal I_{X/Y}/\mathcal I_{X/Y}^2)(k)$.
Let $L\subset Y$ be a line through a closed point $P\in Y\setminus V(F)$.
Then $L\cap X=L\times_Y X$ is finite. If
$\operatorname{length}(L\cap X)\ge k$, then $s_F(x)\ne0$ in
$\cN_{X/Y}^\vee(k)|_x$ for every closed point $x\in L\cap X$.
\end{inductionlemma}

\begin{proof}
Since $F(P)\ne0$, the zero scheme $V(F|_L)$ is finite of
length $k$ and contains $L\cap X$ as a closed subscheme.
Assume that $\operatorname{length}(L\cap X)\ge k$.
Then $L\cap X=V(F|_L)$. If $s_F(x)=0$ for some closed point $x\in L\cap X$,
then in a local trivialization of $\OO_Y(k)$ we have
$F|_Y\in\mathfrak m_{Y,x}\mathcal I_{X/Y,x}$ and hence
$F|_L\in\mathfrak m_{L,x}\mathcal I_{L\cap X/L,x}$.
This contradicts Nakayama's lemma since $F|_L$ generates
$\mathcal I_{L\cap X/L,x}\ne0$.
\end{proof}

\begin{inductionlemma}\label{lem:normality}
Let $X\subset Y\subset\PP^{n+c}$ with $X$ smooth and projective
of dimension $n\ge c$. If $Y$ is an integral complete intersection
of codimension $j<c$ smooth along $X$, then $Y$ is normal and
\begin{equation}\label{eq:singular}
 \dim\operatorname{Sing}(Y)\le c-1.
\end{equation}
\end{inductionlemma}

\begin{proof}
If $\operatorname{Sing}(Y)$ had an irreducible component of
dimension at least $c$, that component would meet $X$, contrary
to the smoothness of $Y$ along $X$. This proves \eqref{eq:singular}.
Since $\dim Y=n+c-j\ge c+1$, it follows that $Y$ is regular in
codimension one. As a complete intersection, $Y$ is Cohen--Macaulay.
Hence $Y$ is normal by Serre's criterion.
\end{proof}

\section{Equations of degree \texorpdfstring{$k\le e_X$}{k <= eX}}\label{part:contact}

\subsection{Lines with prescribed contact}\label{sec:contact}

\begin{proposition}\label{prop:contact}
Let $X\subset\PP^{n+c}$ be an $n$-dimensional variety of codimension
$c\ge2$ satisfying the hypotheses of Theorem~\ref{thm:main}.
Let $2\le d_1\le\cdots\le d_c$ be the integers given by
Proposition~\ref{prop:roots}.
For $0\le j<c$, let $Y\subset\PP^{n+c}$ be an integral complete
intersection of degrees $d_1,\ldots,d_j$ containing $X$ in its
smooth locus. Take $Y=\PP^{n+c}$ if $j=0$.
Put $k=d_{j+1}$ and suppose that $k\le e_X$.
Then there is a homogeneous form $F$ of degree $k$ with $F|_X=0$
and $F|_Y\ne0$ such that $Y\cap V(F)$ is an integral complete
intersection smooth along $X$.
\end{proposition}

Throughout Section~\ref{part:contact} we assume the hypotheses of
Proposition~\ref{prop:contact} and retain the notation of
Section~\ref{sec:induction}.

For a line $L$ through a closed point $x\in X$, the order of contact
of $L$ with $X$ at $x$ is
\[
 \begin{cases}
  \operatorname{length}(\OO_{L\cap X,x}) & \text{if } L\not\subset X,\\
  \infty & \text{if } L\subset X.
 \end{cases}
\]

\subsubsection{Incidence schemes for prescribed contact}\label{sec:contact-incidence}

Write $V=\CC^{n+c+1}$ and identify $\PP^{n+c}$ with $\PP(V^\vee)$.
Put $\mathbb A(V)=\operatorname{Spec}\operatorname{Sym}(V^\vee)$
and denote the natural projection by
\[
 \varpi\colon\mathbb A(V)\setminus\{0\}\longrightarrow\PP^{n+c},
 \qquad v\longmapsto[v].
\]
For a locally closed subscheme $W\subset\PP^{n+c}$, put
$\widehat W=\varpi^{-1}(W)$ and denote the restriction of $\varpi$
to the punctured cone $\widehat W$ by $\varpi_W\colon\widehat W\to W$.
Let $\pi_X$ and $\pi_Y$ be the projections of $X\times Y$ onto
its factors. Denote by $\Delta_X$ the image of the closed immersion
\[
 X\hookrightarrow X\times Y,\qquad x\longmapsto(x,x).
\]

Let $[x_0:\cdots:x_{n+c}]$ and $[y_0:\cdots:y_{n+c}]$ be homogeneous
coordinates on the two factors. For $0\le\alpha,\beta\le n+c$ put
$U=\{x_\alpha y_\beta\ne0\}\subset X\times Y$. The morphisms
\[
 \begin{aligned}
 v\colon U&\longrightarrow\widehat X,&
 (x,y)&\longmapsto(x_i/x_\alpha)_{0\le i\le n+c},\\
 u\colon U&\longrightarrow\widehat Y,&
 (x,y)&\longmapsto(y_i/y_\beta)_{0\le i\le n+c}
 \end{aligned}
\]
satisfy $\varpi_X\circ v=\pi_X|_U$ and $\varpi_Y\circ u=\pi_Y|_U$.

Write $Y=V(F_1,\ldots,F_j)$ with $\deg F_i=d_i$ and put
$\mathcal I=\mathcal I_{X/Y}$. Since $X\hookrightarrow Y$ is a
regular embedding of codimension $r$, after shrinking $U$ we may
choose regular functions $h_1,\ldots,h_r$ on a neighborhood of
$\pi_X(U)$ in $\PP^{n+c}$ such that
\[
 \mathcal I=(h_1|_Y,\ldots,h_r|_Y)
 \quad\text{near }\pi_X(U).
\]
Put $f_a=h_a\circ\varpi$ and denote by $\bar h_a$ the class of
$h_a|_Y$ in $\mathcal I/\mathcal I^2$ for $1\le a\le r$.

For a regular function $g$ on an open subset $\Omega\subset\mathbb A(V)$,
define the functions $g_\nu$ on $\Omega\times\mathbb A(V)$ by
\[
 g_\nu(\xi,\eta)=[t^\nu]g(\xi+t\eta)\qquad(\nu\ge0).
\]
In particular, on $U$ we have
\[
 (F_i)_\nu(v,u)=[t^\nu]F_i(v+tu),\qquad
 (f_a)_\nu(v,u)=[t^\nu]h_a([v+tu]).
\]

\begin{lemma}\label{lem:contact-incidence}
For each integer $s\ge1$, the local equations
\begin{equation}\label{eq:contact-equations}
 \begin{aligned}
  (F_i)_\nu(v,u)&=0 &&(1\le i\le j,\ 1\le\nu<d_i),\\
  (f_a)_\nu(v,u)&=0 &&(1\le a\le r,\ 1\le\nu<s)
 \end{aligned}
\end{equation}
define a closed subscheme $\mathcal C_s\subset X\times Y$
independent of the choice of affine charts and of the functions
$h_1,\ldots,h_r$. We have
\[
 \Delta_X\subseteq\mathcal C_{s+1}\subseteq\mathcal C_s
 \subseteq\cdots\subseteq\mathcal C_1\subseteq X\times Y.
\]
For distinct closed points $x\in X$ and $y\in Y$, put $L=\langle x,y\rangle$.
Then
\[
 (x,y)\in\mathcal C_s
 \quad\Longleftrightarrow\quad
 L\subset Y\quad\text{and}\quad
 \operatorname{Spec}(\OO_{L,x}/\mathfrak m_{L,x}^s)\subset L\cap X.
\]

Since $\cN_{X/Y}=(\mathcal I/\mathcal I^2)^\vee$, we identify
sections of
\[
 (\pi_X^*(\cN_{X/Y}(-s))\otimes\pi_Y^*\OO_Y(s))|_{\mathcal C_s}
\]
with homomorphisms
\[
 (\pi_X^*(\mathcal I/\mathcal I^2)\otimes\pi_Y^*\OO_Y(-s))|_{\mathcal C_s}
 \longrightarrow \pi_X^*\OO_X(-s)|_{\mathcal C_s}.
\]
There is a unique section $\sigma_s$ satisfying
\[
 \sigma_s(\pi_X^*\bar h_a\otimes u^{\otimes s})
 =(f_a)_s(v,u)\,v^{\otimes s}\qquad(1\le a\le r)
\]
on every $U\cap\mathcal C_s$.
The zero scheme of $\sigma_s$ is $\mathcal C_{s+1}$.
\end{lemma}

\begin{proof}
On the chart $U'=\{x_{\alpha'}y_{\beta'}\ne0\}$, let
\[
 \begin{aligned}
 v'\colon U'&\longrightarrow\widehat X,&
 (x,y)&\longmapsto(x_i/x_{\alpha'})_{0\le i\le n+c},\\
 u'\colon U'&\longrightarrow\widehat Y,&
 (x,y)&\longmapsto(y_i/y_{\beta'})_{0\le i\le n+c}.
 \end{aligned}
\]
On $U\cap U'$ we have
\[
 v'=\rho v,\qquad u'=\tau u,\qquad
 \rho=x_\alpha/x_{\alpha'},\qquad \tau=y_\beta/y_{\beta'}.
\]
For fixed $h_1,\ldots,h_r$ we have
\[
 \begin{aligned}
 (F_i)_\nu(v',u')&=\rho^{d_i-\nu}\tau^\nu(F_i)_\nu(v,u),\\
 (f_a)_\nu(v',u')&=\rho^{-\nu}\tau^\nu(f_a)_\nu(v,u).
 \end{aligned}
\]
Since $\rho$ and $\tau$ are invertible functions on $U\cap U'$, the
coefficients in \eqref{eq:contact-equations} for $v,u$ generate the same ideal
there as those for $v',u'$. In particular, the equations
$(F_i)_\nu=0$ in \eqref{eq:contact-equations} define
$\mathcal C_1\subset X\times Y$.

For $m\ge1$ put $T_m=\operatorname{Spec}(\CC[t]/(t^m))$.
On $U\cap\mathcal C_1$ we have
\[
 F_i(v+tu)=F_i(v)+t^{d_i}F_i(u)=0\qquad(1\le i\le j).
\]
Hence we have a morphism
\[
 \gamma_m\colon (U\cap\mathcal C_1)\times T_m\longrightarrow Y,
 \qquad (x,y,t)\longmapsto[v+tu].
\]
Since
\[
 \gamma_s^*(h_a|_Y)=\sum_{\nu=1}^{s-1}(f_a)_\nu(v,u)t^\nu,
\]
the coefficients $(f_a)_\nu(v,u)$ in \eqref{eq:contact-equations}
vanish on a subscheme $B\subset U\cap\mathcal C_1$ if and only if
$\gamma_s|_{B\times T_s}$ factors through $X$.
Hence the ideal generated by these coefficients on $U\cap\mathcal C_1$
is the same for every choice of $h_1,\ldots,h_r$. The local subschemes
agree on overlaps and define $\mathcal C_s\subseteq\mathcal C_1$.

Put $p=\varpi_X\times\varpi_Y\colon\widehat X\times\widehat Y\to X\times Y$
and denote the two projections of $\widehat X\times\widehat Y$ by
$\xi,\eta$. On $p^{-1}(U)$ we have
\[
 \xi=\xi_\alpha\cdot(v\circ p),\qquad
 \eta=\eta_\beta\cdot(u\circ p).
\]
Since $\xi_\alpha$ and $\eta_\beta$ are invertible on $p^{-1}(U)$,
the equations \eqref{eq:contact-equations} with $\xi,\eta$
in place of $v,u$ define $p^{-1}(\mathcal C_s\cap U)$ in $p^{-1}(U)$.

By \eqref{eq:contact-equations}, the $r$ equations
\[
 (f_a)_s(v,u)=0\qquad(1\le a\le r)
\]
cut out $\mathcal C_{s+1}\cap U$ in $\mathcal C_s\cap U$.
On $\Delta_X\cap U$ we have $u=(x_\alpha/x_\beta)v$, so
$[v+tu]=[v]$ on every $T_m$. Thus $\Delta_X\subseteq\mathcal C_s$
for every $s\ge1$.

For distinct closed points $x,y$ with $(x,y)\in U$ we have
\[
 F_i(v+tu)=0\text{ in }\CC[t]\quad(1\le i\le j)
 \qquad\Longleftrightarrow\qquad L\subset Y.
\]
If $L\subset Y$, then $t$ is a local parameter on $L$ at $x$, and
$\gamma_s$ identifies $\{(x,y)\}\times T_s$ with
$\operatorname{Spec}(\OO_{L,x}/\mathfrak m_{L,x}^s)$.
Thus $\gamma_s|_{\{(x,y)\}\times T_s}$ factors through $X$ if and
only if the order of contact of $L$ with $X$ at $x$ is at least $s$.

For a local section $h$ of $\mathcal I$, write $\bar h$ for its
class in $\mathcal I/\mathcal I^2$. Since $\gamma_s$ maps
$(U\cap\mathcal C_s)\times T_s$ into $X$, we have
$\gamma_{s+1}^*h\in(t^s)$ on $(U\cap\mathcal C_s)\times T_{s+1}$.
Hence for every local function $b$ on $Y$,
\[
 [t^s]\gamma_{s+1}^*(bh)=\pi_X^*(b|_X)\,[t^s]\gamma_{s+1}^*h.
\]
In particular, $[t^s]\gamma_{s+1}^*h=0$ for $h\in\mathcal I^2$.
On $U$, the sections $v$ and $u$ generate $\pi_X^*\OO_X(-1)$ and
$\pi_Y^*\OO_Y(-1)$, respectively. Thus the formula
\[
 \varphi_{s,U}(\pi_X^*\bar h\otimes u^{\otimes s})
 =\bigl([t^s]\gamma_{s+1}^*h\bigr)v^{\otimes s}
\]
defines a homomorphism $\varphi_{s,U}$ on $U\cap\mathcal C_s$.

Let $\gamma'_{s+1}\colon(U'\cap\mathcal C_1)\times T_{s+1}\to Y$
be given by $(x,y,t)\mapsto[v'+tu']$.
On $U\cap U'\cap\mathcal C_s$ we have
\[
 [t^s](\gamma'_{s+1})^*h
 =[t^s]h([v+(\tau/\rho)tu])
 =\rho^{-s}\tau^s[t^s]\gamma_{s+1}^*h.
\]
Since $(v')^{\otimes s}=\rho^sv^{\otimes s}$ and
$(u')^{\otimes s}=\tau^su^{\otimes s}$, we have
$\varphi_{s,U}=\varphi_{s,U'}$ on $U\cap U'\cap\mathcal C_s$.
The homomorphisms $\varphi_{s,U}$ therefore define a global
section $\sigma_s$ on $\mathcal C_s$.

On $U\cap\mathcal C_s$ we have
\[
 \begin{aligned}
 \sigma_s(\pi_X^*\bar h_a\otimes u^{\otimes s})
 &=\bigl([t^s]\gamma_{s+1}^*(h_a|_Y)\bigr)v^{\otimes s}\\
 &=(f_a)_s(v,u)\,v^{\otimes s}\qquad(1\le a\le r).
 \end{aligned}
\]
The sections $\pi_X^*\bar h_a\otimes u^{\otimes s}$, $1\le a\le r$,
form a basis of
\[
 \bigl(\pi_X^*(\mathcal I/\mathcal I^2)
       \otimes\pi_Y^*\OO_Y(-s)\bigr)|_{U\cap\mathcal C_s}.
\]
Hence these identities determine $\sigma_s$ uniquely.
By \eqref{eq:contact-equations}, the local coordinates $(f_a)_s(v,u)$
of $\sigma_s$ generate the ideal of $\mathcal C_{s+1}$ in
$\mathcal C_s$. Thus $V(\sigma_s)=\mathcal C_{s+1}$.
\end{proof}

Fix a closed point $y\in Y$ and choose $u\in V\setminus\{0\}$
with $y=[u]$. Put $C_s(y)=\mathcal C_s\times_Y\{y\}$ and let
$\iota_y\colon X\hookrightarrow X\times Y$ be given by $x\mapsto(x,y)$.
Both squares in the diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 C_{s+1}(y) \arrow[r,hook] \arrow[d,hook] &
 C_s(y) \arrow[r,hook] \arrow[d,hook] &
 X \arrow[d,hook,"\iota_y"] \\
 \mathcal C_{s+1} \arrow[r,hook] &
 \mathcal C_s \arrow[r,hook] & X\times Y
\end{tikzcd}
\]
are Cartesian. Evaluation on $u^{\otimes s}$ gives an isomorphism
$\operatorname{ev}_{u^{\otimes s}}\colon\OO_Y(s)|_y\to\CC$.
Define
\begin{equation}\label{eq:contact-evaluation}
 \sigma_{s,u}=(1\otimes\operatorname{ev}_{u^{\otimes s}})
 (\sigma_s|_{C_s(y)})
 \in H^0\bigl(C_s(y),\cN_{X/Y}(-s)|_{C_s(y)}\bigr).
\end{equation}
For $\tau\in\CC^\times$ we have
$\sigma_{s,\tau u}=\tau^s\sigma_{s,u}$.
By Lemma~\ref{lem:contact-incidence} and \eqref{eq:contact-evaluation},
the local coordinates of $\sigma_{s,u}$ on $C_s(y)$ are
$(f_a)_s(v,u)$ for $1\le a\le r$. By \eqref{eq:contact-equations},
these functions generate the ideal of $C_{s+1}(y)$ in $C_s(y)$. Hence
\[
 V(\sigma_{s,u})=C_{s+1}(y)=V(\sigma_s)\times_Y\{y\}.
\]

\subsubsection{Fiber dimensions and intersections of $C_k(y)$ with subvarieties of $X$}

For $s=k$ the number of equations in \eqref{eq:contact-equations} is
\[
 B_k=A_j+r(k-1).
\]
Since $2\le d_i\le k$ for $i\le j$, we have
$c\le B_k\le c(k-1)\le c(e_X-1)$. In particular,
\begin{equation}\label{eq:contact-dimensions}
 n\ge 3B_k+2c-3\ge 3B_k+j,\qquad n>2B_k+c+j.
\end{equation}
Indeed, \eqref{eq:bounds} gives $n+3\ge(3e_X-1)c\ge3B_k+2c$,
and $j\le c-1\le2c-3$. Since $3c+j<4c\le n$, we obtain
\[
 3(2B_k+c+j)=2(3B_k+j)+(3c+j)<3n.
\]

\begin{lemma}\label{lem:contact-nonempty}
Assume the hypotheses of Proposition~\ref{prop:contact}. Put
$k=d_{j+1}$, $r=c-j$ and $A_j=\sum_{i=1}^j(d_i-1)$.
For a closed point $y\in Y$ and an integer $s\ge1$, let
$C_s(y)\subset X$ be the fiber over $y$ of the incidence scheme
$\mathcal C_s\subset X\times Y$ defined by \eqref{eq:contact-equations}.

Then every irreducible component of $C_s(y)$ has dimension at least
$n-A_j-r(s-1)$. Moreover, $C_k(y)$ meets every closed subvariety
of $X$ of dimension at least $B_k=A_j+r(k-1)$.
\end{lemma}

\begin{proof}
The restrictions to $X\times\{y\}$ of the $A_j+r(s-1)$ functions
in \eqref{eq:contact-equations} locally generate the ideal of
$C_s(y)$ in $X$. By Krull's height theorem, every irreducible
component $T$ of $C_s(y)$ satisfies
\[
 n-\dim T=\codim_X T\le A_j+r(s-1).
\]

Let $W\subset X$ be an integral closed subvariety with
$\dim W\ge B_k=A_j+r(k-1)$. By \eqref{eq:normal},
\[
 c_r(\cN_{X/Y}(-h))=\Bigl(\prod_{i>j}(d_i-h)\Bigr)H^r
 \qquad(1\le h<k).
\]
Since $d_i\ge k$ for $i>j$, all the factors $d_i-h$ are positive.
In the notation of \cite[Lemma~3.3]{LiBarthIonescu}, $L=A_j$,
so for $s=k-1$ we have $L+rs=B_k\le\dim W$.
Li's lemma therefore implies that
for every closed point $y\in Y\setminus X$ there is a closed point
$x\in W$ such that the line $\langle x,y\rangle$ lies in $Y$ and
has contact of order at least $k$ with $X$ at $x$.
Thus $x\in C_k(y)$ by Lemma~\ref{lem:contact-incidence}.

Since $\pi_Y$ is proper, the image
$\pi_Y(\mathcal C_k\cap(W\times Y))$ is closed in $Y$.
This image contains all closed points of the dense open subset
$Y\setminus X$ and hence equals $Y$. Thus $W\cap C_k(y)\ne\varnothing$
for every closed point $y\in Y$.
\end{proof}

\subsubsection{Smoothness of the contact loci for lines in $Y_{\rm reg}$}

For a closed point $q\in Y_{\rm reg}\setminus X$, put
\begin{equation}\label{eq:contact-exceptional}
 \begin{aligned}
 \mathcal S_q&=\rho_q(\operatorname{Sing}(Y))
 =\{L\in\Pi_q\mid L\cap\operatorname{Sing}(Y)\ne\varnothing\},\\
 E_q&=C_k(q)\cap\rho_q^{-1}(\mathcal S_q).
 \end{aligned}
\end{equation}
Since $\operatorname{Sing}(Y)$ is projective and does not contain $q$,
$\mathcal S_q$ is closed in $\Pi_q$ and $E_q$ is closed in $C_k(q)$.

\begin{lemma}\label{lem:contact-smooth}
Assume the hypotheses of Proposition~\ref{prop:contact}. Put
$k=d_{j+1}$, $r=c-j$ and $A_j=\sum_{i=1}^j(d_i-1)$.
For a general closed point $q\in Y_{\rm reg}\setminus X$, the set
$E_q$ in \eqref{eq:contact-exceptional} is empty or has dimension
at most $j-1$.
For $s\in\{k,k+1\}$, let $C_s(q)$ be the fiber over $q$ of
$\mathcal C_s\subset X\times Y$ defined by \eqref{eq:contact-equations}.
If $C_s(q)\setminus E_q$ is nonempty, then it is smooth and
equidimensional of dimension $n-A_j-r(s-1)$.
\end{lemma}

\begin{proof}
\emph{Lines meeting the singular locus of $Y$.}
If $Y$ is smooth, then $E_q=\varnothing$.
Otherwise, let $z\in\operatorname{Sing}(Y)$ be a closed point.
Since $z\notin X$, no line through $z$ is contained in $X$.
Thus the morphism
\[
 \rho_z|_X\colon X\longrightarrow\Pi_z,\qquad
 x\longmapsto\langle x,z\rangle
\]
is finite. In characteristic zero $\rho_z|_X$ is generically
unramified. Hence the closed subset
\[
 \mathcal R_z=\{x\in X\mid\ker d_x(\rho_z|_X)\ne0\}
             =\{x\in X\mid z\in T_{X,x}\}
\]
has dimension at most $n-1$.

Consider the closed subset
\[
 \mathcal T=\{(x,z,y)\in X\times\operatorname{Sing}(Y)\times Y
            \mid x\in\mathcal R_z,\ y\in\langle x,z\rangle\}
\]
and its projections $p_X\colon\mathcal T\to X$ and
$p_Y\colon\mathcal T\to Y$. By \eqref{eq:singular},
\[
 \dim\mathcal T\le\dim\operatorname{Sing}(Y)+(n-1)+1\le n+c-1.
\]
Since $\dim Y=n+c-j$, for general $q$ the fiber $p_Y^{-1}(q)$
is empty or has dimension at most $j-1$.
For a closed point $x\in E_q$, choose a closed point
$z\in\langle x,q\rangle\cap\operatorname{Sing}(Y)$.
By Lemma~\ref{lem:contact-incidence}, the line $\langle x,q\rangle$
has contact of order at least $k\ge2$ with $X$ at $x$. Hence
\[
 z\in\langle x,q\rangle\subset T_{X,x},\qquad
 (x,z,q)\in\mathcal T.
\]
Thus $E_q\subseteq p_X(p_Y^{-1}(q))$. For general $q$ with
$E_q\ne\varnothing$ we obtain
$\dim E_q\le\dim p_Y^{-1}(q)\le j-1$.

\smallskip\noindent\emph{The incidence schemes on the punctured cones.}
Let $\varpi\colon\mathbb A(V)\setminus\{0\}\to\PP^{n+c}$ be the natural
projection. For every locally closed subscheme $W\subset\PP^{n+c}$,
we use the notation
\[
 \widehat W=\varpi^{-1}(W),\qquad
 \varpi_W=\varpi|_{\widehat W}\colon\widehat W\longrightarrow W
\]
as in \S\ref{sec:contact-incidence}.
Put
\[
 U_Y=\varpi_Y^{-1}(Y_{\rm reg}\setminus X),\qquad
 p=\varpi_X\times(\varpi_Y|_{U_Y})\colon
 \widehat X\times U_Y\longrightarrow X\times Y.
\]
Denote the two projections of
$(\mathbb A(V)\setminus\{0\})\times U_Y$ by $\xi$ and $\eta$,
and use the same letters for their restrictions to $\widehat X\times U_Y$.
For $s\in\{k,k+1\}$ put
\[
 \widehat{\mathcal C}_s=p^{-1}(\mathcal C_s),\qquad
 \pi_s=\eta|_{\widehat{\mathcal C}_s}\colon\widehat{\mathcal C}_s\longrightarrow U_Y.
\]
In the commutative diagram
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \widehat{\mathcal C}_s \arrow[r,hook] \arrow[d]
   \arrow[rr,bend left=22,"\pi_s"] &
 \widehat X\times U_Y \arrow[r,"\eta"] \arrow[d,"p"] &
 U_Y \arrow[d,"\varpi_Y|_{U_Y}"]\\
 \mathcal C_s \arrow[r,hook] & X\times Y \arrow[r,"\pi_Y"] & Y
\end{tikzcd}
\]
the left square is Cartesian. For a closed point $w\in U_Y$,
put $q=[w]$. Then
\[
 \widehat{C_s(q)}=\varpi^{-1}(C_s(q)),\qquad
 \pi_s^{-1}(w)=\widehat{C_s(q)}\times\{w\}.
\]

Let $v\in\widehat{C_s(q)}$ be a closed point and put $x=[v]$.
Write $Y=V(F_1,\ldots,F_j)$ with $\deg F_i=d_i$.
Choose regular functions $h_1,\ldots,h_r$ on a neighborhood of
$x$ in $\PP^{n+c}$ such that
$\mathcal I_{X/Y}=(h_1|_Y,\ldots,h_r|_Y)$ near $x$.
Put $f_a=h_a\circ\varpi$ for $1\le a\le r$.
By the proof of Lemma~\ref{lem:contact-incidence}, the local equations
of $\widehat{\mathcal C}_s$ in $(\mathbb A(V)\setminus\{0\})\times U_Y$
at $(v,w)$ are
\begin{equation}\label{eq:contact-cone}
 \begin{aligned}
 (F_i)_\nu(\xi,\eta)&=0 &&(1\le i\le j,\ 0\le\nu<d_i),\\
 (f_a)_\nu(\xi,\eta)&=0 &&(1\le a\le r,\ 0\le\nu<s).
 \end{aligned}
\end{equation}
The equations with $\nu=0$ define $\widehat X$ in the first factor.
For $\eta=w$, \eqref{eq:contact-cone} gives the local equations
of $\widehat{C_s(q)}$ at $v$.

For each $s\in\{k,k+1\}$, choose a finite stratification of
$\widehat{\mathcal C}_s$ by smooth irreducible locally closed
subvarieties $S_{s,\alpha}$.
Choose a common dense open subset $U_Y^\circ\subset U_Y$ disjoint
from the closures of the images of all strata that do not dominate
$U_Y$. By the generic smoothness theorem we may shrink $U_Y^\circ$
so that each $\pi_s|_{S_{s,\alpha}}$ is smooth over $U_Y^\circ$.
For every closed point $(v,w)\in S_{s,\alpha}$ with $w\in U_Y^\circ$,
\[
 d_{(v,w)}\pi_s\bigl(T_{(v,w)}S_{s,\alpha}\bigr)
 =T_wU_Y,\qquad
 T_{(v,w)}S_{s,\alpha}\subseteq T_{(v,w)}\widehat{\mathcal C}_s.
\]

\smallskip\noindent\emph{Linear independence of the differentials.}
Since $\varpi_Y|_{U_Y}$ is open, for general $q$ we may choose
$w\in U_Y^\circ$ with $q=[w]$.
Fix $s\in\{k,k+1\}$ and a closed point $x\in C_s(q)\setminus E_q$.
Choose a nonzero vector $v\in V$ with $x=[v]$ and functions
$f_1,\ldots,f_r$ near $v$ as in \eqref{eq:contact-cone}.
Since $\widehat X$ is smooth of codimension $c=j+r$ at $v$,
\[
 \dim_\CC\operatorname{span}\{dF_1(v),\ldots,dF_j(v),df_1(v),\ldots,df_r(v)\}=c.
\]

We index the equations in \eqref{eq:contact-cone} by the set
\[
 \mathcal J_s=
 \{(F_i,\nu)\mid 1\le i\le j,\ 0\le\nu<d_i\}
 \cup\{(f_a,\nu)\mid 1\le a\le r,\ 0\le\nu<s\}.
\]
For $g\in\{F_1,\ldots,F_j,f_1,\ldots,f_r\}$ and $\nu\ge0$, the function
$g_\nu$ is regular near $(v,w)$ in $\mathbb A(V)\times\mathbb A(V)$.
The partial differentials $d_vg_\nu(v,w),d_wg_\nu(v,w)\in V^\vee$
are defined for all $\hat v,\hat w\in V$ by
\[
 \begin{aligned}
 d_vg_\nu(v,w)(\hat v)&=dg_\nu(v,w)(\hat v,0),\\
 d_wg_\nu(v,w)(\hat w)&=dg_\nu(v,w)(0,\hat w).
 \end{aligned}
\]
Write $b=(b_{g,\nu})_{(g,\nu)\in\mathcal J_s}$ for an element of
$\CC^{\mathcal J_s}$. Consider the complex vector space
\begin{equation}\label{eq:contact-relation}
 R=\left\{b\in\CC^{\mathcal J_s}\ \middle|\
 \sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu}\,d_vg_\nu(v,w)=0\right\}.
\end{equation}
Fix $b\in R$. Since $d_{(v,w)}\pi_s$ is surjective, for each
$\hat w\in T_wU_Y$ there is a vector $\hat v\in V$ with
$(\hat v,\hat w)\in T_{(v,w)}\widehat{\mathcal C}_s$.
By \eqref{eq:contact-cone} and \eqref{eq:contact-relation},
\[
 \sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu}\,d_wg_\nu(v,w)(\hat w)
 =-\sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu}\,d_vg_\nu(v,w)(\hat v)=0.
\]
Since $Y$ is smooth at $q=[w]$, we have
\[
 \{\lambda\in V^\vee\mid\lambda|_{T_wU_Y}=0\}
 =\bigoplus_{i=1}^j\CC\,dF_i(w).
\]
Thus for every $b\in R$ there are unique coefficients
$b_{F_i,d_i}\in\CC$, $1\le i\le j$, such that
\[
 \sum_{i=1}^j b_{F_i,d_i}\,dF_i(w)
 =-\sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu}\,d_wg_\nu(v,w).
\]
The right-hand side defines a linear map from $R$ to $V^\vee$.
Since the coefficients on the left are unique, the map
\[
 R\longrightarrow\CC^j,\qquad
 b\longmapsto(b_{F_i,d_i})_{i=1}^j
\]
is linear.
Put $b_{f_a,s}=0$ for $1\le a\le r$.

For each $g\in\{F_1,\ldots,F_j,f_1,\ldots,f_r\}$ the identity
$g_\nu(v,w)=[t^\nu]g(v+tw)$ gives the equality in $V^\vee[[t]]$
\[
 \sum_{\nu\ge0}t^\nu d_wg_\nu(v,w)
 =t\,dg(v+tw)
 =\sum_{\nu\ge0}t^{\nu+1}d_vg_\nu(v,w).
\]
Thus $d_wg_0(v,w)=0$ and $d_wg_{\nu+1}(v,w)=d_vg_\nu(v,w)$ for
$\nu\ge0$. Since $(F_i)_{d_i}(v,w)=F_i(w)$, we obtain
\[
 \begin{aligned}
 \sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu+1}\,d_vg_\nu(v,w)
 &=\sum_{(g,\nu)\in\mathcal J_s}b_{g,\nu}\,d_wg_\nu(v,w)
   +\sum_{i=1}^j b_{F_i,d_i}\,dF_i(w)\\
 &=0.
 \end{aligned}
\]
Hence the shift
\[
 S\colon R\longrightarrow R,\qquad
 (Sb)_{g,\nu}=b_{g,\nu+1}\quad((g,\nu)\in\mathcal J_s)
\]
is a linear endomorphism.

If $R\ne0$, choose an eigenvector $b\ne0$ of $S$ with eigenvalue
$\mu\in\CC$. Then $b_{g,\nu+1}=\mu b_{g,\nu}$ for
$(g,\nu)\in\mathcal J_s$.
If $\mu=0$, \eqref{eq:contact-relation} gives
\[
 \sum_{i=1}^j b_{F_i,0}\,dF_i(v)+\sum_{a=1}^r b_{f_a,0}\,df_a(v)=0.
\]
The $c$ differentials are linearly independent, so $b=0$.

If $\mu\ne0$, then $0=b_{f_a,s}=\mu^s b_{f_a,0}$ for every $a$.
Hence all $b_{f_a,\nu}$ vanish, and \eqref{eq:contact-relation} gives
\[
 0=\sum_{i=1}^j b_{F_i,0}\sum_{\nu=0}^{d_i-1}
       \mu^\nu d_v(F_i)_\nu(v,w)
  =\sum_{i=1}^j b_{F_i,0}\,dF_i(v+\mu w).
\]
Since $x\ne q$, we have $v+\mu w\ne0$. By
Lemma~\ref{lem:contact-incidence} and \eqref{eq:contact-exceptional},
$\langle x,q\rangle\subset Y_{\rm reg}$. Thus
\[
 \dim_\CC\operatorname{span}\{dF_i(v+\mu w)\mid1\le i\le j\}=j,
\]
so again $b=0$.

Both cases contradict the choice of $b$. Thus $R=0$ and
\[
 \dim_\CC\operatorname{span}\{d_vg_\nu(v,w)\mid(g,\nu)\in\mathcal J_s\}
 =|\mathcal J_s|=c+A_j+r(s-1).
\]
By the Jacobian criterion applied to \eqref{eq:contact-cone} with
$\eta=w$, the scheme $\widehat{C_s(q)}$ is smooth at $v$ of dimension
$n+1-A_j-r(s-1)$. Choose $\ell\in V^\vee$ with $\ell(v)=1$ and
put $U=C_s(q)\setminus V(\ell)$. The isomorphism
\[
 (\varpi_{C_s(q)},\ell)\colon\varpi_{C_s(q)}^{-1}(U)
 \xrightarrow{\sim}U\times(\mathbb A^1\setminus\{0\})
\]
sends $v$ to $(x,1)$. Hence $C_s(q)$ is smooth at $x$ of dimension
$n-A_j-r(s-1)$.
\end{proof}

\subsection{Construction of an equation of degree $k$}\label{sec:descent}

\subsubsection{Separation from the center of projection}

Throughout \S\ref{sec:descent} we fix a general closed point
$q\in Y_{\rm reg}\setminus X$ as in Lemma~\ref{lem:contact-smooth}
and a nonzero vector $w\in V$ with $q=[w]$.
Choose a general subspace $V_q\subseteq V$ of codimension $j$
containing $w$ and put $\Lambda_q=\PP(V_q^\vee)$.
For $s\ge1$ let $C_s(q)\subset X$ be the fiber over $q$ of
$\mathcal C_s\subset X\times Y$ defined by \eqref{eq:contact-equations}.
Put
\begin{equation}\label{eq:contact-slice}
 B_k=A_j+r(k-1),\qquad m=n-B_k-j,\qquad D=C_k(q)\cap\Lambda_q.
\end{equation}

\begin{lemma}\label{lem:contact-separation}
Assume the hypotheses of Proposition~\ref{prop:contact}.
The scheme $D$ in \eqref{eq:contact-slice} is smooth and integral
of dimension $m$ and meets every closed subvariety of $X$ of
dimension at least $B_k+j$.
Moreover, $q\notin\langle D\rangle$, and there is a homomorphism
\[
 \psi\colon\cN_{X/Y}(-k)|_D\longrightarrow\OO_D
 \qquad\text{such that}\qquad
 \psi(\sigma_{k,w}|_D)=1/k,
\]
where $\sigma_{k,w}$ is defined by \eqref{eq:contact-evaluation}
with $s=k$ and $u=w$.
\end{lemma}

\begin{proof}
\emph{The linear section $D$.}
By \eqref{eq:contact-dimensions}, $m\ge2B_k\ge2c$.
Let $W\subset X$ be a closed subvariety of dimension at least $B_k+j$.
Since $\dim(W\cap\Lambda_q)\ge\dim W-j\ge B_k$,
Lemma~\ref{lem:contact-nonempty} implies that $C_k(q)$ meets
an irreducible component of $W\cap\Lambda_q$ of maximal dimension.
Thus $D$ meets $W$. Taking $W=X$ gives $D\ne\varnothing$.

For $s\in\{k-1,k+1\}$ put $S_s=C_s(q)\cap\Lambda_q$.
By Lemma~\ref{lem:contact-incidence} and \eqref{eq:contact-evaluation},
\[
 S_{k+1}=V(\sigma_{k,w}|_D)\subseteq
 D=V(\sigma_{k-1,w}|_{S_{k-1}})\subseteq S_{k-1}.
\]
By Lemma~\ref{lem:contact-smooth}, the set $E_q$ in
\eqref{eq:contact-exceptional} is empty or has dimension at most $j-1$.
Since $q\notin X$, the hyperplanes in $\PP^{n+c}$ containing $q$
cut out a base-point-free linear system on $X$.
The intersection $\Lambda_q$ of $j$ general such hyperplanes
is therefore disjoint from $E_q$.
By Lemma~\ref{lem:contact-smooth} and Bertini's theorem, $\Lambda_q$
meets $C_s(q)\setminus E_q$ transversely for $s=k,k+1$.
Thus $D$ is smooth of dimension $m$, and $S_{k+1}$, if nonempty,
is smooth of dimension $m-r$.
By \eqref{eq:contact-dimensions},
\[
 2m-\dim\Lambda_q=n-2B_k-c-j>0.
\]
Any two irreducible components of $D$ therefore meet in $\Lambda_q$.
Since $D$ is smooth, its distinct irreducible components are disjoint.
Hence $D$ is integral.

If $S_{k+1}$ were nonempty, it would have codimension $r$ in $D$,
so $\sigma_{k,w}|_D$ would be a regular section.
By \eqref{eq:normal} and $d_{j+1}=k$, we would have
\[
 0<\deg S_{k+1}
 =\int_D c_r(\cN_{X/Y}(-k)|_D)H^{m-r}
 =\deg D\prod_{i>j}(d_i-k)=0.
\]
Thus $S_{k+1}=\varnothing$, so $\sigma_{k,w}(x)\ne0$
for every closed point $x\in D$.

\smallskip\noindent\emph{The point $q$ lies outside the linear span of $D$.}
For every closed point $x\in D$, Lemma~\ref{lem:contact-incidence}
gives $\langle x,q\rangle\subset Y$. Hence
$\langle x,q\rangle\subset T_{Y,q}$.
Since $T_{Y,q}$ has codimension $j$ and $\Lambda_q$ is general
of codimension $j$ through $q$, we have
\[
 \langle D\rangle\subseteq\Lambda_q\cap T_{Y,q},\qquad
 \dim(\Lambda_q\cap T_{Y,q})=n+c-2j.
\]

Fix a closed point $x\in D$ and choose a nonzero vector $v\in V_q$
with $x=[v]$. Choose $h_1,\ldots,h_r$ near $x$ as in
\S\ref{sec:contact-incidence}, and put $f_a=h_a\circ\varpi$ for
$1\le a\le r$. Put $\mathbb A(V_q)=\operatorname{Spec}\operatorname{Sym}(V_q^\vee)$.
The first projection identifies $\widehat{\Lambda_q}\times\{w\}$
with $\widehat{\Lambda_q}=\mathbb A(V_q)\setminus\{0\}$.
For $g\in\{F_1,\ldots,F_j,f_1,\ldots,f_r\}$ and $\nu\ge0$, let
$g_\nu(-,w)$ denote the restriction of $g_\nu$ to
$\widehat{\Lambda_q}\times\{w\}$ near $(v,w)$.
The functions $(F_i)_\nu(-,w)$ and $(f_a)_\nu(-,w)$ with indices
as in \eqref{eq:contact-cone} for $s=k$ cut out $\widehat D$
near $v$.
By \eqref{eq:contact-equations} and the proof of
Lemma~\ref{lem:contact-incidence}, the subfamily
\[
 \begin{aligned}
 (F_i)_\nu(-,w)&=0 &&(1\le i\le j,\ 0\le\nu<d_i),\\
 (f_a)_\nu(-,w)&=0 &&(1\le a\le r,\ 0\le\nu<k-1)
 \end{aligned}
\]
defines $\widehat{S_{k-1}}$ in $\widehat{\Lambda_q}$ near $v$.

For a regular function $g$ near $v$ in $\mathbb A(V)$
and an integer $\nu\ge0$, we have
\[
 d_vg_\nu(v,w)(w)
 =[t^\nu]\frac{d}{dt}g(v+tw)=(\nu+1)g_{\nu+1}(v,w).
\]
Since $v\in\widehat D$ and
$(F_i)_{d_i}(v,w)=F_i(w)=0$ for $1\le i\le j$,
\eqref{eq:contact-cone} gives
\begin{equation}\label{eq:contact-direction}
 \begin{aligned}
 d_v(F_i)_\nu(v,w)(w)&=0
     &&(1\le i\le j,\ 0\le\nu<d_i),\\
 d_v(f_a)_\nu(v,w)(w)&=0
     &&(1\le a\le r,\ 0\le\nu<k-1),\\
 d_v(f_a)_{k-1}(v,w)(w)&=k(f_a)_k(v,w)
     &&(1\le a\le r).
 \end{aligned}
\end{equation}
Since $\sigma_{k,w}(x)\ne0$, \eqref{eq:contact-evaluation} gives
$(f_a)_k(v,w)\ne0$ for some $a$. Since $w\in V_q$, it follows from
\eqref{eq:contact-direction} that
\[
 w\in T_v\widehat{S_{k-1}},\qquad w\notin T_v\widehat D.
\]
In particular, $q\notin T_{D,x}$.

If $q\in\langle D\rangle$, the projection
\[
 \rho_q|_D\colon D\longrightarrow
 \{L\in\Pi_q\mid L\subset\langle D\rangle\},\qquad
 x\longmapsto\langle x,q\rangle,
\]
would be unramified since $q\notin T_{D,x}$ for every closed point
$x\in D$. Since $m>1$, Zak's theorem
\cite[\S3, Theorem~3(b) and Remark~1]{Zak} would give
\[
 3(n-B_k-j)=3m\le2(\dim\langle D\rangle-2)\le2(n+c-2j-2).
\]
Thus $n\le3B_k+2c-j-4$, contrary to \eqref{eq:contact-dimensions}.

\smallskip\noindent\emph{Construction of $\psi$.}
The $B_k-r$ equations in \eqref{eq:contact-equations} for $s=k-1$
and the $j$ linear equations of $\Lambda_q$ locally define $S_{k-1}$
in $X$. The section $\sigma_{k-1,w}|_{S_{k-1}}$ defines $D$ in
$S_{k-1}$ by $r$ local equations. Hence for every closed point $x\in D$,
\[
 m+r\le\dim_x S_{k-1}\le\dim T_x S_{k-1}
 \le\dim T_xD+r=m+r.
\]
Thus $S_{k-1}$ is smooth along $D$ and $D$ has codimension $r$
in $S_{k-1}$.

Since $q\notin\langle D\rangle$, choose
$\ell\in V_q^\vee=H^0(\Lambda_q,\OO_{\Lambda_q}(1))$
with $\ell|_D=0$ and $\ell(w)=1$.
The sections $\sigma_{k-1,w}|_{S_{k-1}}$ and $\ell|_{S_{k-1}}$
vanish on $D$. Their differentials along $D$, tensored with
$\OO_D(-1)$, give the homomorphisms
\begin{equation}\label{eq:contact-differentials}
 \begin{aligned}
 \alpha&=d(\sigma_{k-1,w}|_{S_{k-1}})(-1)\colon
 \cN_{D/S_{k-1}}(-1)\xrightarrow{\sim}\cN_{X/Y}(-k)|_D,\\
 \beta&=d(\ell|_{S_{k-1}})(-1)\colon
 \cN_{D/S_{k-1}}(-1)\longrightarrow\OO_D.
 \end{aligned}
\end{equation}
Since $\sigma_{k-1,w}|_{S_{k-1}}$ is a regular section with zero
scheme $D$, $\alpha$ is an isomorphism. Put $\psi=\beta\circ\alpha^{-1}$.

For each closed point $x\in D$, choose $v$ and $h_1,\ldots,h_r$
as in the calculation of \eqref{eq:contact-direction}.
Let $\bar w_x$ be the class of $w$ in
\[
 \cN_{D/S_{k-1}}(-1)|_x
 =T_v\widehat{S_{k-1}}/T_v\widehat D.
\]
For $1\le a\le r$ let $\bar h_a$ be the class of $h_a|_Y$ in
$\mathcal I_{X/Y}/\mathcal I_{X/Y}^2$.
By Lemma~\ref{lem:contact-incidence} and \eqref{eq:contact-evaluation},
for $\xi\in\widehat{S_{k-1}}$ near $v$ we have
\[
 \sigma_{k-1,w}([\xi])(\bar h_a([\xi]))
 =(f_a)_{k-1}(\xi,w)\,\xi^{\otimes(k-1)}.
\]
Since $(f_a)_{k-1}(v,w)=0$ and $\OO_D(-1)|_x=\CC v$,
\eqref{eq:contact-direction} and \eqref{eq:contact-differentials} give
\[
 \begin{aligned}
 \alpha_x(\bar w_x)(\bar h_a(x))
 &=d_v(f_a)_{k-1}(v,w)(w)\,v^{\otimes k}\\
 &=k(f_a)_k(v,w)\,v^{\otimes k}
 =k\sigma_{k,w}(x)(\bar h_a(x)).
 \end{aligned}
\]
The classes $\bar h_1(x),\ldots,\bar h_r(x)$ form a basis of
$(\mathcal I_{X/Y}/\mathcal I_{X/Y}^2)|_x$.
Thus $\alpha_x(\bar w_x)=k\sigma_{k,w}(x)$ and
\[
 k\psi_x(\sigma_{k,w}(x))=\beta_x(\bar w_x)=\ell(w)=1.
\]
Since $D$ is reduced, $\psi(\sigma_{k,w}|_D)=1/k$.
\end{proof}

\subsubsection{Descent to $Y$ and lifting to projective space}

\begin{proof}[Proof of Proposition~\ref{prop:contact}]
\emph{Connectedness of $D\cap C_k(y)$.}
Put $I=\mathcal C_k\cap(D\times Y)$, with $D$ as in
\eqref{eq:contact-slice}, and let $\pi_D\colon I\to D$ and
$\pi\colon I\to Y$ be the two projections.
Fix a closed point $y\in Y$. We show that
$\pi^{-1}(y)=D\cap C_k(y)$ is nonempty and connected.

By Lemma~\ref{lem:contact-nonempty}, $C_k(y)$ is nonempty and
each irreducible component $W$ of $C_k(y)$ has dimension at least
$n-B_k$. By Lemma~\ref{lem:contact-separation} and
\eqref{eq:contact-dimensions},
\[
 \dim D+\dim W\ge 2n-2B_k-j>n+c.
\]
Hence $D\cap W$ is nonempty and connected by the Fulton--Hansen
connectedness theorem \cite{FH}.

Let $W,W'$ be two irreducible components of $C_k(y)$.
Since $\dim W+\dim W'\ge 2n-2B_k>n+c$, we have
$W\cap W'\ne\varnothing$.
The diagonal of the smooth variety $X$ is locally defined by $n$
equations in $X\times X$. Hence every irreducible component $T$
of $W\cap W'$ satisfies
\[
 \dim T\ge\dim W+\dim W'-n\ge n-2B_k\ge B_k+j
\]
by \eqref{eq:contact-dimensions}.
By Lemma~\ref{lem:contact-separation}, $D$ meets $T$.
Thus the connected sets $D\cap W$ meet pairwise, so their union
$D\cap C_k(y)$ is connected.

\smallskip\noindent\emph{Descent by Stein factorization.}
Put $\pi_{\rm red}=\pi|_{I_{\rm red}}\colon I_{\rm red}\to Y$.
Over each closed point of $Y$, the fibers of $\pi_{\rm red}$ and
$\pi$ have the same underlying topological space.
In the Stein factorization
\[
 I_{\rm red}\xrightarrow{f}Y'\xrightarrow{\rho}Y,\qquad
 Y'=\operatorname{Spec}_Y\bigl((\pi_{\rm red})_*\OO_{I_{\rm red}}\bigr),
\]
the scheme $Y'$ is reduced since $I_{\rm red}$ is reduced.
Since $f$ is surjective, for each closed point $y\in Y$ the set
$\rho^{-1}(y)=f(\pi_{\rm red}^{-1}(y))$ is nonempty and connected.
Since $\rho$ is finite, $\rho^{-1}(y)$ consists of one point.
Choose an irreducible component of $Y'$ dominating $Y$.
This component contains all closed points of $Y'$, so $Y'$ is integral.
In characteristic zero a general fiber of $\rho$ consists of
$[\CC(Y'):\CC(Y)]$ distinct points. Thus $\rho$ is birational.
Since $Y$ is normal by Lemma~\ref{lem:normality}, $\rho$ is an
isomorphism.

Let $\psi$ be the homomorphism of Lemma~\ref{lem:contact-separation}.
Since $(\pi_{\rm red})_*\OO_{I_{\rm red}}=\OO_Y$, the projection
formula gives a unique section $\theta\in H^0(Y,\OO_Y(k))$ such that
\[
 \pi_{\rm red}^*\theta
 =\left.\bigl((\pi_D^*\psi\otimes 1)(\sigma_k|_I)\bigr)
  \right|_{I_{\rm red}}.
\]
Thus $\theta(y)=(\psi_x\otimes 1)(\sigma_k(x,y))$ for every
closed point $(x,y)\in I$.
For every closed point $x\in D$ we have $(x,q)\in I$, so
\eqref{eq:contact-evaluation} and Lemma~\ref{lem:contact-separation} give
\[
 \theta(q)(w^{\otimes k})=\psi_x(\sigma_{k,w}(x))=1/k.
\]

For a closed point $y\in X$ we have $y\in C_{k+1}(y)$ by
Lemma~\ref{lem:contact-incidence}. By Lemma~\ref{lem:contact-nonempty}
and \eqref{eq:contact-dimensions},
$\dim C_{k+1}(y)\ge n-B_k-r\ge n-2B_k\ge B_k+j$.
By Lemma~\ref{lem:contact-separation}, we may choose a closed point
$x\in D\cap C_{k+1}(y)$. Then
$(x,y)\in\mathcal C_{k+1}=V(\sigma_k)$, so $\theta(y)=0$.
Since $X$ is reduced, $\theta|_X=0$.

\smallskip\noindent\emph{The lift $F$ and smoothness of $Y\cap V(F)$ along $X$.}
Since $Y$ is a complete intersection, we have a surjection
\[
 H^0(\PP^{n+c},\OO_{\PP^{n+c}}(k))\twoheadrightarrow H^0(Y,\OO_Y(k)).
\]
Choose a form $F$ of degree $k$ with $F|_Y=\theta$.
Then $F|_X=0$ and $F(w)=1/k$, so $F|_Y\ne0$.

For a closed point $x\in C_k(q)$, put $L=\langle x,q\rangle$.
Since $q\notin X$, Lemma~\ref{lem:contact-incidence} gives
$L\subset Y$ and $\operatorname{length}(L\cap X)\ge k$.
As $F(w)\ne0$, Lemma~\ref{lem:line} gives $s_F(x)\ne0$.
Hence $V(s_F)\cap C_k(q)=\varnothing$.
Since $\cN_{X/Y}^\vee(k)$ has rank $r$, every irreducible
component of $V(s_F)$ has dimension at least $n-r$.
But $n-r\ge B_k$ by \eqref{eq:contact-dimensions}, so every such
component meets $C_k(q)$ by Lemma~\ref{lem:contact-nonempty}.

Thus $V(s_F)=\varnothing$. By the Jacobian criterion,
$Y\cap V(F)$ is smooth of codimension $j+1$ along $X$.
Lemma~\ref{lem:integrality} with $h=j+1$ completes the proof.
\end{proof}

\section{Equations of degree \texorpdfstring{$k>e_X$}{k > eX}}\label{part:conormal}

For the induction step with $k>e_X$, we make the following assumptions.
\begin{enumerate}
\renewcommand{\theenumi}{H\arabic{enumi}}
\item\label{hyp:geometry}
$X\subset\PP^{n+c}_{\CC}$ is a smooth irreducible nondegenerate variety
of dimension $n$ and codimension $c\ge2$ with $\omega_X\simeq\OO_X(e_X)$,
$n\ge\max\{10^5,4.1c\}$ and $(3e_X-1)c\le n+3$.
Let $2\le d_1\le\cdots\le d_c$ be the integers in the factorization
$c(\cN_X)=\prod_{i=1}^c(1+d_iH)$ of Proposition~\ref{prop:roots}.

Fix $0\le j<c$ and let $Y\subset\PP^{n+c}$ be an integral
complete intersection of degrees $d_1,\ldots,d_j$ containing $X$
in its smooth locus, with $Y=\PP^{n+c}$ if $j=0$.
Suppose that $k=d_{j+1}>e_X$ and $d_i<k$ for $1\le i\le j$.
Put $\beta_i=d_i-1$, $r=c-j$, $A_j=\sum_{i=1}^j\beta_i$ and $p=k-1$.

\item\label{hyp:form}
$F$ is a homogeneous form of degree $k$ with $F|_X=0$ and $F|_Y\ne0$.
Let $s_F\in H^0(X,\cN_{X/Y}^\vee(k))$ be its conormal section as in
Section~\ref{sec:induction}. Put $Z=V(s_F)\subset X$ and, if
$Z\ne\varnothing$, $t_0=\codim_X Z$.
\end{enumerate}

\subsection{Multisecant lines and the twisted conormal bundle}\label{sec:conormal}

\begin{proposition}\label{prop:high}
Assume \eqref{hyp:geometry} and let $u$ be the number of occurrences of $k$ among the $d_i$.
There are forms $F_{j+1},\ldots,F_{j+u}$ of degree $k$ vanishing
on $X$ such that $Y\cap V(F_{j+1},\ldots,F_{j+u})$ is an integral
complete intersection of codimension $j+u$ in $\PP^{n+c}$, smooth
along $X$.
\end{proposition}

\subsubsection{Linearly independent sections of $\mathcal I_{X/Y}(k)$}

For $u$ as in Proposition~\ref{prop:high}, we have
\begin{equation}\label{eq:number}
 h^0(Y,\OO_Y(k))-h^0(X,\OO_X(k))=u.
\end{equation}

\begin{proof}[Proof of \eqref{eq:number}]
Choose a smooth complete intersection $X_0$ of degrees
$d_1,\ldots,d_c$ in $\PP^{n+c}$.
Put $H_0=c_1(\OO_{X_0}(1))$. The Euler sequence, the normal
sequences of $X$ and $X_0$ in $\PP^{n+c}$, and
Proposition~\ref{prop:roots} give
\[
 c(T_X)=\frac{(1+H)^{n+c+1}}{\prod_{i=1}^c(1+d_iH)},
 \qquad
 c(T_{X_0})=\frac{(1+H_0)^{n+c+1}}{\prod_{i=1}^c(1+d_iH_0)}.
\]
Since $\int_X H^n=\int_{X_0}H_0^n=\prod_{i=1}^c d_i$,
the Hirzebruch--Riemann--Roch theorem gives
\[
 \chi(X,\OO_X(t))=\chi(X_0,\OO_{X_0}(t))\qquad(t\in\ZZ).
\]
The adjunction formula and Proposition~\ref{prop:roots} give
\[
 \omega_{X_0}\simeq
 \OO_{X_0}\Bigl(\sum_{i=1}^c d_i-n-c-1\Bigr)=\OO_{X_0}(e_X).
\]
Since $\omega_X\simeq\OO_X(e_X)$ and $k>e_X$, Kodaira vanishing
on $X$ and $X_0$ gives
\[
 h^0(X,\OO_X(k))=h^0(X_0,\OO_{X_0}(k)).
\]

Since $d_i\ge k$ for $i>j$ and exactly $u$ of these degrees
are equal to $k$, we have
\[
 \prod_{i>j}(1-z^{d_i})\equiv 1-uz^k\pmod{z^{k+1}}.
\]
Since $Y$ and $X_0$ are complete intersections of positive dimension,
their Hilbert series give
\[
 h^0(Y,\OO_Y(k))-h^0(X_0,\OO_{X_0}(k))
 =[z^k]\left(
 \frac{\prod_{i\le j}(1-z^{d_i})}{(1-z)^{n+c+1}}
 \Bigl(1-\prod_{i>j}(1-z^{d_i})\Bigr)\right)=u.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:independence}
Assume \eqref{hyp:geometry} and \eqref{hyp:form}.
Then the zero scheme $Z$ of $s_F$ is empty.
\end{proposition}

\begin{proof}[Deduction of Proposition~\ref{prop:high} from
Proposition~\ref{prop:independence}]
By \eqref{eq:number}, $h^0(Y,\mathcal I_{X/Y}(k))\ge u$.
Since $Y$ is a complete intersection, every section of $\OO_Y(k)$
is the restriction of a form of degree $k$ on $\PP^{n+c}$.
Choose forms $F_{j+1},\ldots,F_{j+u}$ of degree $k$ whose restrictions
to $Y$ are linearly independent in $H^0(Y,\mathcal I_{X/Y}(k))$.

For any nonzero $(a_{j+1},\ldots,a_{j+u})\in\CC^u$, the form
$F=\sum_{i=j+1}^{j+u}a_iF_i$ satisfies $F|_X=0$ and $F|_Y\ne0$.
By Proposition~\ref{prop:independence}, for every closed point
$x\in X$ we have
\[
 \sum_{i=j+1}^{j+u}a_i s_{F_i}(x)=s_F(x)\ne0.
\]
Thus the vectors $s_{F_{j+1}}(x),\ldots,s_{F_{j+u}}(x)$ are
linearly independent in $\cN_{X/Y}^\vee(k)|_x$. Hence
$Y\cap V(F_{j+1},\ldots,F_{j+u})$ is smooth of codimension $j+u$
in $\PP^{n+c}$ along $X$. Lemma~\ref{lem:integrality} with
$h=j+u$ completes the proof.
\end{proof}

We now turn to Proposition~\ref{prop:independence}.
The proof proceeds by contradiction. If $Z\ne\varnothing$,
the top-dimensional component of the Segre class of $Z$ in $X$
has positive degree with respect to $H$. We study intersection
numbers on the blowup of $X$ along $Z$ to show that this degree
must vanish.

For this argument we need, in particular, $p\ge4$ and $n\ge2p^2/3$.
To establish these inequalities, we estimate $t_0$ from below
using multisecant lines and from above using the top Chern class
of $\cN_{X/Y}^\vee(k)$.

\subsubsection{An inequality for the degrees}

Under \eqref{hyp:geometry}, put $\delta=n-A_j-(r-1)p$. Then
\begin{equation}\label{eq:delta}
 \delta=p-e_X-1+\sum_{i>j}(\beta_i-p)\ge p-e_X-1.
\end{equation}

\begin{proof}[Proof of \eqref{eq:delta}]
By Proposition~\ref{prop:roots},
\[
 n+1+e_X=A_j+\sum_{i>j}\beta_i
        =A_j+rp+\sum_{i>j}(\beta_i-p).
\]
Substituting this expression for $n$ into $\delta=n-A_j-(r-1)p$
and using $\beta_i\ge p$ for $i>j$ gives \eqref{eq:delta}.
\end{proof}

\subsubsection{Multisecant lines through a closed point}\label{sec:secants}

\begin{lemma}\label{sc:secants}
Let $X\subset\PP^{n+c}$ be a smooth irreducible variety of dimension
$n$ and codimension $c\ge1$. Let $0\le j<c$ and let $Y\subset\PP^{n+c}$
be an integral complete intersection of degrees $d_1,\ldots,d_j$
containing $X$ in its smooth locus. Take $Y=\PP^{n+c}$ if $j=0$.
Put $r=c-j$ and $A_j=\sum_{i\le j}(d_i-1)$. Suppose that there are
integers $2\le k=d_{j+1}\le\cdots\le d_c$ such that
\[
 c(\cN_{X/Y})=\prod_{i>j}(1+d_iH),\qquad
 \delta=n-A_j-(r-1)(k-1)\ge1.
\]
Let $P\in Y\setminus X$ be a closed point. For each integer
$0\le s\le k$ put
\[
 \Sigma_s=\{L\in\Pi_P\mid L\subset Y,\
                \operatorname{length}(L\cap X)\ge s\}.
\]
Then $\Sigma_k$ is a nonempty closed subset of $\Pi_P$
of dimension at least $\delta$.
\end{lemma}

\begin{proof}
\emph{The dimensions of the loci $\Sigma_s$.}
Put $N=n+c$ and choose homogeneous coordinates $[x_0:\cdots:x_N]$ on $\PP^N$
such that $P=[1:0:\cdots:0]$. In these coordinates
$\Pi_P\simeq\PP^{N-1}$, and for $0\ne y\in\CC^N$ the point
$[y]\in\PP^{N-1}$ represents the line
\[
 \{[x_0:ty]\mid[x_0:t]\in\PP^1\}.
\]
Choose homogeneous forms $F_1,\ldots,F_j$ of degrees
$d_1,\ldots,d_j$ defining $Y$. Since $P\in Y$, we have
\[
 F_i(x_0,ty)=\sum_{\ell=1}^{d_i}f_{i,\ell}(y)x_0^{d_i-\ell}t^\ell,
\]
where $f_{i,\ell}$ is homogeneous of degree $\ell$. Thus $\Sigma_0$
is cut out in $\PP^{N-1}$ by the equations
\[
 f_{i,\ell}(y)=0\qquad(1\le i\le j,\ 1\le\ell\le d_i).
\]
Each irreducible component of $\Sigma_0$ therefore has dimension
at least $N-1-\sum_{i\le j}d_i$.

Give $\Sigma_0$ the closed subscheme structure in $\Pi_P$ defined
by the forms $f_{i,\ell}$ for $1\le i\le j$ and $1\le\ell\le d_i$.
Let $\pi_0\colon\mathcal L_0\to\Sigma_0$ be the restriction of the
universal family of lines through $P$ to $\Sigma_0$.
The expansion of $F_i(x_0,ty)$ gives $F_i|_{\mathcal L_0}=0$
for $1\le i\le j$. Hence we have an evaluation morphism
\[
 v_0\colon\mathcal L_0\longrightarrow Y,\qquad (x,L)\longmapsto x.
\]

For $1\le s\le k$ consider the projective bundle
\[
 p_s\colon H_s=\PP_{\Sigma_0}\bigl(((\pi_0)_*v_0^*\OO_Y(s))^\vee\bigr)
 \longrightarrow\Sigma_0.
\]
For a closed point $L\in\Sigma_0$, the fiber
$p_s^{-1}(L)=\PP(H^0(L,\OO_L(s))^\vee)$ parametrizes the effective
divisors $\Xi$ of degree $s$ on $L$. In particular, $p_s$ has
relative dimension $s$. Put
$\mathcal L_s=\mathcal L_0\times_{\Sigma_0}H_s$ and let
$\pi_s\colon\mathcal L_s\to H_s$ be the projection.
Let $\mathcal D_s\subset\mathcal L_s$ be the universal effective
Cartier divisor, with fiber $\Xi$ over $(L,\Xi)\in H_s$.
The projection $\operatorname{pr}_s=\pi_s|_{\mathcal D_s}$ is finite
and flat of degree $s$. Denote by $v_s$ the composite
$\mathcal D_s\hookrightarrow\mathcal L_s\to\mathcal L_0
\xrightarrow{v_0}Y$.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \mathcal D_s \arrow[r,hook] \arrow[dr,"\operatorname{pr}_s"']
   \arrow[rrr,bend left=27,"v_s"] &
 \mathcal L_s \arrow[r] \arrow[d,"\pi_s"]
   \arrow[dr,phantom,"\lrcorner",very near start] &
 \mathcal L_0 \arrow[r,"v_0"'] \arrow[d,"\pi_0"] & Y \\
 & H_s \arrow[r,"p_s"'] & \Sigma_0 &
\end{tikzcd}
\]

Put
\[
 \mathcal A_s=(\operatorname{pr}_s)_*\OO_{\mathcal D_s},\qquad
 \mathcal M_s=(\operatorname{pr}_s)_*v_s^*\mathcal I_{X/Y}.
\]
The algebra $\mathcal A_s$ is locally free of rank $s$ as an
$\OO_{H_s}$-module.
The inclusion $\mathcal I_{X/Y}\hookrightarrow\OO_Y$ induces an
$\mathcal A_s$-linear homomorphism
$\varphi_s\colon\mathcal M_s\to\mathcal A_s$.
Define the closed subscheme $I_s\subset H_s$ by the ideal
\[
 \mathcal I_{I_s/H_s}
 =\im\bigl(\mathcal M_s\otimes_{\OO_{H_s}}\mathcal A_s^\vee
 \longrightarrow\OO_{H_s},\quad
 m\otimes\ell\longmapsto\ell(\varphi_s(m))\bigr).
\]

For a morphism $a\colon B\to H_s$, put
$\mathcal D_{s,B}=\mathcal D_s\times_{H_s}B$.
Let $\operatorname{pr}_{s,B}\colon\mathcal D_{s,B}\to B$ be
the projection and $v_{s,B}$ the composite
$\mathcal D_{s,B}\to\mathcal D_s\xrightarrow{v_s}Y$.
Since $\operatorname{pr}_s$ is finite, we have
\[
 a^*\mathcal A_s\simeq(\operatorname{pr}_{s,B})_*\OO_{\mathcal D_{s,B}},
 \qquad
 a^*\mathcal M_s\simeq(\operatorname{pr}_{s,B})_*v_{s,B}^*\mathcal I_{X/Y}.
\]
Under these identifications $a^*\varphi_s$ is the direct image of
$v_{s,B}^*\mathcal I_{X/Y}\to\OO_{\mathcal D_{s,B}}$ under
$\operatorname{pr}_{s,B}$. Since $\operatorname{pr}_{s,B}$ is affine,
\[
 a\text{ factors through }I_s
 \quad\Longleftrightarrow\quad a^*\varphi_s=0
 \quad\Longleftrightarrow\quad v_{s,B}\text{ factors through }X.
\]

Fix a closed point $h=(L,\Xi)\in I_s$. Since $\Xi\subset X$,
we have
\[
 \mathcal A_s|_h=H^0(\Xi,\OO_\Xi),\qquad
 \mathcal M_s|_h\simeq H^0(\Xi,\cN_{X/Y}^\vee|_\Xi).
\]
The bundle $\cN_{X/Y}^\vee$ has rank $r$ and its restriction to
the finite scheme $\Xi$ is trivial. Choose local sections
$m_1,\ldots,m_r$ of $\mathcal M_s$ whose values at $h$ form
a basis of $\mathcal M_s|_h$ over $\mathcal A_s|_h$.
By Nakayama's lemma, $m_1,\ldots,m_r$ generate $\mathcal M_s$
over $\mathcal A_s$ on an open neighborhood $U$ of $h$. Hence
\[
 I_s\cap U=V\bigl(\varphi_s(m_1),\ldots,\varphi_s(m_r)\bigr)
 \subset U.
\]
Each $\varphi_s(m_i)$ is a section of the rank-$s$ bundle
$\mathcal A_s|_U$, so $I_s$ is locally defined by at most $rs$
equations in $H_s$.

For a closed point $L\in\Sigma_0$, the scheme $L\cap X$ is finite
since $P\notin X$. The closed points of the fiber of $p_s|_{I_s}$
over $L$ correspond to the effective divisors of degree $s$ on $L$
contained in $L\cap X$. There are finitely many such divisors,
and one exists if and only if $\operatorname{length}(L\cap X)\ge s$.
Thus $p_s|_{I_s}$ is projective with finite fibers and has image
$\Sigma_s$. In particular, $\Sigma_s$ is closed in $\Pi_P$.
If $\Sigma_s\ne\varnothing$, Krull's height theorem and the
dimension estimate for each component of $\Sigma_0$ give
\begin{equation}\label{sc:dimension}
 \dim\Sigma_s=\dim I_s
 \ge N-1-\sum_{i\le j}d_i+s-rs=\delta+(k-s)(r-1).
\end{equation}

\smallskip\noindent\emph{Nonemptiness of $\Sigma_k$.}
For a closed point $x=[x_0:y]\in X$ we have $y\ne0$, since $P\notin X$.
As $F_i(x_0,y)=0$, the line $\langle P,x\rangle$ is contained
in $Y$ if and only if
\[
 f_{i,\ell}(y)=0\qquad(1\le i\le j,\ 1\le\ell<d_i).
\]
Indeed, these equations imply $f_{i,d_i}(y)=F_i(x_0,y)=0$.
Since $\delta\ge1$, we have $A_j\le n$. Hence these $A_j$
homogeneous equations of positive degrees have a common zero on
$X$, so $\Sigma_1\ne\varnothing$.

Suppose that $\Sigma_s\ne\varnothing$ for some $1\le s<k$.
Put $b=\dim I_s$. By \eqref{sc:dimension},
\[
 b\ge\delta+(k-s)(r-1)\ge r.
\]

Put
\[
 \mathcal L=\mathcal L_s\times_{H_s}I_s,\qquad
 \mathcal D=\mathcal D_s\times_{H_s}I_s\subset\mathcal L.
\]
Let $\pi\colon\mathcal L\to I_s$ be the projection and
$v\colon\mathcal L\to Y$ the evaluation morphism. By the definition
of $I_s$, the restriction $v|_{\mathcal D}$ factors through $X$.
Denote the induced morphism by $g\colon\mathcal D\to X$.
Put $A=v^*\OO_Y(1)$ and let
\[
 e_P\colon I_s\longrightarrow\mathcal L,\qquad
 (L,\Xi)\longmapsto(P,L,\Xi)
\]
be the section of $\pi$ defined by $P$.
Since $\pi$ is a $\PP^1$-bundle and
$\OO_{\mathcal L}(\mathcal D)\otimes A^{-s}$ has degree zero on
each fiber, this line bundle is the pullback of a line bundle on $I_s$.
Since $P\notin X$, the image of $e_P$ is disjoint from $\mathcal D$.
Moreover, $v\circ e_P$ is constant. Thus
\[
 e_P^*\OO_{\mathcal L}(\mathcal D)\simeq e_P^*A\simeq\OO_{I_s},
 \qquad \OO_{\mathcal L}(\mathcal D)\simeq A^{\otimes s}.
\]

Fix an isomorphism
$\OO_{\mathcal L}(-\mathcal D)|_{\mathcal D}\simeq g^*\OO_X(-s)$.
The inclusion
$\mathcal I_{X/Y}\OO_{\mathcal L}\subseteq\mathcal I_{\mathcal D/\mathcal L}$
induces a homomorphism
\[
 \alpha\colon g^*\cN_{X/Y}^\vee\longrightarrow
 \mathcal I_{\mathcal D/\mathcal L}/\mathcal I_{\mathcal D/\mathcal L}^2
 \simeq\OO_{\mathcal L}(-\mathcal D)|_{\mathcal D}
 \simeq g^*\OO_X(-s).
\]
Let $\tau\in H^0(\mathcal D,g^*(\cN_{X/Y}(-s)))$ be the section
corresponding to $\alpha$.

The morphism $g$ is proper. For a closed point $x\in X$, every
closed point $(x,L,\Xi)\in g^{-1}(x)$ satisfies
$L=\langle P,x\rangle$ and $\Xi\subseteq L\cap X$.
There are only finitely many such divisors $\Xi$ on $L$, so $g$ is
finite.

Since $\pi|_{\mathcal D}\colon\mathcal D\to I_s$ is finite and
flat of degree $s$, we have $\dim\mathcal D=b$.
Choose an irreducible component $T$ of $\mathcal D$ of dimension $b$.
Give $T$ its reduced structure. Since $g|_T$ is finite,
$A|_T=(g|_T)^*\OO_X(1)$ is ample.
By the hypothesis on $c(\cN_{X/Y})$,
\[
 \int_T c_r\bigl((g|_T)^*(\cN_{X/Y}(-s))\bigr)c_1(A|_T)^{b-r}
 =\Bigl(\prod_{i>j}(d_i-s)\Bigr)\int_T c_1(A|_T)^b>0,
\]
since $d_i\ge k>s$ for $i>j$.

Thus $\tau|_T$ vanishes at some closed point $\xi=(x,L,\Xi)\in T$.
Since $\mathcal D$ is a relative effective Cartier divisor with
fiber $\Xi$ over $(L,\Xi)$, we have
$\mathcal I_{\mathcal D/\mathcal L}|_L=\mathcal I_{\Xi/L}$.
The map on fibers
\[
 \alpha_\xi\colon
 \frac{\mathcal I_{X/Y,x}}{\mathfrak m_{Y,x}\mathcal I_{X/Y,x}}
 \longrightarrow
 \frac{\mathcal I_{\Xi/L,x}}{\mathfrak m_{L,x}\mathcal I_{\Xi/L,x}},
 \qquad \bar h\longmapsto\overline{h|_L}
\]
is zero because $\tau(\xi)=0$. Hence
\[
 \mathcal I_{X/Y,x}\OO_{L,x}\subseteq
 \mathfrak m_{L,x}\mathcal I_{\Xi/L,x}
 =\mathcal I_{(\Xi+x)/L,x}.
\]
Away from $x$ the divisors $\Xi+x$ and $\Xi$ agree. Since
$\Xi\subseteq L\cap X$, we obtain $\Xi+x\subseteq L\cap X$.
Thus $L\in\Sigma_{s+1}$. By induction $\Sigma_k\ne\varnothing$,
and \eqref{sc:dimension} gives $\dim\Sigma_k\ge\delta$.
\end{proof}

\subsubsection{The codimension of $V(s_F)$ in $X$}

\begin{lemma}\label{lem:codimension}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Let $\delta$ be as in \eqref{eq:delta}.
Then~$\delta<t_0<r$~and
\begin{equation}\label{fail}
 \begin{gathered}
 p\ge\max\{4,e_X+2\},\qquad
 p-e_X\le\delta+1\le t_0\le r-1,\\
 n\le A_j+(r-1)p+r-2\le(p+1)c-p-2-2j.
 \end{gathered}
\end{equation}
Moreover,
\begin{equation}\label{fail:size}
 3e_X\le p+1,\qquad
 r\ge p-e_X+1,\qquad
 n\ge rp-1-e_X\ge(2p^2+p-4)/3\ge 2p^2/3.
\end{equation}
\end{lemma}

\begin{proof}
Since $d_i<k$ for $i\le j$, we have $A_j\le j(p-1)$.
If $\delta<r$, then $\delta\le r-1$, so \eqref{eq:bounds} gives
\[
 4.1c\le n=A_j+(r-1)p+\delta
 \le j(p-1)+(r-1)(p+1)=(p+1)c-p-1-2j.
\]
Hence $p\ge4$. The second inequality in \eqref{eq:bounds} gives
\[
 (3e_X-1)c\le n+3\le(p+1)c-(p-2+2j)<(p+1)c.
\]
Since $e_X$ and $p$ are integers, $3e_X\le p+1$.
By \eqref{eq:delta} we therefore have
\begin{equation}\label{eq:delta-small}
 \delta<r\quad\Longrightarrow\quad
 p\ge4,\qquad 3e_X\le p+1,\qquad
 \delta\ge p-e_X-1\ge\frac{2p-4}{3}>1.
\end{equation}
If $\delta\ge r$, then $\delta\ge r=c-j\ge1$.
Thus the hypothesis $\delta\ge1$ of Lemma~\ref{sc:secants}
holds in both cases.

Choose a closed point $P\in Y\setminus V(F)$. By \eqref{eq:normal}
and Lemma~\ref{sc:secants}, the locus $\Sigma_k\subset\Pi_P$
of lines $L\subset Y$ with $\operatorname{length}(L\cap X)\ge k$
is closed, nonempty and of dimension at least $\delta$.

Since $P\notin X$, the morphism
\[
 \rho_P|_X\colon X\longrightarrow\Pi_P,\qquad
 x\longmapsto\langle P,x\rangle
\]
is finite. Put $S_P=(\rho_P|_X)^{-1}(\Sigma_k)$.
Every line in $\Sigma_k$ meets $X$, so $\dim S_P=\dim\Sigma_k\ge\delta$.
For every closed point $x\in S_P$, the line $L=\langle P,x\rangle$
lies in $Y$ and satisfies $\operatorname{length}(L\cap X)\ge k$.
Since $F(P)\ne0$, Lemma~\ref{lem:line} gives $s_F(x)\ne0$.
Hence $S_P\cap Z=\varnothing$.

Since $Z$ is locally cut out by $r$ equations, each of its
irreducible components has codimension at most $r$ in $X$.
If $t_0=r$, the section $s_F$ is regular since $X$ is smooth.
By \eqref{eq:normal} and $d_{j+1}=k$, we would have
\[
 0<\deg Z=\int_X c_r(\cN_{X/Y}^\vee(k))H^{n-r}
       =d\prod_{i>j}(k-d_i)=0.
\]
Thus $t_0<r$.

Choose an integral closed subvariety $Z_0\subseteq Z$ of dimension
$n-t_0$ and let $\alpha\in H^{2t_0}(X,\ZZ)$ be its cohomology class.
Since $2t_0\le2c-2\le n-c$, \eqref{eq:cohomology} gives
$\alpha=mH^{t_0}$ for some $m\in\ZZ$. We have
\[
 md=\int_X\alpha H^{n-t_0}=\deg Z_0>0.
\]

If $\delta\ge t_0$, then $\dim S_P\ge t_0$, so $S_P$ contains
an integral closed subvariety $T$ of dimension $t_0$.
Since $S_P\cap Z=\varnothing$, we have $T\cap Z_0=\varnothing$
and hence $\alpha|_T=0$. This contradicts
\[
 \int_T\alpha|_T=m\int_T H^{t_0}=m\deg T>0.
\]
Thus $\delta<t_0$.

Since $\delta<t_0<r$, \eqref{eq:delta-small} gives
$p\ge4$, $3e_X\le p+1$ and
\[
 2\le p-e_X\le\delta+1\le t_0\le r-1.
\]
In particular, $p\ge e_X+2$ and $r\ge p-e_X+1$.
Since $\delta\le r-2$ and $A_j\le j(p-1)$, we have
\[
 \begin{aligned}
 n&=A_j+(r-1)p+\delta\le A_j+(r-1)p+r-2\\
  &\le j(p-1)+(r-1)p+r-2=(p+1)c-p-2-2j.
 \end{aligned}
\]
This proves \eqref{fail}. By Proposition~\ref{prop:roots},
$n+1+e_X=\sum_{i=1}^c(d_i-1)\ge A_j+rp\ge rp$.
Since $r\ge p-e_X+1$ and $3e_X\le p+1$, we obtain
\[
 n\ge rp-1-e_X\ge p^2+p-1-(p+1)e_X
 \ge\frac{2p^2+p-4}{3}\ge\frac{2p^2}{3}.\qedhere
\]
\end{proof}

\Needspace{8\baselineskip}
\subsection{Intersection numbers on the blowup}\label{sec:blowup}

\subsubsection{A recurrence and two inequalities for intersection numbers}

Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Let $f\colon\widetilde X\to X$ be the blowup
along $Z$, with exceptional divisor $E_Z$. Put
$e_Z=c_1(\OO_{\widetilde X}(E_Z))\in H^2(\widetilde X,\ZZ)$.
There is an exact sequence of vector bundles
\begin{equation}\label{blow:quotient}
 0\longrightarrow\OO_{\widetilde X}(E_Z)\longrightarrow
 f^*(\cN_{X/Y}^\vee(k))\longrightarrow \mathcal Q\longrightarrow0,
 \qquad \rk \mathcal Q=r-1.
\end{equation}

\begin{proof}[Proof of \eqref{blow:quotient}]
The image of $s_F^\vee\colon\cN_{X/Y}(-k)\to\OO_X$ is $\mathcal I_{Z/X}$.
On $\widetilde X$ we have the surjections
\[
 f^*(\cN_{X/Y}(-k))\twoheadrightarrow f^*\mathcal I_{Z/X}
 \twoheadrightarrow\mathcal I_{Z/X}\OO_{\widetilde X}
 =\OO_{\widetilde X}(-E_Z).
\]
Dualizing the composite gives \eqref{blow:quotient}.
\end{proof}

\begin{lemma}\label{lem:recurrence}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Put $\lambda_i=d_i-k$ for $j<i\le c$ and
$\lambda=(\lambda_{j+1},\ldots,\lambda_c)$. Define
\[
 b_i=\frac1d\int_{\widetilde X}(-e_Z)^iH^{n-i}\quad(0\le i\le n),
 \qquad
 D_\lambda(y)=\prod_{i>j}(1-\lambda_i y)=\sum_{a=0}^r q_a y^a.
\]
Then $b_0,\ldots,b_n$ are integers and
\[
 b_0=1,\qquad b_i=0\quad(0<i<t_0),\qquad b_{t_0}<0.
\]
There exists a unique sequence of integers $b_{n+1},b_{n+2},\ldots$
such that the product of $D_\lambda(y)$ and the series
$\mathcal B(y)=\sum_{i\ge0}b_i y^i$ is a polynomial of degree less than $r$.
\end{lemma}

\begin{proof}
Since $f$ is birational, $b_0=1$. Write $s(Z,X)_{n-i}\in A_{n-i}(Z)$
for the component of dimension $n-i$ of the Segre class of $Z$ in $X$.
On the Chow groups of $Z$, $H$ acts by intersection with a hyperplane.
By \cite[Corollary~4.2.2]{Fulton} and the projection formula,
\[
 -d b_i=\int_{E_Z}(-e_Z)^{i-1}H^{n-i}
       =\deg\bigl(H^{n-i}\cap s(Z,X)_{n-i}\bigr)
       \qquad(1\le i\le n).
\]

Since $\dim Z=n-t_0$, we have $s(Z,X)_{n-i}=0$ and hence
$b_i=0$ for $0<i<t_0$. For each irreducible component $V$ of $Z$
of dimension $n-t_0$, let $\eta_V$ be its generic point.
By \cite[Example~4.3.4]{Fulton}, the coefficient $\mu_V$ of $[V]$
in $s(Z,X)_{n-t_0}$ is the Hilbert--Samuel multiplicity of
$\mathcal I_{Z/X,\eta_V}$ in $\OO_{X,\eta_V}$.
Since $\mathcal I_{Z/X,\eta_V}$ is
$\mathfrak m_{X,\eta_V}$-primary, we have $\mu_V>0$. Hence
\[
 -d b_{t_0}=\sum_V\mu_V\deg V>0,
\]
where the sum is over the irreducible components of $Z$ of
dimension $n-t_0$. Thus $b_{t_0}<0$.

Denote the fundamental homology classes of $X$ and $\widetilde X$
by $[X]_{\rm hom}$ and $[\widetilde X]_{\rm hom}$, respectively.
For $0\le i<r$ we have $2i\le2c-2\le n-c$, so
$H^{2i}(X,\ZZ)=\ZZ H^i$ by \eqref{eq:cohomology}.
By Poincar\'e duality on $X$, there is an integer $m_i$ such that
\[
 f_*\bigl((-e_Z)^i\cap[\widetilde X]_{\rm hom}\bigr)
 =m_i H^i\cap[X]_{\rm hom}\quad\text{in }H_{2n-2i}(X,\ZZ).
\]
By the projection formula, $d b_i=m_i\int_X H^n=m_i d$.
Thus $b_i=m_i\in\ZZ$ for $0\le i<r$.

By \eqref{eq:normal} and \eqref{blow:quotient}, we have
\[
 c(\mathcal Q)=\frac{\prod_{i>j}(1-\lambda_i H)}{1+e_Z},
 \qquad \sum_{a=0}^r q_a H^a(-e_Z)^{r-a}=c_r(\mathcal Q)=0,
\]
since $\rk\mathcal Q=r-1$. By the definition of $b_i$,
\begin{equation}\label{blow:recurrence}
 \sum_{a=0}^r q_a b_{m-a}
 =\frac1d\int_{\widetilde X}c_r(\mathcal Q)(-e_Z)^{m-r}H^{n-m}
 =0\qquad(r\le m\le n).
\end{equation}
Since $q_0=1$ and $q_a\in\ZZ$ for $1\le a\le r$,
\eqref{blow:recurrence} gives $b_m\in\ZZ$ for $r\le m\le n$
by induction on $m$.

For any extension of $b_0,\ldots,b_n$ to a sequence of integers
$(b_i)_{i\ge0}$, put $\mathcal B(y)=\sum_{i\ge0}b_i y^i$.
For $m\ge r$ we have
\[
 [y^m]\bigl(D_\lambda(y)\mathcal B(y)\bigr)
 =\sum_{a=0}^r q_a b_{m-a}.
\]
By \eqref{blow:recurrence} and $q_0=1$, the product
$D_\lambda(y)\mathcal B(y)$ is a polynomial of degree less than $r$
if and only if
\[
 b_m=-\sum_{a=1}^r q_a b_{m-a}\qquad(m>n).
\]
This recurrence determines a unique integer $b_m$ for each $m>n$.
\end{proof}

Let $\Lambda\subset\CC$ be the set of finite poles of
$(1-\mathcal B(1/z))/z$. For $v\in\Lambda$ let $s(v)$ be the order
of the pole at $z=v$, and put $s(v)=0$ for $v\in\CC\setminus\Lambda$.
Then
\begin{equation}\label{blow:rec}
 \frac{1-\mathcal B(1/z)}z
 =\frac{A(z)}{\prod_{v\in\Lambda}(z-v)^{s(v)}},\qquad
 0\ne A\in\ZZ[z],\qquad \deg A<\sum_{v\in\Lambda}s(v),
\end{equation}
where $A(v)\ne0$ for every $v\in\Lambda$. Moreover,
\[
 \Lambda\subseteq\ZZ_{\ge0},\qquad
 s(v)\le\#\{i:j<i\le c,\ \lambda_i=v\}\quad(v\in\ZZ).
\]

\begin{proof}[Proof of \eqref{blow:rec}]
Since $\lambda_{j+1}=0$, we have $\deg D_\lambda<r$. By
Lemma~\ref{lem:recurrence}, $C_\lambda(y)=D_\lambda(y)(1-\mathcal B(y))$
is a polynomial in $\ZZ[y]$ of degree less than $r$.
Its term of lowest degree is $-b_{t_0}y^{t_0}$. Thus
\[
 \deg\bigl(z^{r-1}C_\lambda(1/z)\bigr)
 =r-1-t_0<r=\deg\prod_{i>j}(z-\lambda_i).
\]
Hence the nonzero rational function
\[
 \frac{1-\mathcal B(1/z)}z
 =\frac{z^{r-1}C_\lambda(1/z)}{\prod_{i>j}(z-\lambda_i)}
\]
vanishes at infinity. Cancelling all common monic linear factors
gives \eqref{blow:rec} with $A(v)\ne0$ for every $v\in\Lambda$.
The reduced denominator divides $\prod_{i>j}(z-\lambda_i)$ in
$\ZZ[z]$. Since $\lambda_i=d_i-k\ge0$ for $i>j$, this proves
the assertions about the poles and their orders.
\end{proof}

For $m\ge0$ let $h_m$ denote the complete homogeneous symmetric
polynomial of degree $m$.

\begin{lemma}\label{lem:mixed-intersections}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$. Put
\[
 \theta_Z=pH-e_Z,\qquad \mathbf v=(\beta_iH)_{i\le j}.
\]
Then for $0\le\ell\le n$ we have
\begin{equation}\label{eq:positive}
 0\le\int_{\widetilde X} h_\ell(\theta_Z,\mathbf v)H^{n-\ell}
 \le d h_\ell(p,\beta_1,\ldots,\beta_j).
\end{equation}
\end{lemma}

\begin{proof}
Dualizing \eqref{blow:quotient} and tensoring with $f^*\OO_X(p)$,
we obtain the exact sequence
\[
 0\longrightarrow\mathcal Q^\vee\otimes f^*\OO_X(p)
 \longrightarrow f^*(\cN_{X/Y}(-1))
 \longrightarrow f^*\OO_X(p)\otimes\OO_{\widetilde X}(-E_Z)
 \longrightarrow0.
\]
By \eqref{eq:normal}, $f^*(\cN_{X/Y}(-1))$ is a subbundle of
$f^*(\cN_X(-1))$. Define the quotient bundle
\[
 \mathcal V=\frac{f^*(\cN_X(-1))}{\mathcal Q^\vee\otimes f^*\OO_X(p)}.
\]
Then $\mathcal V$ fits into the exact sequence
\[
 0\longrightarrow f^*\OO_X(p)\otimes\OO_{\widetilde X}(-E_Z)
 \longrightarrow \mathcal V\longrightarrow
 \bigoplus_{i\le j} f^*\OO_X(\beta_i)\longrightarrow0.
\]
Since $\cN_X(-1)$ is globally generated, so is $\mathcal V$.
The line bundle $f^*\OO_X(p)\otimes\OO_{\widetilde X}(-E_Z)$
has first Chern class $\theta_Z$. Thus
\[
 \rk\mathcal V=j+1,\qquad
 c(\mathcal V)=(1+\theta_Z)\prod_{i\le j}(1+\beta_iH).
\]

Put $\xi=c_1(\OO_{\PP(\mathcal V)}(1))$. Both $\xi$ and $H$
are nef on $\PP(\mathcal V)$. By the projective bundle formula,
\[
 \int_{\widetilde X}h_\ell(\theta_Z,\mathbf v)H^{n-\ell}
 =\int_{\PP(\mathcal V)}\xi^{j+\ell}H^{n-\ell}\ge0.
\]

For $\ell=0$ the integral in \eqref{eq:positive} is $d$.
For $1\le\ell\le n$ we have
\[
 h_\ell(pH,\mathbf v)-h_\ell(\theta_Z,\mathbf v)
 =e_Z\sum_{a=0}^{\ell-1}(pH)^a h_{\ell-1-a}(\theta_Z,\mathbf v).
\]
We denote the restrictions of $\xi$ and $H$ to
$\PP(\mathcal V|_{E_Z})$ by the same letters.
By the projective bundle formula over $E_Z$,
\[
 d h_\ell(p,\beta_1,\ldots,\beta_j)
 -\int_{\widetilde X}h_\ell(\theta_Z,\mathbf v)H^{n-\ell}
 =\sum_{a=0}^{\ell-1}p^a
 \int_{\PP(\mathcal V|_{E_Z})}\xi^{j+\ell-1-a}H^{n-\ell+a}\ge0,
\]
since both restrictions are nef.
\end{proof}

\subsubsection{Shifts by sums of geometric random variables}

For the coefficients $b_i$ of the series $\mathcal B$ in
Lemma~\ref{lem:recurrence}, define
\begin{equation}\label{blow:R}
 R_\ell=1-\sum_{i=0}^\ell\binom{\ell}{i}\frac{b_i}{p^i}
 \quad(\ell\ge0),\qquad R_\ell=0\quad(\ell<0).
\end{equation}
For $1\le i\le j$ put $\alpha_i=\beta_i/p$ and $e_i=p-\beta_i$.
Since $1\le\beta_i<p$ for $i\le j$, we have $0<\alpha_i<1$.
Let $T_1,\ldots,T_j$ be independent geometric random variables with
\[
 \Pr(T_i=b)=(1-\alpha_i)\alpha_i^{b-1}
 \qquad(1\le i\le j,\ b=1,2,\ldots).
\]
Put $T'=\sum_{i=1}^j T_i$. Empty sums are zero and empty
products are one.

\begin{lemma}\label{lem:geometric-shifts}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Then the numbers $R_\ell$ defined by \eqref{blow:R} satisfy
\begin{equation}\label{blow:weighted}
 0\le\sum_{m=0}^\ell h_m(\alpha_1,\ldots,\alpha_j)R_{\ell-m}
 \le\sum_{m=0}^\ell h_m(\alpha_1,\ldots,\alpha_j)
 \qquad(0\le\ell\le n).
\end{equation}
For $\ell\in\ZZ$ put $U_\ell=\mathbb E[R_{\ell-T'}]$ and write
$U=(U_\ell)_{\ell\ge0}$. Then
\begin{equation}\label{blow:grid}
 0\le U_\ell\le\Pr(T'\le\ell)\qquad(0\le\ell\le n+j).
\end{equation}
Let $A$, $\Lambda$ and $s$ be as in \eqref{blow:rec} and put
$z=p(1-y)/y$. The generating function of $U$ is
\begin{equation}\label{eq:shift}
 \sum_{\ell\ge0}U_\ell y^\ell
 =\frac{1-\mathcal B(1/z)}{1-y}\prod_{i\le j}\frac{e_i y}{p-\beta_i y}
 =\frac p y\,
 \frac{A(z)\prod_{i\le j}e_i}
 {\prod_{v\in\Lambda}(z-v)^{s(v)}\prod_{i\le j}(z+e_i)}.
\end{equation}
\end{lemma}

\begin{proof}
For $0\le\ell\le n$, the definition of $b_i$ in
Lemma~\ref{lem:recurrence} and \eqref{blow:R} give
\[
 1-R_\ell=\frac{1}{dp^\ell}\int_{\widetilde X}(pH-e_Z)^\ell H^{n-\ell}
 =\frac{1}{dp^\ell}\int_{\widetilde X}\theta_Z^\ell H^{n-\ell}.
\]
The inequalities in \eqref{blow:weighted} follow from \eqref{eq:positive} and the identities
\[
 \begin{aligned}
 \frac{1}{dp^\ell}\int_{\widetilde X}
 h_\ell(\theta_Z,\mathbf v)H^{n-\ell}
 &=\sum_{m=0}^\ell h_m(\alpha_1,\ldots,\alpha_j)(1-R_{\ell-m}),\\
 \frac{h_\ell(p,\beta_1,\ldots,\beta_j)}{p^\ell}
 &=\sum_{m=0}^\ell h_m(\alpha_1,\ldots,\alpha_j).
 \end{aligned}
\]

For $m\ge0$ we have
\[
 \Pr(T'=j+m)
 =[y^m]\prod_{i=1}^j\frac{1-\alpha_i}{1-\alpha_i y}
 =h_m(\alpha_1,\ldots,\alpha_j)\prod_{i=1}^j(1-\alpha_i).
\]
Since $T'\ge j$ and $R_m=0$ for $m<0$,
$U_\ell=\Pr(T'\le\ell)=0$ for $\ell<j$. For $\ell\ge0$ we have
\[
 U_{\ell+j}=\sum_{m=0}^\ell\Pr(T'=j+m)R_{\ell-m},\qquad
 \Pr(T'\le\ell+j)=\sum_{m=0}^\ell\Pr(T'=j+m).
\]
Hence \eqref{blow:weighted} gives \eqref{blow:grid}.

By \eqref{blow:R} and the binomial series,
\[
 \sum_{\ell\ge0}R_\ell y^\ell
 =\frac{1}{1-y}\left(1-\sum_{i\ge0}b_i
    \left(\frac{y}{p(1-y)}\right)^i\right)
 =\frac{1-\mathcal B(1/z)}{1-y}.
\]
The definition of $U_\ell$ and the independence of $T_1,\ldots,T_j$ give
\[
 \sum_{\ell\ge0}U_\ell y^\ell
 =\mathbb E[y^{T'}]\sum_{\ell\ge0}R_\ell y^\ell,\qquad
 \mathbb E[y^{T'}]=\prod_{i=1}^j\frac{(1-\alpha_i)y}{1-\alpha_i y}.
\]
Since $p-\beta_i y=y(z+e_i)$ and $z/(1-y)=p/y$,
\eqref{blow:rec} gives \eqref{eq:shift}.
\end{proof}

\subsection{Excluding poles in the punctured plane}\label{sec:poles}

\begin{proposition}\label{poles:result}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Let $\mathcal B$ be the series of Lemma~\ref{lem:recurrence}.
Then the rational function $(1-\mathcal B(1/z))/z$ in
\eqref{blow:rec} has no poles in $\CC\setminus\{0\}$. In particular,
$1-\mathcal B(y)$ is a polynomial in $\ZZ[y]$ of degree at most $r-1$.
\end{proposition}

For a polynomial
$\Psi(z)=\sum_{\nu=0}^m c_\nu z^\nu$ we write
\[
 \|\Psi\|_1=\sum_{\nu=0}^m|c_\nu|,\qquad
 \|\Psi\|_\infty=\max_{|z|=1}|\Psi(z)|.
\]
For every nonzero polynomial $\Psi$ we have
\begin{equation}\label{poles:norm}
 \|\Psi\|_1\le\sqrt{\deg\Psi+1}\,\|\Psi\|_\infty.
\end{equation}

\begin{proof}[Proof of \eqref{poles:norm}]
Take $m=\deg\Psi$. The Cauchy--Schwarz inequality and
Parseval's identity give
\[
 \|\Psi\|_1^2\le(m+1)\sum_{\nu=0}^m|c_\nu|^2
 =\frac{m+1}{2\pi}\int_0^{2\pi}|\Psi(e^{\sqrt{-1}\theta})|^2\,d\theta
 \le(m+1)\|\Psi\|_\infty^2.\qedhere
\]
\end{proof}

Let $A$, $\Lambda$ and $s$ be as in \eqref{blow:rec}.
Whenever $\Lambda\setminus\{0\}\ne\varnothing$, we use the
following notation. Put
\[
 v_*=\max\Lambda,\qquad \rho=1+v_*/p,\qquad
 \kappa=\mathbf{1}_{0\notin\Lambda}.
\]
For $v\in\ZZ$ define
\[
 m_v=s(v)-\mathbf{1}_{v=v_*}+\kappa\mathbf{1}_{v=0}
     +\#\{i:1\le i\le j,\ -e_i=v\},\qquad
 \Lambda'=\{v\in\ZZ:m_v>0\}.
\]
Thus $m_{v_*}=s(v_*)-1$ and $m_0=\max\{1,s(0)\}$.
For $v\in\Lambda'$ put
\[
 \tau_v=1+v/p,\qquad \varepsilon_v=\max\{1,-v\},\qquad
 \ell_v=p+v+\mathbf{1}_{v<0}.
\]

\begin{lemma}\label{poles:shift}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Suppose that $\Lambda\setminus\{0\}\ne\varnothing$.
Let $U=(U_\ell)_{\ell\ge0}$ be the sequence of
Lemma~\ref{lem:geometric-shifts} and let $S$
denote the forward shift, $(SU)_\ell=U_{\ell+1}$. Then
\begin{equation}\label{poles:identity}
 \left(\left[\prod_{v\in\Lambda'}(p(S-1)-v)^{m_v}\right]U\right)_\ell
   =v_*^\kappa A(v_*)\rho^\ell\prod_{i=1}^j e_i,\qquad \ell\ge0.
\end{equation}
For each $v\in\Lambda'$ choose a polynomial $C_v\in\RR[z]$
with $C_v(\rho)\ne0$ and put
\[
 \Psi_v(z)=(z-\tau_v)^{m_v}C_v(z),\qquad
 K_v=\left(\frac p{\varepsilon_v}\right)^{m_v}
 \frac{\|\Psi_v\|_1}{|C_v(\rho)|}.
\]
Put $\Psi=\prod_{v\in\Lambda'}\Psi_v$, $m=\deg\Psi$ and $M=n+j-m$.
If $M\ge0$, then
\begin{equation}\label{poles:product}
 2\rho^M\le
 \|\Psi\|_1\prod_{v\in\Lambda'}\frac{(p/\varepsilon_v)^{m_v}}{|C_v(\rho)|}
 \le\prod_{v\in\Lambda'} K_v.
\end{equation}
Moreover, $\sum_{v\in\Lambda'} m_v\le c-1$, $\sum_{v\in\Lambda',\,v<0}m_v=j$ and
\begin{equation}\label{poles:budget}
 \sum_{v\in\Lambda'} m_v\ell_v
 =j+\sum_{v\in\Lambda'} m_v(p+v)
 \le j+n+1+e_X-(p+v_*)<n+j.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Isolating the contribution of the pole at $z=v_*$.}
We first determine how $p(S-1)$ acts on $U$. Write
\[
 G(z)=\frac{A(z)\prod_{i=1}^j e_i}
 {\prod_{v\in\Lambda}(z-v)^{s(v)}\prod_{i=1}^j(z+e_i)}
 =\sum_{i\ge0}a_i z^{-i-1},
\]
where the series is the Laurent expansion at infinity.
By \eqref{eq:shift} in Lemma~\ref{lem:geometric-shifts},
$\sum_{\ell\ge0}U_\ell y^\ell=(p/y)G(z)$ with $z=p(1-y)/y$.
Since $(p/y)z^{-i-1}=p^{-i}y^i(1-y)^{-i-1}$, we have
\[
 U_\ell=\sum_{i=0}^\ell\binom{\ell}{i}p^{-i}a_i,\qquad
 (p(S-1)U)_\ell
 =\sum_{i=0}^\ell\binom{\ell}{i}p^{-i}a_{i+1}
 \qquad(\ell\ge0),
\]
where the second equality follows from Pascal's identity.
For $h\ge0$, applying $p(S-1)$ successively $h$ times replaces
$a_i$ by $a_{i+h}$, the coefficient of $z^{-i-1}$ in $z^hG(z)$.
Thus for every polynomial $P$ we have
\[
 \bigl(P(p(S-1))U\bigr)_\ell
 =\sum_{i=0}^\ell\binom{\ell}{i}p^{-i}
   [z^{-i-1}]\bigl(P(z)G(z)\bigr),
\]
where $[z^{-i-1}]$ denotes the coefficient of $z^{-i-1}$
in the Laurent expansion at infinity.

By the definition of $m_v$, the polynomial
$P(z)=\prod_{v\in\Lambda'}(z-v)^{m_v}$ satisfies
\[
 (z-v_*)P(z)=z^\kappa\prod_{v\in\Lambda}(z-v)^{s(v)}
                         \prod_{i=1}^j(z+e_i).
\]
Since $m_0\ge1$, we have $P(0)=0$, so $P(p(S-1))$ annihilates
constant sequences. The exponent of $z-v_*$ in $P$ is
$s(v_*)-1$, so $P(z)G(z)$ has a simple pole at $z=v_*$. Indeed,
\[
 P(z)G(z)=\frac{z^\kappa A(z)}{z-v_*}\prod_{i=1}^j e_i.
\]
The remainder on dividing $z^\kappa A(z)$ by $z-v_*$ is
$v_*^\kappa A(v_*)$. Hence
\[
 [z^{-i-1}]\bigl(P(z)G(z)\bigr)
 =v_*^{i+\kappa}A(v_*)\prod_{a=1}^j e_a\qquad(i\ge0).
\]
Substituting these coefficients into the formula for
$\bigl(P(p(S-1))U\bigr)_\ell$ and using
$\sum_{i=0}^\ell\binom{\ell}{i}(v_*/p)^i=\rho^\ell$ gives
\eqref{poles:identity}.

\smallskip\noindent\emph{The coefficient norm of $\Psi$.}
Suppose that $M\ge0$. Since $p(S-\tau_v)=p(S-1)-v$
and $C_v(S)$ acts on $(\rho^\ell)_{\ell\ge0}$ by multiplication
by $C_v(\rho)$, \eqref{poles:identity} gives
\[
 (\Psi(S)U)_M
 =v_*^\kappa A(v_*)\rho^M
   \left(\prod_{i=1}^j e_i\right)
   \prod_{v\in\Lambda'}\frac{C_v(\rho)}{p^{m_v}}.
\]
Write $\Psi(z)=\sum_{\nu=0}^m c_\nu z^\nu$.
Since $m_0\ge1$ and $\tau_0=1$, we have $\Psi(1)=0$ and hence
\[
 (\Psi(S)U)_M=\sum_{\nu=0}^m c_\nu(U_{M+\nu}-1/2).
\]
For $0\le\nu\le m$ we have $0\le M\le M+\nu\le M+m=n+j$.
Thus \eqref{blow:grid} gives $|U_{M+\nu}-1/2|\le1/2$ for every
term of the sum, so $|(\Psi(S)U)_M|\le\|\Psi\|_1/2$.
For $v<0$ we have $m_v=\#\{i:1\le i\le j,\ -e_i=v\}$, so
$\prod_{v\in\Lambda'}\varepsilon_v^{m_v}=\prod_{i=1}^j e_i$.
By \eqref{blow:rec}, $A(v_*)$ is a nonzero integer.
Thus $|v_*^\kappa A(v_*)|\ge1$. Taking absolute values in the
formula for $(\Psi(S)U)_M$ and using
$|(\Psi(S)U)_M|\le\|\Psi\|_1/2$ gives the first inequality in
\eqref{poles:product}. The second follows from
$\|\Psi\|_1\le\prod_{v\in\Lambda'}\|\Psi_v\|_1$.

\smallskip\noindent\emph{Counting the factors of $P$.}
For $i\le j$ we have $\beta_i=p-e_i$, and for $i>j$ we have
$\beta_i=p+\lambda_i$. We claim that
\begin{equation*}\label{poles:count}\tag{\ref*{poles:budget}a}
 m_v+\mathbf{1}_{v=v_*}
 \le\#\{i:1\le i\le c,\ \beta_i=p+v\}\qquad(v\in\ZZ).
\end{equation*}
For $v<0$ this is an equality by the definition of $m_v$.
If $v>0$ or if $v=0$ and $s(0)>0$, then
\[
 m_v+\mathbf{1}_{v=v_*}=s(v)\le\#\{i:j<i\le c,\ \lambda_i=v\},
\]
since the denominator in \eqref{blow:rec} divides
$\prod_{i=j+1}^c(z-\lambda_i)$. If $s(0)=0$, then $m_0=1$
and $\beta_{j+1}=p$ since $\lambda_{j+1}=0$.

Summing \eqref{poles:count} over $v\in\ZZ$ gives
$\sum_{v\in\Lambda'}m_v\le c-1$. Summing only over $v<0$, where
equality holds, gives $\sum_{v\in\Lambda',\,v<0}m_v=j$.
Since $\beta_i\ge1$ for every $i$, both sides of \eqref{poles:count}
vanish for $v<1-p$. Multiplying by $p+v$ and summing over the
integers $v\ge1-p$ gives
\[
 \sum_{v\in\Lambda'} m_v(p+v)+(p+v_*)\le\sum_{i=1}^c\beta_i=n+1+e_X
\]
by Proposition~\ref{prop:roots}. This proves \eqref{poles:budget},
since $\ell_v=p+v+\mathbf{1}_{v<0}$, $p\ge e_X+2$ by \eqref{fail}
and $v_*\ge1$.
\end{proof}

\begin{lemma}\label{poles:singleton}
Let $p,v_*,v$ be integers with $p\ge4$, $v_*\ge1$ and
$1-p\le v\le v_*$. Assume that either $v_*\ge2$ or $v\le-2$.
Put
\[
 t=p+v,\quad \tau=t/p,\quad \rho=1+v_*/p,\quad
 \ell_v=t+\mathbf{1}_{v<0},\quad \varepsilon=\max\{1,-v\}.
\]
There exists a polynomial $C\in\RR[z]$ with $C(\rho)\ne0$ such that
$\Psi(z)=(z-\tau)C(z)$ has degree $\ell_v$ and
\[
 K=\frac p\varepsilon\frac{\|\Psi\|_1}{|C(\rho)|}<1,
\]
where $\|\Psi\|_1$ is the sum of the absolute values of the
coefficients of $\Psi$. If $v\le-2$, one can choose $C$ so that
$K\le\exp(-0.1t/p)$.
\end{lemma}

\begin{proof}
Suppose first that $v<v_*$. Take
$\Psi(z)=z^{\ell_v}-\tau^{\ell_v}$ and $C(z)=\Psi(z)/(z-\tau)$.
Since $\rho>\tau>0$, we have
\[
 C(\rho)=\sum_{\nu=0}^{\ell_v-1}\rho^{\ell_v-1-\nu}\tau^\nu>0.
\]
For fixed $p$ and $v$, each summand $\rho^{\ell_v-1-\nu}\tau^\nu$ is
nondecreasing in $v_*$, whereas $\|\Psi\|_1=1+\tau^{\ell_v}$
is independent of $v_*$. Hence $K$ is nonincreasing in $v_*$.
Since $p(\rho-\tau)=v_*-v$, we have
\begin{equation}\label{poles:single}
 K=\frac{v_*-v}{\varepsilon}\frac{1+\tau^{\ell_v}}
                                    {\rho^{\ell_v}-\tau^{\ell_v}}.
\end{equation}

For $v=-b\le-2$ we claim that
\begin{equation}\label{poles:neg}
 K\le \exp(-0.1t/p).
\end{equation}
Since $K$ is nonincreasing in $v_*$, it suffices to prove
\eqref{poles:neg} for $v_*=1$. Here $p=b+t$ and $\tau=t/p$. Put
\[
 \Delta_{b,t}=b-1+\frac{b(t+1)}{2p}-(2b+1)\tau^t.
\]
For $v_*=1$, \eqref{poles:single} and the first three terms of the
binomial expansion of $\rho^{t+1}$ give
\begin{equation*}\label{poles:gap}\tag{\ref*{poles:neg}a}
 \begin{aligned}
 (\rho^{t+1}-\tau^{t+1})(1-K)
 &=\rho^{t+1}-1-1/b-(2+1/b)\tau^{t+1}\\
 &\ge\frac{\tau}b\Delta_{b,t}.
 \end{aligned}
\end{equation*}
For $b\ge3$ we have $\tau^t=(1+b/t)^{-t}\le1/(b+1)$ and
$(t+1)/(2p)\ge1/(b+1)$, so $\Delta_{b,t}\ge b-2\ge b/3$.
For $b=2$ and $t\ge3$ we have
$\Delta_{2,t}\ge1+4/5-5(3/5)^3>2/3$,
since $(1+2/t)^t$ increases with $t$.
In both cases \eqref{poles:gap} and $\rho^{t+1}\le e$ give
$1-K\ge\tau/(3e)>0.1\tau$.
If $b=t=2$, then $\Delta_{2,2}=1/2$ and $\rho^3<2$,
so \eqref{poles:gap} gives $1-K>\tau/8>0.1\tau$.
Thus $K<1-0.1\tau\le e^{-0.1\tau}$, proving \eqref{poles:neg}.

It remains to consider $v\ge-1$, so $v_*\ge2$.
For $v=-1,0$ it suffices to prove $K<1$ for $v_*=2$.
Since $(1+2/p)^p\ge(3/2)^4$ and $(1-1/p)^p\le e^{-1}$,
\eqref{poles:single} gives
\[
 K\le\frac{3(1+e^{-1})}{(3/2)^4-e^{-1}}<1\quad(v=-1),\qquad
 K\le\frac{4}{(3/2)^4-1}<1\quad(v=0).
\]
For $1\le v<v_*$ it suffices to prove $K<1$ for $v_*=v+1$.
At this value $\rho/\tau=1+1/t$.
For $v\ge1$ we have $t\log\tau=t\log(1+v/p)\ge v$.
Since $\tau^t\ge e^v$ and $t\ge5$, \eqref{poles:single} gives
$K\le(1+e^{-1})/((6/5)^5-1)<1$.

Finally, if $v=v_*$, then $\tau=\rho$. Put $a=\lceil11t/20\rceil$
and $x=a/t$. Since $t\ge6$, we have $11/20\le x\le3/4$.
Take $\Psi(z)=z^{t-a}(z^a-\tau^a)$ and $C(z)=\Psi(z)/(z-\tau)$.
Then $C(\rho)=\Psi'(\rho)=a\tau^{t-1}>0$. Since $\tau^t\ge e^v\ge e^2$,
\[
 K=\frac{\tau^{-t}+\tau^{a-t}}x
 \le\frac{e^{-2}+e^{2(x-1)}}x<1.
\]
Indeed, the function $e^{-2}+e^{2(x-1)}-x$ is convex and negative
at both endpoints of $[11/20,3/4]$.
\end{proof}

When $v_*=1$, Lemma~\ref{poles:singleton} leaves the values
$v=-1,0,1$ to be treated.

\begin{lemma}\label{poles:blocks}
Let $p\ge4$ and $m\ge1$ be integers and let $v\in\{-1,0,1\}$.
Put $\rho=1+1/p$, $\tau=1+v/p$ and
\[
 \eta_p=\min\{1/75,(p+1)/30000\},\qquad
 \gamma_p=\min\{0.09,(p+1)/2500\}.
\]
Define $L$ by
\[
 \begin{array}{c|ccc}
       & v=-1 & v=0 & v=1\\ \hline
 p=4   & 4 & 4.05 & 4.55\\
 p\ge5 & p(1-\eta_p) & p(1-\eta_p) & p+1
 \end{array}.
\]
There exists a polynomial $C\in\RR[z]$ with $C(\rho)\ne0$ such that
$\Psi(z)=(z-\tau)^m C(z)$ has degree at most $Lm$ and satisfies
\begin{equation}\label{poles:jacobi}
 p^m\frac{\|\Psi\|_\infty}{|C(\rho)|}\le 8\sqrt m\, e^{-\gamma_p m},
 \qquad \|\Psi\|_\infty=\max_{|z|=1}|\Psi(z)|.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Jacobi polynomials and the norm of $\Psi$ on the unit circle.}
Put $x=(L-1)/2$, $h=\lfloor mx\rfloor$ and $\vartheta=x(x+1)$.
Consider the shifted Jacobi polynomial
\[
 J(s)=P_h^{(m,0)}(1-2s)
 =\frac{s^{-m}}{h!}\frac{d^h}{ds^h}\big(s^{m+h}(1-s)^h\big).
\]
Write $0<s_1<\cdots<s_h<1$ for its zeros. We shall use the inequality
\begin{equation}\label{poles:circle}
 |s^{m/2}J(s)|\le1\qquad(0\le s\le1).
\end{equation}
Let $X_1,X_2$ be the coordinates on $\CC^2$. For $0\le s\le1$ put
$a=\sqrt s$ and $b=\sqrt{1-s}$. Let $\chi(s)$ be the coefficient
of $X_1^{h+m}X_2^h$ in
\[
 (aX_1+bX_2)^{h+m}(-bX_1+aX_2)^h.
\]
Expanding both factors and applying the product rule in the formula
for $J$ gives $\chi(s)=(-1)^h s^{m/2}J(s)$.
The substitution $(X_1,X_2)\mapsto(aX_1+bX_2,-bX_1+aX_2)$
preserves the $L^2$ norm on the unit sphere in $\CC^2$.
Since distinct monomials are orthogonal,
\[
 |\chi(s)|\,\|X_1^{h+m}X_2^h\|_{L^2}
 \le\|(aX_1+bX_2)^{h+m}(-bX_1+aX_2)^h\|_{L^2}
 =\|X_1^{h+m}X_2^h\|_{L^2}.
\]
Thus $|\chi(s)|\le1$, which proves \eqref{poles:circle}.

Define
\[
 s(z)=\frac{(1-\tau z)(1-\tau z^{-1})}{(1+\tau)^2},\qquad
 C(z)=z^hJ(s(z)),\qquad \Psi(z)=(z-\tau)^m C(z).
\]
Then $\deg C\le2h$ and $\deg\Psi\le m+2h\le Lm$.
On $|z|=1$ we have $s(z)=|z-\tau|^2/(1+\tau)^2$, so
$\|\Psi\|_\infty\le(1+\tau)^m$ by \eqref{poles:circle}.

\smallskip\noindent\emph{The value of $C$ at $\rho$.}
Put $s_*=s(\rho)$.
We estimate $J(s_*)$ in terms of $J(0)$. For $v=1$ we have $s_*=0$.
For the other two values of $v$ put
\[
 \mathcal R(s)=-J'(s)/J(s)=\sum_{i=1}^h(s_i-s)^{-1},\qquad
 \mathcal R(0)=\frac{h(h+m+1)}{m+1}\le m\vartheta.
\]
The Jacobi differential equation gives
\begin{equation}\label{poles:riccati}
 s(1-s)(\mathcal R^2-\mathcal R')-\big(m+1-(m+2)s\big)\mathcal R+h(h+m+1)=0.
\end{equation}

For $v=-1$ we have
$s_*=2/((p+1)(2p-1)^2)<1/100$ and $s_*\vartheta\le(p-1)/(2(2p-1)^2)<1/(8p)\le1/32$.
For $0\le s<s_1$ we have $\mathcal R'(s)>0$.
If $\mathcal R(s)=3\mathcal R(0)/2$ for some
$s\in[0,s_*]\cap[0,s_1)$, the left-hand side of
\eqref{poles:riccati}, divided by $(m+1)\mathcal R(0)$, would be at most
\[
 \frac{9}{4\cdot32}-\frac32(1-2/100)+1<0.
\]
Since $\mathcal R(s)$ tends to $+\infty$ as $s$ tends to $s_1$
from the left, we have $s_*<s_1$. Hence
\begin{equation}\label{poles:log-negative}
 \log\frac{J(0)}{J(s_*)}=\int_0^{s_*}\mathcal R(s)\,ds
 \le3ms_*\vartheta/2\le3m/(16p).
\end{equation}

For $v=0$ put $y=-s_*=1/(4p(p+1))$.
Differentiating \eqref{poles:riccati} at zero gives
$\mathcal R'(0)=\mathcal R(0)+\mathcal R(0)^2/(m+2)$. Thus
\begin{equation}\label{poles:log-zero}
 \begin{aligned}
 \log\frac{J(-y)}{J(0)}
 &=\sum_{i=1}^h\log(1+y/s_i)\ge y\mathcal R(0)-\tfrac12y^2\mathcal R'(0)\\
 &\ge my\vartheta\big(1-y(1+\vartheta)/2\big)-1/8\ge 0.0465m-1/8.
 \end{aligned}
\end{equation}
Here $\mathcal R(0)\ge(m-1)\vartheta-(2x+1)$ since $h\ge mx-1$. The inequalities
\[
 0.048\le y\vartheta,\qquad y(1+\vartheta)\le1/16,\qquad
 y(\vartheta+2x+1)\le1/8
\]
follow from $\vartheta=(L^2-1)/4$ with $L=4.05$ for $p=4$ and
$74p/75\le L\le p$ for $p\ge5$.

\smallskip\noindent\emph{The exponent in \eqref{poles:jacobi}.}
We have proved that $C(\rho)=\rho^h J(s_*)\ne0$. For $t>0$ put
\[
 \Phi(t)=\log(2p+v)-t\log\rho-(t+1)\log(t+1)+t\log t.
\]
Since the logarithm is increasing and concave,
\begin{equation}\label{poles:log-J}
 \log J(0)=\log\binom{m+h}m
 \ge\int_h^{m+h}\log t\,dt-\int_1^m\log t\,dt-\tfrac12\log m.
\end{equation}
For $t\ge h/m\ge1$ we have
$0<-\Phi'(t)=\log(\rho(1+1/t))\le\log(5/2)$.
Using \eqref{poles:log-J}, $\|\Psi\|_\infty\le(1+\tau)^m$,
$-\Phi'(t)\le\log(5/2)$ for $t\ge h/m$ and $0\le mx-h<1$,
we obtain
\[
 p^m\frac{\|\Psi\|_\infty}{|C(\rho)|}
 \le e\sqrt m\,e^{m\Phi(h/m)}\frac{J(0)}{|J(s_*)|}
 \le\tfrac52e\sqrt m\,e^{m\Phi(x)}\frac{J(0)}{|J(s_*)|}.
\]
For $v=-1$ we use \eqref{poles:log-negative}. For $v=0$ we have
$\log(J(0)/|J(s_*)|)\le-0.0465m+1/8$ by \eqref{poles:log-zero},
and for $v=1$ we have $J(0)/|J(s_*)|=1$ since $s_*=0$.
As $5e^{9/8}/2<8$, \eqref{poles:jacobi} follows if we show that
\begin{equation}\label{poles:exponent}
 \Phi(x)+\begin{cases}
  3/(16p)&v=-1,\\
  -0.0465&v=0,\\
  0&v=1
 \end{cases}
 \le-\gamma_p.
\end{equation}
For $p=4$, direct substitution gives
\[
 \Phi(x)\le
 \begin{cases}
 -0.07&v=-1,\\
  0.044&v=0,\\
 -0.01&v=1.
 \end{cases}
\]
Thus for $v=-1,0,1$ the left-hand side of \eqref{poles:exponent}
is at most $-0.023125$, $-0.0025$ and $-0.01$, respectively.
Each of these numbers is less than $-\gamma_4=-0.002$.

For $p\ge5$ put $x_*=(p-1+v_+)/2$. Using
$\log(1+w)\ge2w/(2+w)$ for $w\ge0$, we obtain
\[
 \Phi(x_*)\le\log4-1-\begin{cases}
 (p+1)/(2p+1)-1/p-v/(2p)&v=-1,0,\\
 p/(2p+1)&v=1.
 \end{cases}
\]
For $v=1$ we also used $\log((2p+1)/(2p+4))\le-1/(p+1)$.
Thus $\Phi(x_*)\le\log4-3/2+(0.78-0.5|v|)/p$.
If $v=1$, then $x=x_*$. If $v\le0$, then $x_*-x=p\eta_p/2$, so
\[
 0\le\Phi(x)-\Phi(x_*)\le
 \frac{p\eta_p}2\left(\frac1p+\frac{2}{p(1-\eta_p)-1}\right)
 \le\begin{cases}
 1.8\eta_p &5\le p\le224,\\
 1.53\eta_p &p\ge225.
 \end{cases}
\]
To prove \eqref{poles:exponent} it therefore suffices to check
\[
 \max\{0.47/p,0.78/p-0.0465\}+
 \begin{cases}0.00046(p+1)&5\le p\le224,\\
 0.1104&p\ge225
 \end{cases}
 <3/2-\log4.
\]
The left-hand side is convex on $[5,224]$ and decreasing on
$[225,\infty)$. At $p=5,224,225$ it is at most $0.11226$,
$0.105599$ and $0.112489$, respectively. Each of these numbers
is less than $0.1137<3/2-\log4$.
\end{proof}

\begin{lemma}\label{poles:estimates}
Let $n,p,j$ be integers with
$p\ge4$, $n\ge\max\{10^5,2p^2/3\}$ and $0\le j<n$.
Put $D_p=n/(p+1)$ and $\gamma_p=\min\{0.09,(p+1)/2500\}$.
Then
\begin{equation}\label{poles:dimensions}
 250\le0.8\sqrt n\le D_p\le n/5,\qquad \sqrt{n+j+1}\le2D_p,
\end{equation}
and
\begin{equation}\label{poles:margin}
 256D_p^3 e^{-\gamma_p D_p}<1.
\end{equation}
\end{lemma}

\begin{proof}
Since $p\le\sqrt{3n/2}$ and $n\ge10^5$, we have
$p+1\le(\sqrt{3/2}+1/\sqrt{10^5})\sqrt n<1.25\sqrt n$.
Thus $D_p\ge0.8\sqrt n\ge250$. Since $p\ge4$, we have
$D_p\le n/5$. Since $j<n$, we also have
$\sqrt{n+j+1}\le\sqrt{2n}\le2D_p$.

Since $\gamma_p D_p=\min\{0.09D_p,n/2500\}$, we have
\[
 256D_p^3 e^{-\gamma_p D_p}
 \le\max\{256D_p^3e^{-0.09D_p},\,256(n/5)^3e^{-n/2500}\}.
\]
The first term decreases for $D_p\ge250$ and is less than $0.677$
at $D_p=250$. The second decreases for $n\ge10^5$ and is less
than $0.009$ at $n=10^5$. This proves \eqref{poles:margin}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{poles:result}]
Suppose that the rational function in \eqref{blow:rec} has a pole
at some point of $\CC\setminus\{0\}$. Since $\Lambda\subseteq\ZZ_{\ge0}$,
we have $v_*=\max\Lambda\ge1$. Use the notation of Lemma~\ref{poles:shift}
and put $D_p=n/(p+1)$ and
$\gamma_p=\min\{0.09,(p+1)/2500\}$.
By \eqref{hyp:geometry}, \eqref{fail} and \eqref{fail:size}, we have
\[
 p\ge4,\qquad n\ge\max\{10^5,2p^2/3\},\qquad 0\le j<c\le n/4.1.
\]
Thus Lemma~\ref{poles:estimates} applies. Since $1\le\beta_i<p$
for $i\le j$, every $v\in\Lambda'$ satisfies $1-p\le v\le v_*$.

For each $v\in\Lambda'$ such that $v_*\ge2$ or $v\le-2$, choose
$\widetilde C_v$ and $\widetilde\Psi_v(z)=(z-\tau_v)\widetilde C_v(z)$
as in Lemma~\ref{poles:singleton}. Set
\[
 C_v=\widetilde C_v^{\,m_v},\qquad
 \Psi_v=\widetilde\Psi_v^{\,m_v}=(z-\tau_v)^{m_v}C_v.
\]
Then $C_v(\rho)\ne0$ and $\deg\Psi_v=m_v\ell_v$.
Applying the triangle inequality to each coefficient of
$\widetilde\Psi_v^{\,m_v}$ and summing gives
$\|\Psi_v\|_1\le\|\widetilde\Psi_v\|_1^{m_v}$.
Hence, by Lemma~\ref{poles:singleton},
\[
 K_v=\left(\frac p{\varepsilon_v}\right)^{m_v}
 \frac{\|\Psi_v\|_1}{|C_v(\rho)|}\le
 \left(\frac p{\varepsilon_v}
 \frac{\|\widetilde\Psi_v\|_1}{|\widetilde C_v(\rho)|}\right)^{m_v}<1.
\]
For $v\in\Lambda'$ with $v\le-2$, \eqref{poles:neg} further gives
$K_v\le\exp(-0.1m_v(p+v)/p)$.

\smallskip\noindent\emph{The case $v_*\ge2$.}
Lemma~\ref{poles:singleton} applies to every $v\in\Lambda'$ in this case.
By \eqref{poles:budget}, $\deg\Psi=\sum_{v\in\Lambda'} m_v\ell_v<n+j$,
so $M>0$. Since $0\in\Lambda'$, \eqref{poles:product} gives
$2\le2\rho^M\le\prod_{v\in\Lambda'} K_v<1$, a contradiction.

\smallskip\noindent\emph{The case $v_*=1$.}
For each $v\in\Lambda'\cap\{-1,0,1\}$ choose $C_v$ and $\Psi_v$
by Lemma~\ref{poles:blocks} with $m=m_v$.
For $p\ge5$ we have $\deg\Psi_v\le m_v\ell_v$ for every
$v\in\Lambda'$, so \eqref{poles:budget} gives $M\ge0$.
For $p=4$ we have
\[
 \deg\Psi_v\le\frac{m_v}2(\ell_v+4.1).
\]
Indeed, for $v=0$ and $v=1$ the right-hand side equals $4.05m_v$
and $4.55m_v$, respectively, as in Lemma~\ref{poles:blocks}.
For $v\in\Lambda'$ with $v<0$ we have $\deg\Psi_v\le m_v\ell_v$ and $\ell_v\le4$.
Since $\sum_{v\in\Lambda'} m_v\le c-1$ by Lemma~\ref{poles:shift}, we obtain
\[
 \sum_{v\in\Lambda'}\deg\Psi_v
 \le\tfrac12\big(n+j+4.1(c-1)\big)\le n+j
\]
from \eqref{poles:budget} and $4.1c\le n$ in \eqref{eq:bounds}.
Thus $M\ge0$ also for $p=4$.

For $v\in\Lambda'$ with $v\ge-1$ we have $p+v\ge p-1$, so \eqref{poles:budget}
gives $m_v\le n/(p-1)\le2D_p$.
Applying \eqref{poles:norm} to
$\prod_{v\in\Lambda',\,v\ge-1}\Psi_v$ gives
\[
 \|\Psi\|_1
 \le\sqrt{n+j+1}\,
 \prod_{\substack{v\in\Lambda'\\v\le-2}}\|\Psi_v\|_1
 \prod_{\substack{v\in\Lambda'\\v\ge-1}}\|\Psi_v\|_\infty.
\]
For $v\in\Lambda'\cap\{-1,0,1\}$ we have $\varepsilon_v=1$, and
\eqref{poles:jacobi} gives
\[
 p^{m_v}\frac{\|\Psi_v\|_\infty}{|C_v(\rho)|}
 \le 8\sqrt{m_v}\,e^{-\gamma_p m_v}
 \le 8\sqrt{2D_p}\,e^{-\gamma_p m_v}.
\]
There are at most three such values of $v$, and
$\sqrt{n+j+1}\le2D_p$ by \eqref{poles:dimensions}.
Applying \eqref{poles:neg} to the factors with $v\le-2$,
we obtain from the first inequality in \eqref{poles:product}
\begin{equation}\label{poles:exp-product}
 2\le 2D_p(8\sqrt{2D_p})^3
 \exp\left(-M\log\rho-\frac{0.1}p\sum_{\substack{v\in\Lambda'\\v\le-2}}m_v(p+v)
                  -\gamma_p\sum_{\substack{v\in\Lambda'\\v\ge-1}}m_v\right).
\end{equation}
For $v\in\Lambda'$ with $v\le-2$ we have $\deg\Psi_v=m_v(p+v+1)$, while for $v\in\Lambda'$ with $v\ge-1$
we have $\deg\Psi_v\le m_v(p+1)$. Since
$\sum_{v\in\Lambda',\,v\le-2}m_v\le\sum_{v\in\Lambda',\,v<0}m_v=j$, subtracting $j$ from
$n+j=M+\sum_{v\in\Lambda'}\deg\Psi_v$ gives
\begin{equation}\label{poles:degree-sum}
 n\le M+\sum_{\substack{v\in\Lambda'\\v\le-2}}m_v(p+v)+\sum_{\substack{v\in\Lambda'\\v\ge-1}}m_v(p+1).
\end{equation}
Since $\log\rho\ge1/(p+1)$ and $\gamma_p\le0.09$,
\eqref{poles:degree-sum} shows that the exponent in
\eqref{poles:exp-product} is at most $-\gamma_p D_p$. Since
$D_p\ge250>128$, we have $2D_p(8\sqrt{2D_p})^3\le256D_p^3$.
Thus
\[
 2\le 2D_p(8\sqrt{2D_p})^3 e^{-\gamma_p D_p}
 \le256D_p^3 e^{-\gamma_p D_p}<1
\]
by \eqref{poles:dimensions} and \eqref{poles:margin}, a contradiction.

We have proved that $\Lambda\subseteq\{0\}$. Thus \eqref{blow:rec}
gives $0\le\deg A<s(0)$. The denominator in \eqref{blow:rec}
divides $\prod_{i=j+1}^c(z-\lambda_i)$, so
$s(0)\le\#\{i:j<i\le c,\ \lambda_i=0\}\le r$.
Substituting $z=1/y$ in \eqref{blow:rec} gives
\[
 1-\mathcal B(y)=y^{s(0)-1}A(1/y).
\]
Since $A\in\ZZ[z]$ and $\deg A<s(0)$, the right-hand side is
a polynomial in $\ZZ[y]$ of degree at most $s(0)-1\le r-1$.
\end{proof}

\subsection{Weighted moments of the shifted sequence}\label{sec:grid}

We return to Proposition~\ref{prop:independence}.
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
By Proposition~\ref{poles:result},
the series $\mathcal B$ of Lemma~\ref{lem:recurrence} is a polynomial
of degree less than $r$. We shall prove that $\mathcal B=1$,
contrary to $b_{t_0}<0$ in Lemma~\ref{lem:recurrence}.

Put $D_p=n/(p+1)$ and
\[
 a=\left\lceil\frac{A_j}{p-1}\right\rceil,\quad r'=r+a,\quad
 n'=n+a,\quad \alpha=1-\frac1p,\quad q=\frac p{p+1},\quad \rho=q^{-1}.
\]
Let $R_\ell$ be as in \eqref{blow:R}.
Let $\widetilde T_1,\ldots,\widetilde T_a$ be independent geometric
random variables with
\[
 \Pr(\widetilde T_i=b)=(1-\alpha)\alpha^{b-1}
 \qquad(1\le i\le a,\ b=1,2,\ldots).
\]
Put $T=\sum_{i=1}^a\widetilde T_i$, so that $T=0$ if $a=0$.
For each integer $\ell\ge0$ put
\[
 f(\ell)=\mathbb E[R_{\ell-T}],\qquad w(\ell)=\Pr(T\le\ell).
\]

\begin{lemma}\label{mom:coupling}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Then $a\le j$, $r'\le c$ and
\begin{equation}\label{mom:dimensions}
 pr'-(p-1+e_X)\le n'\le(p+1)r',\qquad n'\ge4.1r'+a.
\end{equation}
The functions $f$ and $w$ satisfy
\begin{equation}\label{mom:grid}
 0\le f(\ell)\le w(\ell)\le1\qquad(0\le\ell\le n').
\end{equation}
\end{lemma}

\begin{proof}
\emph{The inequalities for $a$, $r'$ and $n'$.}
Since $A_j\le j(p-1)$, we have $a\le j$ and $r'=r+a\le c$.
By the definition of $a$, $(p-1)a-(p-2)\le A_j\le(p-1)a$. Since $\beta_i\ge p$
for $i>j$, Proposition~\ref{prop:roots} gives
\[
 n'\ge A_j+pr-1-e_X+a\ge pr'-(p-1+e_X).
\]
On the other hand, \eqref{fail} gives
\[
 n'\le A_j+(r-1)p+r-2+a\le(p+1)r'.
\]
Finally, $n'=n+a\ge4.1c+a\ge4.1r'+a$ by \eqref{eq:bounds}.

\smallskip\noindent\emph{Coupling the two shifts.}
Let $T'$ be the sum of geometric random variables used in
Lemma~\ref{lem:geometric-shifts}. Consider the ratio of the
probability generating functions of
$T-a$ and $T'-j$,
\[
 \Omega(y)=\frac{\mathbb E[y^{T-a}]}{\mathbb E[y^{T'-j}]}
 =\left(\frac{1-\alpha}{1-\alpha y}\right)^a
   \prod_{i=1}^j\frac{1-\alpha_i y}{1-\alpha_i}.
\]
Since $\alpha_i\le\alpha$ for $i\le j$ and $A_j\le(p-1)a$, we have
\[
 \sum_{i=1}^j\alpha_i^m
 \le\alpha^{m-1}\sum_{i=1}^j\alpha_i
 =\alpha^{m-1}\frac{A_j}{p}\le a\alpha^m
 \qquad(m\ge1).
\]
For $|y|<1/\alpha$ we have
\[
 \Omega(y)=\Omega(0)\exp\left(
 \sum_{m\ge1}\frac{a\alpha^m-\sum_{i=1}^j\alpha_i^m}{m}y^m
 \right).
\]
Since $\Omega(0)>0$ and the Taylor coefficients of $\exp$ at zero
are positive, all Taylor coefficients of $\Omega$ at zero are
nonnegative. Their sum is $\Omega(1)=1$.

Choose a random variable $V$ independent of $T'$ with
$\Pr(V=m)=[y^m]\Omega(y)$ for $m\ge0$. Then
\begin{equation}\label{mom:convolution}
 T-a\overset{\mathrm d}{=}T'-j+V.
\end{equation}
If $j=0$, then $a=0$, $\Omega=1$ and $V=0$ almost surely.
By \eqref{mom:convolution} and the independence of $T'$ and $V$,
\[
 f(\ell)=\mathbb E[R_{\ell+j-a-T'-V}]
        =\mathbb E[U_{\ell+j-a-V}].
\]
Fix $0\le\ell\le n'$. For each possible value $b$ of $V$,
put $m=\ell+j-a-b$. Then $m\le n+j$. If $m<0$, we have
$R_{m-T'}=0$ by \eqref{blow:R}, so $U_m=\Pr(T'\le m)=0$.
If $0\le m\le n+j$, then $0\le U_m\le\Pr(T'\le m)$ by
\eqref{blow:grid}. Conditioning on $V$ and using
\eqref{mom:convolution}, we obtain
\[
 0\le f(\ell)
 \le\mathbb E\bigl[\Pr(T'+V\le\ell+j-a\mid V)\bigr]
 =\Pr(T'+V\le\ell+j-a)=w(\ell)\le1.\qedhere
\]
\end{proof}

Let $L$ be a geometric random variable independent of $T$ with
$\Pr(L=\ell)=(1-q)q^\ell$ for $\ell=0,1,\ldots$. For a sequence $g$ of at most
polynomial growth put
\[
 J_i(g)=\frac{\mathbb E[L^i g(L)]}{i!(p+1)^i}\qquad(i\ge0).
\]
For each integer $m\ge0$, let $\mathcal P_m$ denote the space of
real polynomials of degree less than $m$, with $\mathcal P_0=\{0\}$.
Put $\mathcal E=\mathcal P_{r+1}+\alpha^x\mathcal P_{a+1}$,
where $\alpha^x\mathcal P_m$ consists of the functions
$x\mapsto\alpha^x u(x)$ with $u\in\mathcal P_m$.

\begin{lemma}\label{mom:taylor}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Let $\mathcal B$ be the series of Lemma~\ref{lem:recurrence}.
Take $(g,Q)$ to be either $(f,1-\mathcal B)$ or $(w-f,\mathcal B)$.
Then $Q\in\ZZ[y]$, $\deg Q<r$ and $0\le g(\ell)\le1$ for
$0\le\ell\le n'$. Moreover,
\begin{equation}\label{mom:series}
 \sum_{\ell\ge0}g(\ell)y^\ell=
 \frac1{1-y}\left(\frac y{p-(p-1)y}\right)^a
 Q\left(\frac y{p(1-y)}\right)\qquad(|y|<1).
\end{equation}
For each integer $h\ge0$ such that $(y-1)^h$ divides $Q(y)$, we have
\begin{equation}\label{mom:integer}
 J_i(g)=0\quad(0\le i<h),\qquad
 J_h(g)=2^{-a}\frac{Q^{(h)}(1)}{h!}\in 2^{-a}\ZZ.
\end{equation}
In particular, if $Q\ne0$ and $h=\operatorname{ord}_{y=1}Q$, then
$|J_h(g)|\ge2^{-a}$.
The sequence $g$ extends to a function in
$\mathcal P_r+\alpha^x\mathcal P_a$ on $\RR$. In particular,
both $g$ and $xg$ belong to $\mathcal E$.
\end{lemma}

\begin{proof}
\emph{The generating function of $g$.}
Proposition~\ref{poles:result} gives $Q\in\ZZ[y]$ and $\deg Q<r$.
For either choice of $g$, \eqref{mom:grid} gives
$0\le g(\ell)\le1$ for $0\le\ell\le n'$.
By \eqref{blow:R}, $R_\ell$ agrees with a polynomial in $\ell$
for $\ell\ge0$. Since $R_\ell=0$ for $\ell<0$, both $f$ and $w-f$
have at most polynomial growth.
For $|y|<1$ we have
\[
 \sum_{\ell\ge0}f(\ell)y^\ell
 =\mathbb E[y^T]\sum_{\ell\ge0}R_\ell y^\ell,\qquad
 \sum_{\ell\ge0}w(\ell)y^\ell=\frac{\mathbb E[y^T]}{1-y}.
\]
By \eqref{blow:R} and the binomial series,
\[
 \sum_{\ell\ge0}R_\ell y^\ell
 =\frac{1}{1-y}\left(1-\mathcal B\left(\frac{y}{p(1-y)}\right)\right).
\]
Since $\mathbb E[y^T]=\bigl(y/(p-(p-1)y)\bigr)^a$,
these identities give \eqref{mom:series} in both cases.

\smallskip\noindent\emph{Weighted moments of $g$ and Taylor coefficients of $Q$ at $1$.}
For $|z|<\rho$ we have
\[
 \mathbb E[z^{L+1}]=\frac{qz}{p(1-qz)},\qquad
 \mathbb E[z^L\mathbf{1}_{\{L\ge T\}}]
 =\frac{1-q}{1-qz}\mathbb E[(qz)^T].
\]
Thus, by \eqref{mom:series} with $y=qz$,
\[
 \mathbb E[z^L g(L)]
 =(1-q)\sum_{\ell\ge0}g(\ell)(qz)^\ell
 =\mathbb E[z^L\mathbf{1}_{\{L\ge T\}}]\,
 Q\bigl(\mathbb E[z^{L+1}]\bigr).
\]
We also have
\[
 \Pr(L\ge T)=\mathbb E[q^T]
 =\left(\frac q{p-(p-1)q}\right)^a=2^{-a},\qquad
 \mathbb E[L+1]=\frac1{1-q}=p+1.
\]

Let $h\ge0$ be an integer such that $(y-1)^h$ divides $Q(y)$.
For $z=e^t$ we have, as $t\to0$,
\begin{align*}
 \sum_{i\ge0}(p+1)^i J_i(g)t^i
 &=\mathbb E[e^{tL}g(L)]\\
 &=\bigl(2^{-a}+O(t)\bigr)
   Q\bigl(1+(p+1)t+O(t^2)\bigr)\\
 &=2^{-a}\frac{Q^{(h)}(1)}{h!}(p+1)^ht^h+O(t^{h+1}).
\end{align*}
Comparing the coefficients of $t^i$ for $0\le i\le h$ gives
\eqref{mom:integer}, since $Q^{(h)}(1)/h!=[x^h]Q(1+x)\in\ZZ$.
When $Q\ne0$ and $h=\operatorname{ord}_{y=1}Q$, this integer
is nonzero, so $|J_h(g)|\ge2^{-a}$.

\smallskip\noindent\emph{Extension of $g$ to the real line.}
Since $\deg Q<r$, \eqref{mom:series} gives
\[
 (1-y)^r(1-\alpha y)^a\sum_{\ell\ge0}g(\ell)y^\ell
 =\left(\frac yp\right)^a(1-y)^{r-1}
 Q\left(\frac y{p(1-y)}\right)\in\mathcal P_{r+a}.
\]
Thus the rational function in \eqref{mom:series} vanishes at infinity.
Its partial fraction decomposition is a linear combination of
$(1-y)^{-i}$ for $1\le i\le r$ and $(1-\alpha y)^{-i}$
for $1\le i\le a$. The second family is empty if $a=0$.
Since
\[
 [y^\ell](1-\xi y)^{-i}=\binom{\ell+i-1}{i-1}\xi^\ell,
\]
the coefficients extend to a function of $x$ in
$\mathcal P_r+\alpha^x\mathcal P_a$. Multiplication by $x$ raises
each polynomial degree by at most one, so $g,xg\in\mathcal E$.
\end{proof}

\begin{lemma}\label{mom:test}
Let $p,r,a,n'$ be integers with $p\ge4$, $r\ge1$, $a\ge0$ and
$n'\ge0$. Put $\alpha=1-1/p$, $q=p/(p+1)$ and $\rho=q^{-1}$.
Let $\mathcal E=\mathcal P_{r+1}+\alpha^x\mathcal P_{a+1}$, where
$\mathcal P_m$ is the space of real polynomials of degree less than $m$.
Let $P\in\RR[z]$ satisfy
\[
 \deg P\le n',\qquad (z-1)^{r+1}(z-\alpha)^{a+1}\mid P(z),\qquad
 P(\rho)\ne0.
\]
For each integer $0\le s\le r-1$ there is a monic polynomial
$W\in\RR[x]$ of degree $s$ such that $W$ has constant nonzero
sign on $[0,n']$ and, for every $v\in\mathcal E$,
\begin{equation}\label{mom:tail}
 \frac{\bigl|\mathbb E[W(L)v(L)\mathbf{1}_{\{L>n'\}}]\bigr|}
      {s!(p+1)^s}
 \le q^s\frac{\|P\|_1}{|P(\rho)|}
         \max_{0\le i\le n',\ i\in\ZZ}|v(i)|,
\end{equation}
where $\Pr(L=\ell)=(1-q)q^\ell$ for $\ell=0,1,\ldots$ and
$\|P\|_1$ is the sum of the absolute values of the coefficients of $P$.
\end{lemma}

\begin{proof}
\emph{Real zeros of nonzero functions in $\mathcal E$.}
Put $r'=r+a$.
For $v(x)=v_1(x)+\alpha^x v_2(x)$ with
$v_1\in\mathcal P_{r+1}$ and $v_2\in\mathcal P_{a+1}$ we have
\[
 \alpha^{-x}v^{(r+1)}(x)=
 \left(\frac{d}{dx}+\log\alpha\right)^{r+1}v_2(x).
\]
Since $\log\alpha\ne0$, the operator $d/dx+\log\alpha$ preserves
the degree of every nonzero polynomial. Thus if $v_2\ne0$, the
polynomial $\alpha^{-x}v^{(r+1)}(x)$ has degree $\deg v_2\le a$.
Hence
\[
 \mathcal P_{r+1}\cap\alpha^x\mathcal P_{a+1}=\{0\},\qquad
 \dim\mathcal E=(r+1)+(a+1)=r'+2.
\]
Every nonzero $v\in\mathcal E$ has at most $r'+1$ real zeros,
counted with multiplicity. Indeed, if $v_2\ne0$ and $v$ had $r'+2$
zeros, Rolle's theorem would give at least $a+1$ zeros of
$v^{(r+1)}$, counted with multiplicity. This is impossible since
$\alpha^{-x}v^{(r+1)}(x)$ is a nonzero polynomial of degree at most $a$
and $\alpha^x$ never vanishes. If $v_2=0$, then $\deg v\le r$.

\smallskip\noindent\emph{The tail expectation in terms of $v(0),\ldots,v(n')$.}
We first find a monic real polynomial $W$ of degree $s$ and real
numbers $\mu_0,\ldots,\mu_{n'}$ such that for every $v\in\mathcal E$
\begin{equation}\label{mom:evaluations}
 \frac{\mathbb E[W(L)v(L)\mathbf{1}_{\{L>n'\}}]}{s!(p+1)^s}
 =\sum_{i=0}^{n'}\mu_i v(i),\qquad
 \sum_{i=0}^{n'}|\mu_i|\le q^s\frac{\|P\|_1}{|P(\rho)|}.
\end{equation}

Write $P(z)=\sum_{i=0}^{n'}P_i z^i$ and put
\[
 W_0(x)=\frac{s!}{P(\rho)}
 \sum_{i=0}^{n'}P_i\rho^i\binom{x-i}{s}.
\]
Since $\sum_{i=0}^{n'}P_i\rho^i=P(\rho)$, the polynomial $W_0$
is monic of degree $s$. Let $S$ denote the forward shift
$(Sv)(x)=v(x+1)$. For $\lambda\in\{1,\alpha\}$ and $u\in\RR[x]$,
\[
 (S-\lambda)(\lambda^x u(x))
 =\lambda^{x+1}\bigl(u(x+1)-u(x)\bigr).
\]
Since $(z-1)^{r+1}(z-\alpha)^{a+1}$ divides $P$, we have
\[
 \sum_{i=0}^{n'}P_i v(x+i)=(P(S)v)(x)=0
 \qquad(v\in\mathcal E).
\]
For $0\le i\le n'$ and $\ell\ge0$ we have
$\rho^i\Pr(L=\ell+i)=\Pr(L=\ell)$. Hence
\begin{align*}
 \frac{P(\rho)}{s!}\mathbb E[W_0(L)v(L)\mathbf{1}_{\{L>n'\}}]
 &=\sum_{i=0}^{n'}P_i\mathbb E\left[
    \binom Ls v(L+i)\mathbf{1}_{\{L+i>n'\}}\right]\\
 &=-\sum_{i=0}^{n'}P_i\mathbb E\left[
    \binom Ls v(L+i)\mathbf{1}_{\{L+i\le n'\}}\right],
\end{align*}
where the second equality follows from $(P(S)v)(L)=0$.
Thus the identity in \eqref{mom:evaluations} holds for $W=W_0$ and
\[
 \mu_t=-\frac{1}{(p+1)^sP(\rho)}
 \sum_{i=0}^t P_i\Pr(L=t-i)\binom{t-i}{s}
 \qquad(0\le t\le n').
\]
The binomial moment of $L$ is
\[
 \mathbb E\binom Ls=[z^s]\mathbb E[(1+z)^L]
 =[z^s]\frac1{1-pz}=p^s.
\]
Hence
\[
 \sum_{t=0}^{n'}|\mu_t|
 \le\frac{\|P\|_1}{(p+1)^s|P(\rho)|}\mathbb E\binom Ls
 =q^s\frac{\|P\|_1}{|P(\rho)|}.
\]
For $s=0$ we have $W_0=1$, so \eqref{mom:evaluations} gives
\eqref{mom:tail}. Assume $s\ge1$.

\smallskip\noindent\emph{Minimizing the number of nonzero weights $\mu_i$.}
Choose a monic polynomial $W$ of degree $s$ and coefficients
$\mu_i$ satisfying \eqref{mom:evaluations} so that
$\mathcal J=\{i:\mu_i\ne0\}$ has minimal cardinality.
We claim that $|\mathcal J|\le r'+2-s$.
Suppose that $s+|\mathcal J|>r'+2$. Define the linear map
\[
 \Phi\colon\mathcal P_s\oplus\RR^{\mathcal J}
 \longrightarrow\mathcal E^\vee
\]
by
\[
 \Phi\bigl(R,(\delta_i)_{i\in\mathcal J}\bigr)(v)
 =\frac{\mathbb E[R(L)v(L)\mathbf{1}_{\{L>n'\}}]}{s!(p+1)^s}
 -\sum_{i\in\mathcal J}\delta_i v(i)\qquad(v\in\mathcal E).
\]
Since
\[
 \dim\ker\Phi\ge\dim\mathcal P_s+|\mathcal J|-\dim\mathcal E^\vee
 =s+|\mathcal J|-(r'+2)>0,
\]
we can choose a nonzero element
$\bigl(R,(\delta_i)_{i\in\mathcal J}\bigr)\in\ker\Phi$.
If all $\delta_i$ were zero, then $v=R\in\mathcal E$ would give
$\mathbb E[R(L)^2\mathbf{1}_{\{L>n'\}}]=0$. Since $\Pr(L=\ell)>0$
for every integer $\ell>n'$, this would imply $R=0$.

For each $t\in\RR$, the polynomial $W+tR$ is monic of degree $s$
and satisfies the identity in \eqref{mom:evaluations} with
coefficients $\mu_i+t\delta_i$ on $\mathcal J$ and zero elsewhere.
The continuous piecewise affine function
\[
 \varphi(t)=\sum_{i\in\mathcal J}|\mu_i+t\delta_i|
\]
tends to infinity as $|t|\to\infty$. Hence $\varphi$ attains its
minimum at some $t=-\mu_i/\delta_i$ with $\delta_i\ne0$.
Since $\varphi(t)\le\varphi(0)$, the inequality in
\eqref{mom:evaluations} still holds, but fewer coefficients are
nonzero. This contradicts the choice of $\mathcal J$.

\smallskip\noindent\emph{The zeros of $W$.}
Let $D$ be the set of points of $(n',\infty)$ at which $W$
changes sign. If $|D|<s$, then
\[
 |D\cup\mathcal J|\le(s-1)+(r'+2-s)=r'+1.
\]
Adjoin distinct negative real numbers to $D\cup\mathcal J$ to
obtain a set of $r'+1$ points. Since $\dim\mathcal E=r'+2$,
some nonzero $v\in\mathcal E$ vanishes at all these points.
Since $v$ has at most $r'+1$ real zeros counted with multiplicity,
these zeros are simple and exhaust its real zeros.
Thus $W$ and $v$ change sign at exactly the same points of
$(n',\infty)$. The product $Wv$ does not change sign there and
is nonzero at all but finitely many integers in this interval.
Consequently,
\[
 \mathbb E[W(L)v(L)\mathbf{1}_{\{L>n'\}}]\ne0,\qquad
 \sum_{i\in\mathcal J}\mu_i v(i)=0,
\]
contrary to \eqref{mom:evaluations}.

Hence all $s$ zeros of $W$ lie in $(n',\infty)$, so $W$ has
constant nonzero sign on $[0,n']$. Inequality~\eqref{mom:tail}
follows from \eqref{mom:evaluations}.
\end{proof}

\begin{lemma}\label{mom:cost}
Assume \eqref{hyp:geometry}, \eqref{hyp:form} and $Z\ne\varnothing$.
Let $a,n',\alpha,\rho$ be as in \S\ref{sec:grid}.
There exists a polynomial $P\in\RR[z]$ such that
\[
 \deg P\le n',\qquad (z-1)^{r+1}(z-\alpha)^{a+1}\mid P(z),\qquad
 P(\rho)\ne0
\]
and
\begin{equation}\label{mom:decay}
 2^a\frac{\|P\|_1}{|P(\rho)|}<\frac{p+1}{2n'}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Comparison of $r'$ and $D_p$.}
By \eqref{fail} and \eqref{fail:size}, $p\ge4$ and $n\ge2p^2/3$.
Since $n\ge10^5$ and $0\le j<c\le n/4.1$, we may apply
Lemmas~\ref{poles:estimates} and~\ref{mom:coupling}.
By \eqref{poles:dimensions} and \eqref{mom:dimensions},
\[
 250\le D_p=\frac{n}{p+1}\le\frac{n'}{p+1}\le r'.
\]
The inequality $pr'-(p-1+e_X)\le n'$ in \eqref{mom:dimensions} gives
\[
 (p-1)r'\le n+a-r'+p-1+e_X\le n+4p/3,
\]
where we used $a\le r'$ and the inequality $3e_X\le p+1$ from
\eqref{fail:size}. Since $p\ge4$, we obtain
\begin{equation}\label{mom:r-prime}
 250\le D_p\le r',\qquad r'+2\le2D_p.
\end{equation}
Indeed,
\[
 r'+2\le\frac{p+1}{p-1}D_p+\frac{4p}{3(p-1)}+2
 \le\frac53D_p+4\le2D_p.
\]

\smallskip\noindent\emph{The factors of $P$ and their degrees.}
Let $\Psi_0$ and $\Psi_{-1}$ be polynomials given by
Lemma~\ref{poles:blocks} for $(v,m)=(0,r+1)$ and $(-1,a+1)$,
respectively. We use the notation
\[
 \eta_p=\min\{1/75,(p+1)/30000\},\qquad
 \gamma_p=\min\{0.09,(p+1)/2500\}
\]
as in that lemma.
Put $P=\Psi_0\Psi_{-1}$. Then
\[
 (z-1)^{r+1}(z-\alpha)^{a+1}\mid P(z),\qquad P(\rho)\ne0.
\]
If $p=4$, then $r'\ge250$ and \eqref{mom:dimensions} give
\[
 \deg P\le4.05(r+1)+4(a+1)\le4.05(r'+2)\le4.1r'\le n'.
\]
If $p\ge5$, then $D_p\ge250$ by \eqref{mom:r-prime} and $n\ge10^5$. Hence
\[
 \eta_p r'\ge\eta_p D_p
 =\min\{D_p/75,n/30000\}\ge10/3.
\]
Since $3e_X\le p+1$ by \eqref{fail:size}, \eqref{mom:dimensions} gives
\[
 \deg P\le p(1-\eta_p)(r'+2)
 \le pr'-4p/3\le pr'-(p-1+e_X)\le n'.
\]

\smallskip\noindent\emph{The norm of $P$ relative to $|P(\rho)|$.}
Since $\rho-1=1/p$ and $\rho-\alpha=2/p$, \eqref{poles:jacobi} gives
\[
 \frac{\|\Psi_0\|_\infty}{|\Psi_0(\rho)|}
 \le8\sqrt{r+1}\,e^{-\gamma_p(r+1)},\qquad
 2^{a+1}\frac{\|\Psi_{-1}\|_\infty}{|\Psi_{-1}(\rho)|}
 \le8\sqrt{a+1}\,e^{-\gamma_p(a+1)}.
\]
By \eqref{mom:r-prime}, $\sqrt{(r+1)(a+1)}\le(r'+2)/2\le D_p$.
Hence
\[
 2^{a+1}\frac{\|P\|_\infty}{|P(\rho)|}
 \le64\sqrt{(r+1)(a+1)}\,e^{-\gamma_p(r'+2)}
 \le64D_p e^{-\gamma_p D_p}.
\]
Since $a\le j$, \eqref{poles:dimensions} gives $\sqrt{n'+1}\le2D_p$.
Also $n'/(p+1)\le r'\le2D_p$ by \eqref{mom:dimensions} and
\eqref{mom:r-prime}. Thus \eqref{poles:norm} and \eqref{poles:margin} give
\[
 2^a\frac{\|P\|_1}{|P(\rho)|}
 \le 2^a\sqrt{n'+1}\frac{\|P\|_\infty}{|P(\rho)|}
 \le64D_p^2 e^{-\gamma_p D_p}
 <\frac1{4D_p}\le\frac{p+1}{2n'}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:independence}]
Suppose that $Z\ne\varnothing$. Since $\mathcal B(1)$ and
$1-\mathcal B(1)$ are integers with sum $1$, exactly one of them
is nonpositive. Choose
\[
 (g,Q)\in\{(f,1-\mathcal B),(w-f,\mathcal B)\}
 \qquad\text{with } Q(1)\le0.
\]
We claim that $Q=0$. Otherwise put $h=\operatorname{ord}_{y=1}Q$.
Since $\deg Q<r$, we have $0\le h\le r-1$, and \eqref{mom:integer} gives
\[
 J_i(g)=0\quad(0\le i<h),\qquad |J_h(g)|\ge2^{-a}.
\]
Fix a polynomial $P$ as in Lemma~\ref{mom:cost}.

\smallskip\noindent\emph{The case $h=0$.}
We have $Q(1)\le-1$, so $J_0(g)=2^{-a}Q(1)\le-2^{-a}$.
On the other hand, $0\le g(\ell)\le1$ for $0\le\ell\le n'$
by \eqref{mom:grid}. For $s=0$ the polynomial $W$ in
Lemma~\ref{mom:test} equals $1$. Thus \eqref{mom:tail} and
\eqref{mom:decay} give
\[
 J_0(g)\ge\mathbb E[g(L)\mathbf{1}_{\{L>n'\}}]
 \ge-\frac{\|P\|_1}{|P(\rho)|}>-2^{-a},
\]
since $n'/(p+1)\ge D_p\ge250$ by \eqref{poles:dimensions}.
This is a contradiction.

\smallskip\noindent\emph{The case $h\ge1$.}
Choose $W$ as in Lemma~\ref{mom:test} with $s=h-1$. Put
\[
 b=\frac{\mathbb E[L\,|W(L)|g(L)\mathbf{1}_{\{L\le n'\}}]}
         {\mathbb E[|W(L)|g(L)\mathbf{1}_{\{L\le n'\}}]}
\]
if the denominator is nonzero, and put $b=0$ otherwise.
By \eqref{mom:grid}, $0\le b\le n'$ and the numerator vanishes
whenever the denominator does. Since $W$ has constant nonzero
sign on $[0,n']$, we have
\[
 \mathbb E[(L-b)W(L)g(L)\mathbf{1}_{\{L\le n'\}}]=0.
\]
The polynomial $(x-b)W(x)$ is monic of degree $h$. Since
$J_i(g)=0$ for $i<h$, we have
\[
 J_h(g)=\frac{\mathbb E[(L-b)W(L)g(L)]}{h!(p+1)^h}
 =\frac{\mathbb E[(L-b)W(L)g(L)\mathbf{1}_{\{L>n'\}}]}{h!(p+1)^h}.
\]
Put $v(x)=(x-b)g(x)$. Then $v\in\mathcal E$ since $g,xg\in\mathcal E$.
For every integer $0\le i\le n'$ we have $|v(i)|\le n'$ by
\eqref{mom:grid}. Hence \eqref{mom:tail} and \eqref{mom:decay} give
\[
 |J_h(g)|\le\frac{n'q^{h-1}}{h(p+1)}\frac{\|P\|_1}{|P(\rho)|}
 <\frac{q^{h-1}}{2h}\,2^{-a}<2^{-a},
\]
contrary to \eqref{mom:integer}.

Thus $Q=0$. Since $\mathcal B(0)=1$, we have $Q=1-\mathcal B$.
It follows that $\mathcal B=1$, contrary to $b_{t_0}<0$ in
Lemma~\ref{lem:recurrence}. Hence $Z=\varnothing$.
\end{proof}

\subsection*{Completion of the induction}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $c\le1$, there is nothing to prove.
Suppose that $c\ge2$. By \eqref{eq:bounds},
Proposition~\ref{prop:roots} applies to $X$.
Let $2\le d_1\le\cdots\le d_c$ be the integers given by that proposition.

We consider the distinct values of the $d_i$ in increasing order.
For each such value $k$, put
\[
 j=\#\{i:d_i<k\},\qquad u=\#\{i:d_i=k\}.
\]
Suppose that we have chosen homogeneous forms $F_1,\ldots,F_j$
of degrees $d_1,\ldots,d_j$ such that $Y=V(F_1,\ldots,F_j)$
is an integral complete intersection of codimension $j$ in $\PP^N$
containing $X$ in its smooth locus.
For $k=d_1$ we have $j=0$ and take $Y=\PP^N$.

If $k\le e_X$, we apply Proposition~\ref{prop:contact} successively
to $V(F_1,\ldots,F_i)$ for $i=j,\ldots,j+u-1$, since $d_{i+1}=k$
for each such $i$.
If $k>e_X$, then $d_i<k$ for every $i\le j$ by the choice of $j$,
so Proposition~\ref{prop:high} applies.
In either case we obtain forms $F_{j+1},\ldots,F_{j+u}$ of degree $k$
vanishing on $X$ such that $V(F_1,\ldots,F_{j+u})$ is an integral
complete intersection of codimension $j+u$ in $\PP^N$, smooth along $X$.

For $k=d_c$ we have $j+u=c$. Thus $V(F_1,\ldots,F_c)$ is integral
of dimension $N-c=n$. Since $X$ is a closed subscheme of the same
dimension, $X=V(F_1,\ldots,F_c)$ as schemes.
\end{proof}

\subsection*{AI disclosure}
The author used ChatGPT (OpenAI) to help develop and draft mathematical
arguments and examples, search the literature, edit the prose, and
prepare the \LaTeX{} source. The author is responsible for the final text,
including its mathematical claims, proofs, and references.

\subsection*{Acknowledgements}
This study was supported by the HSE University Basic Research Program
(HSE-BR-2025-060).

\bibliographystyle{amsplain}
\bibliography{Hartshorne_v2_submit}

@misc{ApostolDLMF,
 author={Apostol, T. M.},
 title={Functions of number theory},
 howpublished={Chapter~27 of the \href{https://dlmf.nist.gov/27}{{NIST} Digital Library of Mathematical Functions}},
 note={Version 1.2.9, 15 December 2026}}

@article{AtiyahHirzebruch,
 author={Atiyah, Michael F. and Hirzebruch, Friedrich},
 title={The {R}iemann--{R}och theorem for analytic embeddings},
 journal={Topology},
 volume={1},
 number={2},
 year={1962},
 pages={151--166},
 doi={10.1016/0040-9383(65)90023-6}}

@article{BC,
 author={Ballico, Edoardo and Chiantini, Luca},
 title={On smooth subcanonical varieties of codimension 2 in {$\mathbb P^n$, $n\ge4$}},
 journal={Ann. Mat. Pura Appl. (4)}, volume={135}, year={1983}, pages={99--117},
 doi={10.1007/BF01781064}}

@article{Catanese, author={Catanese, Fabrizio}, title={Topological methods in moduli theory},
 journal={Bull. Math. Sci.}, volume={5}, year={2015}, pages={287--449}, doi={10.1007/s13373-015-0070-1}}

@article{ElliaSurvey, author={Ellia, Philippe},
 title={A survey on the classification of codimension two subvarieties of {$\mathbb P^n$}},
 journal={Matematiche (Catania)}, volume={55}, number={2}, year={2000}, pages={285--303}}

@misc{FedorovDegree,
 author={Fedorov, Timofey},
 title={On projective varieties of degree less than their dimension},
 year={2026},
 note={\href{https://arxiv.org/abs/2612.15357v1}{arXiv:2612.15357v1}}}

@book{Fulton,
 author={Fulton, William},
 title={Intersection theory},
 edition={2nd},
 series={Ergebnisse der Mathematik und ihrer Grenzgebiete. 3. Folge},
 volume={2},
 publisher={Springer-Verlag},
 address={Berlin},
 year={1998},
 doi={10.1007/978-1-4612-1700-8}}

@article{FH,
  author = {Fulton, William and Hansen, Johan},
  title = {A connectedness theorem for projective varieties, with applications
           to intersections and singularities of mappings},
  journal = {Ann. of Math. (2)},
  volume = {110},
  year = {1979},
  pages = {159--166}
}

@book{HardyWright,
 author={Hardy, G. H. and Wright, E. M.},
 title={An introduction to the theory of numbers},
 edition={4th},
 publisher={Clarendon Press},
 address={Oxford},
 year={1960}}

@article{Hartshorne, author={Hartshorne, Robin}, title={Varieties of small codimension in projective space},
 journal={Bull. Amer. Math. Soc.}, volume={80}, year={1974}, pages={1017--1032}}

@article{HolmeSchneider, author={Holme, Audun and Schneider, Michael},
 title={A computer aided approach to codimension {$2$} subvarieties of {$\mathbb P^n$, $n\ge6$}},
 journal={J. Reine Angew. Math.}, volume={357}, year={1985}, pages={205--220},
 doi={10.1515/crll.1985.357.205}}

@article{IonescuRusso,
 author={Ionescu, Paltin and Russo, Francesco},
 title={Manifolds covered by lines and the {H}artshorne conjecture for quadratic manifolds},
 journal={Amer. J. Math.}, volume={135}, number={2}, year={2013}, pages={349--360},
 doi={10.1353/ajm.2013.0020},
 note={\href{https://arxiv.org/abs/1209.2047v1}{arXiv:1209.2047v1}}}

@article{Larsen,
 author={Larsen, Mogens Esrom},
 title={On the topology of complex projective manifolds},
 journal={Invent. Math.},
 volume={19},
 year={1973},
 pages={251--260},
 doi={10.1007/BF01390209}}

@misc{LiBarthIonescu, author={Li, Yangcheng},
 title={The {Barth}--{Ionescu} conjecture on complete intersections},
 year={2026}, note={\href{https://hexagonmath.org/2612.01065v1}{Hexagon 2612.01065v1}}}

@article{Park, author={Park, Jinhyung}, title={Some remarks on smooth projective varieties of small degree and codimension},
 journal={Math. Z.}, volume={312}, year={2026}, pages={article 74},doi={10.1007/s00209-026-03965-1}}

@article{Ran, author={Ran, Ziv}, title={On projective varieties of codimension 2},journal={Invent. Math.}, volume={73}, year={1983}, pages={333--336}}

@article{Zak,
  author = {Zak, Fedor L.},
  title = {Projections of algebraic varieties},
  journal = {Math. USSR-Sb.},
  volume = {44},
  number = {4},
  year = {1983},
  pages = {535--544}
}
\end{document}